\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!38!black,citecolor=blue!38!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Exceptional Diameters and the Geometry of Halo},pdfauthor={Fengyou Sun},pdfsubject={Exceptional Diameters and the Geometry of Halo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\en}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\mathfrak c}
\newcommand{\oD}{\overline D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\av}{avg}
\DeclareMathOperator{\esssup}{ess\,sup}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[1]
\title[Exceptional diameters and the geometry of halo]{Beyond the Halo Conjecture: Exceptional Diameters and the Geometry of Halo}
\author{Fengyou Sun}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We study the effect of prescribing the diameter in a family of translation-invariant differentiation bases built from finite arrays. The unrestricted halo and the halo at each diameter have the same leading equivalent. We determine two terms of their relative difference, uniformly over nonempty restrictions in each compact diameter band. In particular every such band gives strict separation at all sufficiently large heights. At the opposite endpoint we determine the common right limits attainable at one and give criteria for equality in terms of the positions of the cells. In every finite dimension a single diameter can be exceptional even when the main arrays and all individual auxiliary autocorrelations are fixed. On the space of valid records the equality problem is coanalytic-complete. The optimal uniform absolute error of a Borel estimate for the infimum of the singleton right limits is one.
\end{abstract}
\maketitle

\section*{Introduction}

A maximal operator can use several diameters when it enlarges a set. How much of that enlargement can be observed at a single diameter? We examine this question in a family of examples related to the Halo Conjecture of de Guzm\'an \cite{guzman,hagelstein}. The examples have three nested bases. For each prescribed set of diameters their maximal operators agree on indicators, even though the bases have different differentiation properties. We fix one of these bases and vary the diameters. This second comparison detects geometric information that disappears from the leading asymptotic term of the halo.

\subsection*{Definitions}
A Busemann--Feller basis $\B$ in $\R^d$ consists here of bounded nonempty open sets, with arbitrarily small members through every point. Each $x\in R\in\B$ may use the average
$\av_R f=|R|^{-1}\int_R f$, where $|\cdot|$ denotes Lebesgue measure. All diameters are Euclidean. Given $I\subseteq(0,\infty)$ put
\[
 M_{\B,I}f(x)=\sup_{\substack{x\in R\in\B\\ \diam R\in I}}\av_R|f|,
 \qquad
 \Phi_{\B,I}(t)=\sup_{0<|E|<\infty}
 \frac{|\{M_{\B,I}\ind_E>1/t\}|}{|E|}\quad(t>1).
\]
An empty supremum of nonnegative averages is zero. We take measurable inputs. The same formulas define a maximal operator and halo for any nonempty family of bounded nonempty open sets, even when the family lacks small members. We write $\Phi_I(1+)$ for the limit from $t>1$. An active member at height $t$ on $E$ has $|R\cap E|>|R|/t$. Equivalently its missing fraction is strictly less than the deficit $\delta=1-1/t$. The strict output is open, even for arbitrary $I$, and is a countable union of active members by second countability. Its measure can thus be approximated from below by finite subunions. We omit $I$ for $(0,\infty)$ and set $\Phi_{\B}(t)=t$ on $[0,1]$.

Differentiation of $f$ means that the averages over all shrinking members containing $x$ converge to $f(x)$ almost everywhere. The corresponding upper limit is denoted by $\oD_\B f$. A density basis differentiates all indicators. We call a density basis positive if it differentiates its native class $\{f:\int\Phi_\B(|f|)<\infty\}$, and negative otherwise. Translation invariance means that $R+y$ belongs to the family for every member $R$ and every $y\in\R^d$. We assume it for our bases. Recurrence of a basis means that each finite list of its members has copies in the basis under common contractions by arbitrarily small positive factors. Two bases are analytically equivalent if the upper and lower extrema of their signed averages agree at every point for each locally integrable real input and each restriction $\diam R<\rho$ with $\rho>0$. We use $\cc=2^{\aleph_0}$ and
\[
  \ell(t)=\frac{1+\log^+t}{\log(e+\log^+t)}\quad(t>0),
  \qquad \ell(0)=1,\qquad w(t)=t\ell(t)\quad(t\ge0).
\]
Here $\log^+ t=\max(0,\log t)$, and logarithms have base $e$ unless otherwise specified. A doubling halo satisfies $\Phi(2t)\le K\Phi(t)$ for a fixed finite $K$ and all $t>0$. Weak type $(1,1)$ means $|\{Mf>\lambda\}|\le K\|f\|_1/\lambda$ for all integrable $f$ and $\lambda>0$. Constants in $\lesssim$ and $\asymp$ are uniform in the varying parameters unless dependence is indicated.

All boxes and cubes have sides parallel to the coordinate axes. In the cube comparison, a member of volume at least $\nu|Q|$ inside a cube $Q$ and active on $E$ at height $t$ forces $|E\cap Q|>\nu|Q|/t$. From any finite list of these cubes take a disjoint sublist in decreasing order of side, skipping cubes meeting a previous selection. Each skipped cube lies in the concentric triple of one selected cube. The resulting output bound is $3^d t|E|/\nu$ by summation and finite exhaustion. The same argument with $\int_Q|f|$ gives the corresponding weak estimate. Throughout, slices of a measurable input may be taken on a Borel representative. This changes no volume test.

\subsection*{The arrays and the two comparisons}
The model is the single-label auxiliary construction of \cite{papertwo}. We give its defining tests and the estimates needed here in the appendices. The term \emph{original realization} always refers to the construction of Theorem~\ref{bandmain}, before the enlargement of Corollary~\ref{bandK}. In particular the local comparison \eqref{bandlocal} uses $C=2$, and the global comparison \eqref{site17} for main entries is required through order $B^2$ as specified in Appendix~\ref{optimaltrans}. The optional inclusion of marked parents does not affect our tests. The model matters. Allowing additional labels in the auxiliary regions leads to different conclusions, including a continuous common halo at all diameters \cite{paperthree}.

Each entry records a finite word on a horizontal grid. A mask is the union of open cells carrying a specified label. A physical occurrence scales this mask and takes its product with a cube in the remaining $d-1$ coordinates. We omit that factor on the line. The auxiliary entries have a single winning label and provide both the full mask and an interval of end cuts. Main entries have ordinary cells and rare cells. Large subsets of their parent regions must preserve the diameter and satisfy the volume bounds in \eqref{bandvariants}. All translates are allowed. A fresh entry uses a new grid. An occurrence is the fresh entry or any of its scaled copies. On a side of length $u$ there are $m$ cells of length $\Delta=u/m$. The comparison window has length $H=M\Delta$ and the fine grid has step $h_*=\Delta/L$. Here $\Delta,H,L$ are powers of two, $\Delta\le H\le u$ and $L\ge2$. Windows on the same grid can be compared by counting consecutive indices. Between occurrences the disjoint ranges $[h_*,H]$ make the corresponding dyadic partitions nested in scale. The exact rules for copying entries and separating the grids are part of the hypotheses. In particular, different choices of these data are allowed only within those rules.

By \eqref{bandidentity} we may write $\Phi_I$ for the common indicator halo of the three bases at restriction $I$, and $\Phi$ for the unrestricted value. All nonempty $I$ give the same first-order equivalent $2^d t\log t/\log\log t$. Theorems~\ref{rigidity} and~\ref{fullsep} quantify the difference. Uniformly for nonempty $I$ in a fixed compact band, as $t\to\infty$,
\[
 \frac{\Phi(t)-\Phi_I(t)}{2^d t\log t/\log\log t}
 =\frac{\log 2}{z}+\frac{(\log 2)\log z}{z^2}+O(z^{-2}),
 \qquad z=\log\log\log t.
\]
This holds for every original realization. The band and realization may affect the error constant.

At the other endpoint put
\[
 C=\lim_{t\downarrow1}\Phi(t),\qquad
 C_r=\lim_{t\downarrow1}\Phi_{\{r\}}(t),\qquad
 J_1=\lim_{t\downarrow1}\inf_{r>0}\Phi_{\{r\}}(t).
\]
Monotonicity gives $J_1=\inf_r C_r$ by commuting two infima. Since $C_r\le C$, the equality $C=J_1$ holds precisely when every $C_r$ equals $C$. Theorem~\ref{equalrange} gives the full range $(1,3)$ of common values as the arrays vary. Theorems~\ref{arraycriterion}, \ref{digitthm} and~\ref{spatialrecurrence} give successive descriptions for a fixed array, using finite sublists, winning cells and recurrence in finite graphs.

One missing diameter can change the answer. Corollary~\ref{orientclosed} realizes any prescribed $G_\delta$ subset of $(0,\infty)$ as the locus of equality, with two values of the singleton limits and the individual two-point data unchanged under the choices of orientation. Theorems~\ref{treeupper} and~\ref{treelower} characterize equality by the absence of an infinite branch in a tree and give the converse encoding. Corollary~\ref{recordcomplexity} and Proposition~\ref{homestimate} describe the resulting limits on decision and estimation from the records.

\subsection*{Guide to the proofs}
The appendices collect the background from \cite{papertwo,paperthree} used in this analysis. Appendix~\ref{bands} specifies the class of arrays. The local density bound in Lemma~\ref{localsharp} and the thinning argument in Proposition~\ref{recipinterp} enter the proof of the large-height estimates. For the right limits at one we also need the saturation bound in Appendix~\ref{strictsection} and the uniform high-density estimate in Appendix~\ref{highdensityIV}.

\section{Strict separation for every original realization}\label{rigidband}

We consider exactly the families of Theorem~\ref{bandmain}, with the original volume and cap conditions \eqref{bandvariants}. Their numerical halos agree across the three bases for each fixed restriction. We compare different restrictions on one basis. Write $\Phi$ for the unrestricted halo and set, for sufficiently large $t$,
\[
       x=\log t,\quad y=\log x,\quad z=\log y,\qquad
       F(t)=2^d t\,x/y .
\]
All logarithms here are natural unless a base is indicated. The first-order equivalent in Appendix~\ref{bands} is the same at every diameter. To separate the two halos we estimate the error relative to that equivalent.

\begin{theorem}[Separation on every fixed compact diameter band]\label{rigidity}
For every realization in Appendix~\ref{bands}, in every finite dimension $d\ge1$, the following assertions hold.
\begin{enumerate}
\item For every $0<a\le b<\infty$,
\begin{equation*}\tag{1.a}\label{boundedprofile}
 \sup_{\varnothing\ne I\subseteq[a,b]}
       \left|\frac{\Phi_I(t)}{F(t)}-1\right|
                       =O_{d,a,b,\B}(z/y).
\end{equation*}
\item The unrestricted halo satisfies
\begin{equation*}\tag{1.b}\label{secondorder}
       \liminf_{t\to\infty} z\left(\frac{\Phi(t)}{F(t)}-1\right)=\log 2 .
\end{equation*}
Consequently
\begin{equation*}\tag{1.c}\label{bandsecondgap}
 \liminf_{t\to\infty}\ \inf_{\varnothing\ne I\subseteq[a,b]}
              z\,\frac{\Phi(t)-\Phi_I(t)}{F(t)}=\log 2 .
\end{equation*}
\end{enumerate}
In particular, for each such band, every nonempty restriction inside it has strictly smaller halo than $\Phi$ at every sufficiently large height. There is no exceptional realization with equality at every diameter and height.
\end{theorem}

The distinction comes from the allowed loss $1/D$ on a main variant at depth $D$. At a suitable depth this exceeds the relative error in the auxiliary estimate. We first quantify that error without any rate assumption on the original choice of phase subdivisions. We then test a single main label at many horizontal translates. The matching upper estimate for the lower limit uses heights between successive ranges of rare cells. This gives a proof of the lower limit independent of the joint estimate in Section~\ref{fulllimitsec}, where we obtain a full limit.

\subsection{An estimate independent of the original phase subdivisions}

\begin{lemma}[Ordinary parts at a fixed order]\label{sharpordinaryrate}
Take a finite list as in Lemma~\ref{bandordinary} with the Appendix~\ref{bands} comparison constants, union of full parents of volume $W$, and ordinary integral of $\ind_E$ above $r_v/s$ on each member, using the physical parent volume $r_v$. Suppose $s>1$, $p=\lceil\log s\rceil$ is sufficiently large and at each stage
\[
             B^2\ge p,\qquad H/\Delta\ge 2(\log p)^2 .
\]
Then
\begin{equation*}\tag{1.d}\label{ordrate}
 W\le 2^d s\,\frac{\log s}{\log\log s}
       \left(1+O_d\left(\frac{\log\log p}{\log p}\right)\right)|E| .
\end{equation*}
\end{lemma}
\begin{proof}
Take a common power of two $g$ in $[(\log p)^2,2(\log p)^2)$. In the proof of Lemma~\ref{bandordinary} perform the averaging with lengths $H/g$ and $h_*/g$ at every stage. The actual mesh and the sets are unchanged. Both endpoints of every grid range are divided by the same factor, preserving their disjointness and the dyadic nesting. The new coarse window contains $M/g$ sites, an integer since $M=H/\Delta$ is a power of two. Its comparison follows by extending it to $M$ sites and using nonnegativity. The factor in \eqref{bandlocal} is thus at most $2g$. The new phase subdivision is $gL$, so the individual reading bound in that proof can be taken as
\[
                     A_g=2^{d-1}(2+1/g).
\]
Only the comparison constant has grown. In \eqref{bandcomp} we can use $\lambda=C_d g e^{A_g\theta}$. Indeed the model mean of each reading is summed before the comparison and the comparison factor multiplies the nonconstant terms once. The bound $1+c(e^v-1)\le e^{cv}$ for $c\ge1$ absorbs it.

Use $T=\log p$ and $\theta=(\log p-6\log\log p)/A_g$. Then $\lambda(T+1)=O_d(p/(\log p)^3)$. By the pruning argument, H\"older's inequality and \eqref{bandmoment},
\[
 (1-9^d/T)W/s
    \le (3^d W\lambda e^{\lambda(T+1)}p!)^{1/p}
                       \theta^{-1}|E|^{1-1/p}.
\]
More explicitly, with
\[
  L_p=\frac{(3^d\lambda e^{\lambda(T+1)}p!)^{1/p}}
                 {\theta(1-9^d/T)}
  \qquad\text{we have}\qquad W\le s L_p(s L_p)^{1/(p-1)}|E| .
\]
Stirling's formula gives $(p!)^{1/p}=(p/e)(1+O(\log p/p))$. Dividing out $W^{1/p}$ for $W>0$, the factor from raising the resulting coefficient to the extra power $1/(p-1)$ is $e(1+O_d(\log p/p))$, since $\log s=p+O(1)$. This proves \eqref{ordrate}.
\end{proof}

\smallskip\noindent\emph{The auxiliary and cube upper bound.}
For the original auxiliary occurrences with $B<2\sqrt{x}$, each member has relative volume at least $c/\sqrt{x}$ in its physical cube. All their outputs together, including those of ordinary cubes, cost $O_d(t\sqrt{x})|E|$ by the ordinary cube inequality. For the rest, the full parent of an active crop has input fraction above $(1-2/\sqrt{x})/t$. Use the lemma at $s=t/(1-2/\sqrt{x})$. The window condition follows from $M\ge B^{B^2}/2$ for large $B$, proved in Lemma~\ref{localsharp}. Thus the whole auxiliary and cube family has halo at most
\begin{equation*}\tag{1.e}\label{auxrate}
                          F(t)(1+O_d(z/y)).
\end{equation*}
This estimate holds for the unrestricted auxiliary family. In a fixed band $[a,b]$ only finitely many main occurrences can enter. Indeed the main sides are separated by \eqref{bandgap}. If $v<u$ both enter, then $u\delta_u>32\sqrt d\,v$ where $\delta_u$ is the shortest normalized parent box side at $u$. The main diameters at $u$ are at least $u\delta_u$, and those at $v$ are at most $\sqrt d\,v$. Hence the successive diameter ranges are separated by a factor greater than $32$. Each such occurrence, including all its variants, has a positive minimum relative volume in its enclosing cube by \eqref{bandvariants}. They add $O_{a,b,d,\B}(t)|E|$ to the bound. This proves the upper half of \eqref{boundedprofile}.

\subsection{A finite integral over horizontal translates}

The following argument uses one mesh at one occurrence. All lengths are expressed in units of its side. Writing $P$ and $R$ in those units merely rescales a test together with all its translates and its input. No closure under dilations is needed.

\begin{lemma}[Many translates of one label]\label{onecelltest}
Let $B\ge x^8$ be an integer, $m\ge B^{B^2}/4$, and
\[
    A=\bigcup_{j\in S}(j/m,(j+1)/m),\qquad
    P=A\times(0,1)^{d-1}\subset R\subset(0,1)^d ,
\]
where $S\subset\{0,\ldots,m-1\}$ has size $n$ and
\begin{equation*}\tag{1.f}\label{pairconditions}
       g_0=|P|=n/m\asymp 1/B,\qquad
       \#(S\cap(S+l))\le C m/B^2\quad(l\in\mathbb Z\setminus\{0\}).
\end{equation*}
Put $r=|R|\asymp 1/B$. Suppose a translation-invariant family $\mathcal A$ of bounded nonempty open sets with finite halos has the following property for some $1/2\le\beta\le1$. At any height $s>1$, the inequality
\[
               |E\cap (w+P)|>\beta r/s
\]
puts $w+P$ in its output at that height, up to null sets, for every measurable input of positive finite measure and every translation $w$. Then for large $t$,
\begin{equation*}\tag{1.g}\label{onecellbound}
   \Phi_{\mathcal A}(t)\ge F(t)\,\frac{g_0}{\beta r}
                                     (1-O_d(z/y)).
\end{equation*}
The constant can depend also on the fixed comparison constants above.
\end{lemma}

\begin{proof}
Take
\[
 h=y^{-2},\qquad L=h^{-1},\qquad N=B,\qquad
 k=\left\lfloor (1-10z/y)x/y\right\rfloor,\qquad l=k-1 .
\]
For large $t$, $2\le k<N/2$. Let $H$ be the union of the terminal intervals of length $h/m$ of the cells in $A$, so $|H|=hg_0$. Let $J=(1-h,1)^{d-1}$, with the usual zero-dimensional convention. Each of the $2^d$ translates of $P$ by a corner of
$[0,(1-h)/m]\times[0,1-h]^{d-1}$ contains $H\times J$. Denote their union by $O$. Its horizontal factor $O_1$ arises by extending each cell to length $(2-h)/m$ on its right. Only consecutive occupied cells can overlap, so \eqref{pairconditions} gives
\begin{equation*}\tag{1.h}\label{cornerfactor}
  |O|=|O_1|(2-h)^{d-1}\ge \big((2-h)^d-O_d(1/B)\big)g_0 .
\end{equation*}

Use normalized Lebesgue integration, denoted by brackets, over the $N$ coordinates $u_i\in(-1,L)$ with product measure $\prod_i du_i/(L+1)$. Define
\[
 E_1=\left\{v\in(0,L):\sum_{i=1}^N\ind_{u_i+H}(v)\ge k\right\},
 \qquad E=E_1\times J,\quad
 q=\frac{|H|}{L+1},\quad a_l=\binom{N-1}{l}q^l .
\]
Every $v\in(0,L)$ has a set of covering centers of length $|H|$. Sum over the $k$-subsets of centers to obtain
\begin{equation*}\tag{1.i}\label{inputcost}
    \langle |E|\rangle
       \le h^{d-1} L\binom Nk q^k
       \le \frac{N h^d g_0}{k}\,a_l .
\end{equation*}
The last inequality uses $\binom Nk=(N/k)\binom{N-1}{l}$ and $Lq\le hg_0$. In particular $Nq\asymp h^2$.

\smallskip\noindent\emph{A relative second moment.}
Hold one coordinate $u_i=u\in(0,L-2)$ fixed, and use $\langle\cdot\rangle_*$ for the remaining integrations. Put
\[
                     X=\frac{|E_1\cap(u+H)|}{|H|}.
\]
On $u+H$ at least $l$ further readings are needed. Keeping just the terms with exactly $l$ readings gives the lower bound and summing over all $l$-subsets gives the upper bound
\[
        a_l(1-Nq)\le a_l(1-q)^{N-1-l}
                            \le\langle X\rangle_*\le a_l .
\]
To estimate the square, take $v,v'\in u+H$. The portion of pairs in the same horizontal cell has relative measure $1/n$, contributing at most $a_l/n$ since the product of two success indicators is bounded by the first one. Otherwise $v'-v$ is within $h/m$ of a nonzero integer multiple of $1/m$. Since $2h<1$, only that displacement can contribute to the overlap of two terminal-interval sets. The integral in one further center of the product of the two covering indicators is therefore at most
\[
  \frac{C h}{(L+1)B^2}\le K q^2,\qquad K=C'(L+1)/h\ge1 .
\]
Here the first bound is \eqref{pairconditions} multiplied by $h/m$ and divided by $L+1$.

For a pair in distinct cells only, majorize the indicator at each point by the sum over all $l$-subsets of the remaining centers covering it. Two such subsets $U,V$ contribute at most $q^{2l}K^{|U\cap V|}$. For fixed $U$ the arithmetic mean over $V$ satisfies
\[
 \frac{1}{\binom{N-1}{l}}\sum_{|V|=l}K^{|U\cap V|}
  =\sum_{j=0}^l\binom lj(K-1)^j\frac{(l)_j}{(N-1)_j}
  \le\left(1+\frac{(K-1)l}{N-1}\right)^l .
\]
Here $(a)_j$ is the falling factorial. The identity expands the product over the elements of $U$ and counts the subsets containing each prescribed $j$-set. Each factor in the falling-factorial ratio is at most $l/(N-1)$. Integrating over the two parts of the pair domain gives
\[
  \langle X^2\rangle_*\le a_l/n+
                   a_l^2\exp\big(Kl^2/(N-1)\big).
\]
Subtract twice the normalized first-moment lower bound and add one to obtain
\[
 \left\langle (X/a_l-1)^2\right\rangle_*
  \le \frac{1}{na_l}+\exp\left(\frac{K l^2}{N-1}\right)-1+2Nq
  =O(y^{-4}).
\]
Indeed $K=O(y^4)$ and $B\ge x^8$ give $Kl^2/(N-1)=O(y^2/x^6)$, while $Nq=O(y^{-4})$. Also
$a_l\ge((N-1)q/l)^l\ge(c h^2/l)^l$ by the binomial product, so $\log(1/a_l)=O(x)$ whereas $n\gtrsim B^{B^2-1}$. The indicator of $X\le(1-1/y)a_l$ is bounded by $y^2(X/a_l-1)^2$, with integral $O(y^{-2})$. An absolute second-moment error independent of $a_l$ would be insufficient here.

\smallskip\noindent\emph{Output and height.}
Set
\[
                       s=\frac{\beta r}{(1-1/y)h^d g_0 a_l}.
\]
Here $s>1$ eventually since $a_l\le(Nq)^l/l!$, $g_0\le r$ and $\beta\ge1/2$. To see that $s\le t$, use $\log l\le y-z$ and the lower bound for $a_l$ to get
\[
 \log s\le l(\log l+4z+O(1))+O_d(z)
     \le (1-10z/y)\frac{x}{y}(y+3z+O(1))+O_d(z)<x .
\]
If $u_i\in(0,L-2)$ and the test for $X$ succeeds, then
$|E\cap((u_i+H)\times J)|>\beta r/s$. Thus the output contains the corresponding translate of $O$ by the hypothesis. Success here is a measurable finite integral condition. Its indicator has mean at least $1-O(y^{-2})$, including the loss of centers near the ends.

The sum of the volumes of these successful translates overcounts their union by at most the sum of all pairwise intersection volumes. For each pair the integral of that volume is at most $(2-h)^{d-1}|O_1|^2/(L+1)$ by integrating the second horizontal center. Relative to $N|O|$ the total cost is $O(Ng_0/(L+1))=O(h)$. The halo inequality and \eqref{inputcost} therefore give
\[
     (1-O_d(y^{-2}))N|O|
        \le \Phi_{\mathcal A}(s)\frac{N h^d g_0 a_l}{k}.
\]
Inputs of zero measure have no successful centers. Only the explicitly described finite union on the left is integrated. By Proposition~\ref{recipinterp}, or the same thinning on finite membership atoms, $\Phi_{\mathcal A}(t)/t\ge\Phi_{\mathcal A}(s)/s$. Substituting $s$ yields
\[
       \frac{\Phi_{\mathcal A}(t)}{t}
              \ge (1-O_d(1/y))\,\frac{k|O|}{\beta r}.
\]
Apply \eqref{cornerfactor} and the definition of $k$ to finish the proof.
\end{proof}

\subsection{Application to the two kinds of arrays}

\begin{proof}[Proof of Theorem~\ref{rigidity}]
All tests below are in units of an individual occurrence. Scaling each test back to physical units preserves its ratio and uses only available translates.

\smallskip\noindent\emph{Auxiliary lower estimate.}
For a prescribed diameter choose an auxiliary crop $R$ of exactly that diameter in physical units, at some $B\ge x^8$ by \eqref{bandspan}. Take $S$ to consist of the whole winning cells inside the crop, omitting at most the two cells cut by its endpoints. In particular
\[
      r=|R|\asymp 1/B,\qquad g_0\ge r-2/m,\qquad
      m\ge M\ge B^{B^2}/2
\]
in the normalized coordinates, by Lemma~\ref{localsharp}. The pair bound in \eqref{pairconditions} follows by covering the $m$ sites by at most $\lceil m/M\rceil$ windows in \eqref{bandlocal}, with two distinct offsets and zero extension. The count is at most $4m/B^2$. Lemma~\ref{onecelltest} applies with $\beta=1$ because each translate of the crop itself is available. Since $1-g_0/r=O(B/m)=o(z/y)$ uniformly for $B\ge x^8$, we obtain
\[
         \inf_{\varnothing\ne I\subseteq(0,\infty)}
                    \Phi_I(t)\ge F(t)(1-O_d(z/y)).
\]
Together with \eqref{auxrate} and the finite band argument this proves \eqref{boundedprofile}.

\smallskip\noindent\emph{Main lower estimate.}
Write $B_D=D4^D W_{2^D}$ for the modified main parameter in Appendix~\ref{optimaltrans}, with $W_j$ at depth $D$. Choose $D=\lceil\log_2 y\rceil$, using a fresh main occurrence at this depth. Since
\[
        J=2^D,\quad X_j=J^{32(J+j)},\qquad
        \log B_D=64J\log J+O(D+\log D),
\]
we have $B=B_D\ge x^8$ for all sufficiently large $t$. Take one level-$D$ label, let $R$ be its full parent and $P$ its ordinary part. Its ordinary symbol has model weight at most $1/B$ and comparable to $1/B$. Hence $g_0\asymp r\asymp 1/B$, and $g_0/r=1-o(D^{-2})$ by the bound $O(BJ e^{-X_1})$ on the relative rare volume. The two-site comparison \eqref{site17} gives \eqref{pairconditions} by shifting the smaller offset to zero for each possible displacement. Equivalently, use the same window count as for the auxiliary label. Some type-$1$ cell occurs, so $1/m\le 2e^{-X_1}$. In particular $mg_0\gtrsim e^{X_1}/B>B^2$ for large $D$ since $\log B\le6\log X_1$. Align $B^2$ of these cells at one index by distinct offsets in \eqref{bandlocal}. This gives
\begin{equation*}\tag{1.j}\label{maingridrate}
                       m\ge M\ge B^{B^2}/2 .
\end{equation*}

For this occurrence use
\[
                            \beta=1-1/D .
\]
We verify the activation hypothesis of Lemma~\ref{onecelltest}. Undo the translation. If $|E\cap P|>\beta r/s$, take
\[
        \beta<\beta'<\min\{|P|/r,\ s|E\cap P|/r\}.
\]
Choose a measurable portion of $P$ of volume $\beta' r$ containing $\min\{|E\cap P|,\beta' r\}>\beta' r/s$ of $E$, by nonatomicity. This intermediate fraction is chosen separately for each test. Approximate it in measure by intersections of $R$ with finite unions of rational open boxes inside the ordinary part. The inequalities on volume and activity have strict margins. For each desired observer in $R$ add sufficiently small rational boxes at that observer and at a diametric pair of $\overline R$, intersecting with $R$. All rare upper caps remain satisfied since their number is finite and they are positive. Both extremal points belong to the closure of the resulting variant. This is an allowed member of \eqref{bandvariants}, of the same diameter as $R$. Thus every point of $R$ is recovered, even for the smallest of the three bases. The proof uses the full freedom of the original variants.

It follows from \eqref{onecellbound} that
\[
 \frac{\Phi(t)}{F(t)}
  \ge \frac{1-o(D^{-2})}{1-1/D}\,(1-O_d(z/y))
  \ge 1+\frac{1}{D}-O_d(D^{-2}).
\]
Since $D=z/\log 2+O(1)$, the lower limit in \eqref{secondorder} is at least $\log 2$. This already proves eventual strict separation on every fixed band by \eqref{boundedprofile}.

\smallskip\noindent\emph{Sharpness of the lower limit.}
Now let $D$ run through the large integers, writing $X_j(D)$ for the parameters at depth $D$. Take $t=t_D$ with
\[
        x=\log t_D=\sqrt{X_{2^D}(D)\, X_1(D+1)} .
\]
For $J=2^D$, the ratio $X_1(D+1)/X_J(D)$ is $(2J)^{32}2^{64J}$. Consequently
\[
      y\sim64J\log J,\qquad z=D\log 2+O(\log D),\qquad
      B_D\,y/x=o(D^{-2}),\qquad x/X_1(D+1)=o(D^{-2}).
\]
Here $B_D\lesssim\sqrt D\,J^2 X_J(D)/\log X_J(D)$ by the modified formula. These parameters $B_D$ increase for all sufficiently large depths.

Discard all main depths at most $D$, including the fixed marked depth, and the auxiliary entries with $B<2\sqrt{x}$, together with ordinary cubes. At any earlier main depth the volume fraction in a physical cube is $\gtrsim 1/B_D$ even after taking a variant. Thus the combined cube comparison costs
\[
                 O_d((B_D+\sqrt{x})t_D)|E|=o(D^{-2})F(t_D)|E| .
\]
The comparison applies to arbitrary occurrences and copies at once. At every remaining main depth $D'\ge D+1$, the fraction of the full parent in rare cells is at most
\[
 C B_{D'} 2^{D'} e^{-X_1(D')}
      \le e^{-X_1(D')/2}\le D^{-2}/t_D
\]
for large $D$, uniformly in $D'$, by $\log B_{D'}=O(\log X_1(D'))$. Thus an active main member forces the ordinary integral on its full parent to exceed the parent volume times $(1-1/(D+1)-D^{-2})/t_D$. The remaining auxiliary entries satisfy the same bound by their crop loss. Apply Lemma~\ref{sharpordinaryrate} to this \emph{joint} list at
\[
                         s=t_D/(1-1/(D+1)-D^{-2}).
\]
Indeed $B_{D+1}^2\ge 2x$ by its formula, and \eqref{maingridrate} and Lemma~\ref{localsharp} provide the coarse window lengths. We conclude by finite exhaustion that
\[
      \frac{\Phi(t_D)}{F(t_D)}
         \le 1+\frac1{D+1}+O_d(D^{-2}) ,
\]
using $z/y=o(D^{-2})$ and $\log s=x+O(1/D)$. This supplies the reverse inequality in \eqref{secondorder}. Finally $z^2/y\to0$ in \eqref{boundedprofile}, proving \eqref{bandsecondgap}.
\end{proof}

\begin{remark}[Scope of the separation]\label{scope29}
The height threshold can depend on the band and the realization. The assertion is compatible with exact equality for either one-sided cutoff, which retains infinitely many main scales. Theorem~\ref{fullsep} strengthens the lower limit to a full limit. Theorem~\ref{equalrange} shows that the two right limits $C$ and $J_1$ of Appendices~\ref{origjump}--\ref{strictsection} can coincide despite this separation. The auxiliary shapes used for continuous coincidence in \cite{paperthree} have common and private labels outside the hypotheses of the single-label upper estimate. In particular \eqref{boundedprofile} does not apply to them.
\end{remark}

\section{The full separation limit}\label{fulllimitsec}

Keep the notation $x,y,z,F$ of Section~\ref{rigidband}. The intervening heights in that section require control of ordinary and rare cells in the same moment estimate. A separate bound with relative error of order $D^{-1/2}$ would exceed the term $1/D$ that we wish to measure.

\begin{theorem}[Two terms of the relative gap]\label{fullsep}
For every original realization of Appendix~\ref{bands}, put $c=\log 2$. As $t\to\infty$,
\begin{equation*}\tag{2.a}\label{gapfull}
 \frac{\Phi(t)}{F(t)}-1
      =\frac{c}{z}+\frac{c\log z}{z^2}+O_d(z^{-2}).
\end{equation*}
For every fixed $0<a\le b<\infty$, the same expansion holds for
$G_I(t)=(\Phi(t)-\Phi_I(t))/F(t)$ uniformly over $\varnothing\ne I\subseteq[a,b]$, with the error constant allowed to depend also on the band and the realization. In particular, uniformly over those sets,
\[
 zG_I(t)\longrightarrow\log 2,\qquad
 \frac{z^2}{\log z}\left(G_I(t)-\frac{\log 2}{z}\right)
                  \longrightarrow\log 2 .
\]
\end{theorem}

We use the ordinary local comparisons \eqref{bandlocal} and the \emph{global} full-symbol test \eqref{site17} through order $B^2$ from Appendix~\ref{optimaltrans}. No additional local comparison on rare symbols is assumed.

\subsection{The depth and the moment order}

Write $B_D$ for the main parameter, $J=2^D$ and $X_j=J^{32(J+j)}$. For all sufficiently large $D$,
\[
 B_D\asymp\sqrt D\,J^2 X_J/\log X_J,\qquad
 X_1<B_D<X_1^2,\qquad \log B_D\asymp D2^D .
\]
Indeed $X_1^2=J^{64}X_J$. For either $b(x)=x^8$ or $b(x)=x/y^4$ the first sufficiently large depth with $B_D\ge b(x)$ satisfies
\begin{equation*}\tag{2.b}\label{invdepth}
                  D=\frac{z-\log z+O(1)}{\log 2}.
\end{equation*}
In fact $D2^D\asymp y$ by comparison with the preceding depth. Taking logarithms gives $D\log 2+\log D=z+O(1)$ and first $D\asymp z$, then \eqref{invdepth}. The single-label lower proof in Section~\ref{rigidband} works at the first depth for $x^8$. It gives
$\Phi/F\ge 1+1/D-O_d(D^{-2})$, the required lower estimate in \eqref{gapfull}.

For the upper bound discard ordinary cubes and all main or auxiliary entries with $B<x/y^4$. Their combined cost is $O_d(t x/y^4)|E|$, by the cube comparison applied once. Write $D_0$ for the first retained main depth and put
\[
  p=\lceil x\rceil,\ T=y,\  y^2\le g<2y^2,\quad g\in2^{\mathbb Z},
  \quad
  A_g=2^{d-1}(2+1/g),\qquad
  \theta=(\log p-6\log\log p)/A_g .
\]
In every remaining stage use the refined lengths $H'=H/g$ and $h'=h_*/g$, as in Lemma~\ref{sharpordinaryrate}. The number $M'=H'/\Delta$ is an integer at least $B^{B^2}/(2g)$ by Lemma~\ref{localsharp} and \eqref{maingridrate}.

If $X_1>2x$, the relative rare volume of each main parent is at most $C B_D J e^{-X_1}\le e^{-3X_1/4}$, negligible even compared with $1/t$. Otherwise call the main stage relevant for the rare estimate. At such a stage
\begin{equation*}\tag{2.c}\label{rareparam}
 \sqrt x/y^2\le X_1\le2x,\quad B\le4x^2,\quad
 D\asymp z,\quad J\asymp y/z,\quad
 K=\lceil100x/X_1\rceil,\quad Kp=o(B^2).
\end{equation*}
Indeed $B\ge x/y^4$ and $B<X_1^2$ give the lower bound on $X_1$, and $X_1\le 2x$ gives the upper bound on $B$. Thus $\log X_1=32(J+1)\log J\asymp y$, which gives the stated orders of $D$ and $J$. Also $K=O(\sqrt x\,y^2)$, so $Kp/B^2=O(y^{10}/\sqrt x)$. Ignore all columns after the last $j_*$ with $X_{j_*}\le2x$. Their combined relative volume is at most $C B J e^{-2x}$. All estimates here and below are uniform in the occurrences at the indicated parameters.

\subsection{Selection with small loss}

\begin{lemma}[Deletion along long paths]\label{longprune}
In the setting of Lemma~\ref{prune17}, take $L_0=\lceil 16\log_2 D\rceil$. At one designated column one may keep all but $O(D^{-8})$ of the selected weight and bound the number of kept labels along every path by $(L_0+1)W_j$. If the selected sets are sparse in the sense of that lemma, the conclusions hold simultaneously in all columns.
\end{lemma}
\begin{proof}
Use the original fractions $q_i$ on a path and delete at level $i$ when $\sum_{h<i}q_h\ge L_0$. This gives the path bound, since $q_i\le1$. Put $m_0=\lfloor L_0/2\rfloor$. A deletion implies that among $h<i-m_0$ the sum of $q_h$ with $q_h\ge1/D$ is at least $L_0-m_0-1\ge1$. Thus, on each path,
\[
 \sum_i 2^{-i}q_i\ind_{\{\text{deletion at }i\}}
 \le\sum_h q_h\ind_{\{q_h\ge1/D\}}\sum_{i>h+m_0}2^{-i}
 \le2^{-m_0}\sum_h2^{-h}q_h\ind_{\{q_h\ge1/D\}} .
\]
Average over the leaves and divide by $D$ as in Lemma~\ref{prune17}. The last weighted incidences cost at most the original weight for a single column and at most eight times that weight in the sparse case by Lemma~\ref{partition17}. This proves the assertion, taking the union of the deletions.
\end{proof}

Fix a finite list of active members, pass to their full parents and assign the union disjointly as in Lemma~\ref{bandordinary}. Denote the assigned measures by $w_i$, their sum by $W$, the enclosing cubes by $Q_i=y_i+(0,u_i)^d$, and put $\beta_i=w_i/u_i^d$, $\gamma_i=w_i/r_{v_i}$ with physical parent volumes $r_{v_i}$. Use the decreasing-side pruning there with $5Q_i$ in place of $3Q_i$. Discarded assigned pieces lie where the corresponding sum on $15Q_i$ exceeds $T$, since an earlier cube has at least the current side. We lose at most $15^dW/T$ and retain
\[
                  \sum_i\beta_i\ind_{5Q_i}\le T+1 .
\]
The weights are never reassigned.

At a main stage of side $u$, divide space into half-open cubes of side $u$ on the zero-based lattice. For each such cube $Q$ take the $2^d$ origin cubes obtained by subtracting zero or $u$ in each coordinate from $Q$. These account for every translate reaching $Q$ off boundaries. Put $P_Q=\sum\beta_i$ over their origins. The assigned pieces lie in a box of side $3u$, so $P_Q\le3^d$. Moreover $Q\subset 5Q_i$ up to boundaries for each included index. Let $P$ have value $P_Q$ on $Q$. For auxiliary stages take $P$ as in \eqref{bandbudget} on the refined grids. Hence over all stages
\begin{equation*}\tag{2.d}\label{poolbudget}
                  \sum P\le T+1,\qquad \int\sum P\le5^d W .
\end{equation*}
The main side is a power of two, also for every copy. In particular $H'$ divides $u$.

Perform the following selection only at stages relevant for rare cells. Group the indices in each origin cube by $a=\lfloor y_{i,1}/\Delta\rfloor$ and label $v$. In one group let $c_{av}=\sum\gamma_i$. Disjointness and the sweep over one horizontal cell and one transverse cube give $c_{av}\le 2^d$. Write $b_v$ for the original level weight, so $b_v\asymp r_v/u^d$. At each layer $0<\sigma<2^d$ take the pairs with $c_{av}>\sigma$. At each $a$ apply Lemma~\ref{longprune} in all columns for a sparse set, and in $j_*$ alone otherwise. All decisions can be fixed between consecutive weight values. Integrate the retained indicators in $\sigma$ to get $c'_{av}$, and reduce every $\gamma_i$ in that group by the common factor $c'_{av}/c_{av}$, ignoring zero weights. Write the results as $\gamma'_i$. In a fixed origin cube integration of the deleted layer weights gives
\[
 \sum_{a,v}b_v(c_{av}-c'_{av})
    \lesssim D^{-8}\sum_{a,v} b_v c_{av}
    \asymp D^{-8}\sum_i\beta_i.
\]
The physical loss there is $\sum_{a,v} r_v(c_{av}-c'_{av})$. Since $r_v\asymp u^d b_v$ and each origin is grouped once, summation bounds the total loss $\sum_i(\gamma_i-\gamma'_i)r_{v_i}$ by $O_d(D_0^{-8})W$. Elsewhere set $\gamma'_i=\gamma_i$. This selection is made once, independently of the cube on which the resulting functions are estimated.

\subsection{From a global comparison to coarse averages}

Here and in the next subsection, use a full-symbol array extended by a null symbol off the $m$ sites. A request for a symbol, or a nonnegative function of it, is always zero at the null symbol. In the model, take the product of the original finite weights at distinct offsets and read the same symbol at coincident offsets. Denote the resulting arithmetic mean by $\mathcal M$.

\begin{lemma}[Averages of a product]\label{movingproduct}
Use a main array satisfying \eqref{site17} through order $B^2$. Let $K,p$ be positive integers. Partition a run of $m$ indices into windows of $M'$ consecutive indices, $M'\mid m$. Let $f(n)$ be a product of at most $p$ single-symbol functions in $[0,1]$ read at $n-a$ with arbitrary integer offsets. Use at least one factor. The offsets and the functions must be fixed throughout the run, independently of $n$ and the window. They may be chosen after the array has been fixed, since \eqref{site17} holds simultaneously for all the specified tests. If $Kp\le B^2$, the window average $Af$ satisfies
\begin{equation*}\tag{2.e}\label{windowestimate}
 \|Af\|_{L^K_{\rm av}}\le
       8\mathcal M f+8\big((Kp)^2/M'\big)^{1/K}.
\end{equation*}
The norm uses counting measure divided by $m$.
\end{lemma}
\begin{proof}
The $K$th power of the norm is
\[
 \frac{1}{m(M')^{K-1}}
 \sum_{n_1,\ldots,n_K\ \mathrm{in\ one\ window}}\prod_{\nu=1}^K f(n_\nu).
\]
Fix the differences $s_\nu=n_\nu-n_1$, with $s_1=0$ and $|s_\nu|<M'$. Remove the window restriction and sum over all $n_1$ by nonnegativity. The new offsets are $a-s_\nu$. If their span is at least $m$, the actual product vanishes. Otherwise translate their minimum to zero. The range of summation for a nonzero product then lies in the original $m$ sites in this translated coordinate. Thus \eqref{site17}, with its padding only increasing the integral, bounds the sum divided by $m$ by four times its model mean.

When no two different copies have a shared offset, the model mean is $(\mathcal M f)^K$. For each potential coincidence between different copies, one difference is determined by the others. There are at most $(Kp)^2(2M')^{K-2}$ exceptional tuples for $K\ge2$, on which we use the bound one. The total number of tuples is at most $(2M')^{K-1}$. The bound one for a colliding tuple follows directly since the possible $n_1$ lie in at most $m$ consecutive sites. Hence for $K\ge2$,
\[
 \|Af\|_{L^K_{\rm av}}^K
 \le 4\cdot 2^{K-1}(\mathcal M f)^K
                 +2^{K-2}(Kp)^2/M'.
\]
For example the first coefficient after taking roots is $2^{1+1/K}\le4$. Subadditivity of the $K$th root on nonnegative sums gives \eqref{windowestimate}. For $K=1$ the global comparison suffices.
\end{proof}

\subsection{One estimate for ordinary and rare readings}

Use $D_p(v)=\sum_{k=0}^p v^k/k!$. We construct nonnegative functions $Y$ on the successive stages, constant horizontally on the $h'$-cells for each transverse point, with
\begin{align*}
 \av_{H'}D_p(\theta Y)&\le e^{\lambda P},
          &\lambda&=C_d p/y^4, \tag{2.f}\label{mixavg}\\
 \int_E\sum Y&\ge
 \big(1-D_0^{-1}-O_d(D_0^{-2})\big)W/t .&&\tag{2.g}\label{mixmass}
\end{align*}
The first estimate is on each horizontal coarse interval. In a stage without relevant rare cells simply take the ordinary upper function from Lemma~\ref{sharpordinaryrate}, with weights $\gamma'_i$. On a main cube $Q$ use only the specified $2^d$ origin cubes. A translate meeting $Q$ only at the boundary gives no reading in its interior. Thus $P_Q$ dominates the sum of the normalized weights needed on each such interval. For auxiliary entries the full parent has lost at most $4/B$ of its volume in a crop. For main entries at depth $D$ the loss is at most $1/D$ and the relative rare volume omitted at the present height is $o(1/(t y))$.

Consider a relevant main stage on $Q$, with $P=P_Q>0$, and fix the transverse point. From the $2^d$ origin cubes include the indices meeting this point in the transverse variables. Freeze the resulting list over the whole horizontal side of $Q$. In particular we do not make a new selection when the coarse interval changes. Zero extension ensures that the extra terms still majorize the actual readings. In a horizontal phase bin of length $1/(gL)$, replace each actual reading by the sum at its at most two possible offsets, as in Lemma~\ref{bandordinary}. For an origin of bin $a$ these are among $a,a+1$. Use $\gamma'_i$ for the ordinary reading $O$. For a pair $(a,v)$ let $S_{av}$ be its retained set of layers and let $S_{av}^s$ consist of its retained layers at which the selected set at $a$ was sparse. For an index $i$ in that pair, its rare coefficient in $R$ on type $j$ is
\[
 \frac{\gamma_i}{c_{av}}
 \begin{cases}
 |S_{av}| & j=j_*,\\
 |S_{av}^s| & j<j_*.
 \end{cases}
\]
For $j<j_*$ the remaining coefficient is $\gamma_i|S_{av}\setminus S_{av}^s|/c_{av}$. These two coefficients add to $\gamma'_i$ on the actual earlier type. The sum of $\gamma_i/c_{av}$ over any part of the pair is at most one. The sets of layers were formed before fixing the transverse point.

\smallskip\noindent\emph{The deterministic upper bound.}
At each layer a nonsparse offset in an origin cube uses more than $1/(DJ^8)$ in level weights. Integrated over the layers, the number of these offsets from the $2^d$ cubes is at most $C_d DJ^8P$. A site of any earlier type carries at most $D W_{j_*-1}$ labels. Each pair uses at most two offsets, even after its coefficient is distributed. We can therefore cover this entire contribution by $b_*P$, with $b_*=0$ for $j_*=1$, and otherwise
\[
 b_*=C_d D^2J^8 W_{j_*-1}
      \le C_d D^{3/2}J^{-24} x/y,\qquad
                       \theta b_*=o(p/y^4).
\]
Indeed $W_{j_*-1}\le4J^{-32}W_{j_*}$, $X_{j_*}\le2x$, $\log X_{j_*}\gtrsim y$, and \eqref{rareparam} applies.

\smallskip\noindent\emph{Model means at a fixed phase.}
At each absolute offset $a'$ the ordinary reading $O_{a'}$ is bounded by $A_g$, by the sweep in Lemma~\ref{sharpordinaryrate}. Its means sum to at most $C_dP$. A rare reading $R_{a'}$ on type $j$ is bounded by
$C_d(L_0+1)W_j$, by the path selection and integration through the bounded range of layers. There are at most two source bins per origin cube at this offset. Let $d_{a'}$ be the sum of the original $\gamma_i$ contributing possible readings at $a'$, so $R_{a'}\le d_{a'}$ and $\sum d_{a'}\le C_d BP$. The ordinary and rare readings vanish on each other's symbols. For $j\le j_*$, $W_j\le X_j/(\sqrt D\log X_j)$ and $\log p\lesssim\log X_j$. Thus $\theta(L_0+1) W_j/X_j=O_d(\log D/\sqrt D)=o(1)$. Using $e^v-1\le ve^v$ for $v\ge0$ gives
\[
   C_d\theta(L_0+1) W_j\le X_j/2,\qquad
   \mathcal M(e^{\theta R_{a'}}-1)
      \le\theta d_{a'}\sum_{j\le j_*}e^{-X_j/2}.
\]
The chord bound for $O_{a'}$ gives
$\sum_{a'}\mathcal M(e^{\theta O_{a'}}-1)\le C_d e^{A_g\theta}P$.
By multiplying over distinct offsets and telescoping the difference of the two products, we obtain, with $\lambda_0=C_d g e^{A_g\theta}$,
\begin{equation*}\tag{2.h}\label{mixedmean}
 \mathcal M\left[D_p(\theta(O+R))-D_p(\theta O)\right]
 \le e^{-2X_1/5}P e^{\lambda_0P}.
\end{equation*}
Indeed the polynomial difference has nonnegative coefficients and is bounded by the analogous exponential difference. For each offset write $u_{a'}=\mathcal M(e^{\theta O_{a'}}-1)$ and $v_{a'}=\mathcal M(e^{\theta R_{a'}}-1)$. Mutual exclusion at one offset and multiplication over distinct offsets give the exponential comparison
\[
 \prod_{a'}(1+u_{a'}+v_{a'})-\prod_{a'}(1+u_{a'})
 \le \Big(\sum_{a'}v_{a'}\Big)
                \exp\Big(\sum_{a'}(u_{a'}+v_{a'})\Big).
\]
This follows by replacing one factor at a time. The sum of the rare increments is at most $C_d\theta B J e^{-X_1/2}P\le e^{-2X_1/5}P$ since $\log(C_d\theta B J)=O_d(y)=o(X_1)$ by \eqref{rareparam}. Enlarge the constant in $\lambda_0$ to cover both products and the ordinary local comparison.

\smallskip\noindent\emph{Actual coarse cells.}
Let $V$ denote the horizontal $H'$-average of the polynomial difference in \eqref{mixedmean}. On the horizontal side of $Q$, with normalized length measure, we claim
\begin{equation*}\tag{2.i}\label{mixnorm}
                  \|V\|_K\le e^{-X_1/3}P e^{\lambda_0P}.
\end{equation*}
For each bin the coefficients and offsets are fixed throughout this side of $Q$ because the same list of origin cubes is used. Each $H'$-average first averages over $M'$ consecutive indices and then over the phase bins. Expand into products of single-symbol functions. Apply \eqref{windowestimate} termwise and the triangle inequality, also for the phase average. The first term is covered by eight times \eqref{mixedmean}. To bound the second term, one may use single-symbol functions in $[0,1]$ directly, without splitting a label into its different symbols. In detail, at each offset divide its two nonzero readings separately by $d_{a'}$, omitting zero terms. This gives the required product expansion with sum of coefficients at most
\[
             D_p(C_d\theta BP)-1\le P\exp(C'_d p\log B),
\]
since $\sum d_{a'}\le C_d BP$ and $P^j\le P(3^d)^{j-1}$ for every $j\ge1$. This keeps a full factor $P$ even when $P$ is arbitrarily small. Thus the additional error is at most
\[
       8P\exp(C'_d p\log B)
                    \big((Kp)^2/M'\big)^{1/K}\le P e^{-X_1}.
\]
For the last inequality divide by $P$, raise to the $K$th power and take logarithms. The resulting upper bound is
\[
 O_d(Kp\log B)+O(\log(Kp)+\log g)-B^2\log B\le -KX_1 ,
\]
since $Kp/B^2=O(y^{10}/\sqrt x)$ and $KX_1\le 102x$. In this application $M'$ divides $m$ because $H'$ divides the physical main side. This proves \eqref{mixnorm}.

Set $Y=0$ on the coarse intervals where $V>P e^{\lambda_0P}$. The estimate \eqref{mixnorm} and Markov's inequality applied to $V^K$ bound their relative length on each horizontal side by $e^{-K X_1/3}\le e^{-30x}$. The threshold is constant along that side because $P=P_Q$ there. On all other intervals put $Y=O+R+b_*P$. The ordinary part alone has coarse polynomial mean at most $e^{\lambda_0P}$ by \eqref{bandlocal} and the argument of Lemma~\ref{sharpordinaryrate}. Thus on the retained intervals that of $O+R$ is at most $(1+P)e^{\lambda_0P}$. Since $D_p(v+w)\le D_p(v)e^w$ for $v,w\ge0$, this proves \eqref{mixavg}. More precisely, $\lambda_0+1+\theta b_*\le C_d p/y^4$ suffices. Zero weights give $Y=0$. All functions are measurable for the finite lists in question.

On discarded intervals the original weighted readings before enlargement were at most $C_dBP$. By integration and \eqref{poolbudget}, their total lost integral is at most $C_d x^2 e^{-30x}W$, using \eqref{rareparam}. Elsewhere the majorants cover the actual retained readings. Each active member has integral of $\ind_E$ on its parent greater than the retained volume fraction times $r_{v_i}/t$. The assigned volume after pruning and reduction is at least $W(1-15^d/y-O_d(D_0^{-8}))$. The active input fraction in each retained parent, excluding omitted columns, is at least $t^{-1}(1-D_0^{-1}-4y^4/x-o(1/y))$. Hence
\[
 \frac{t}{W}\int_E\sum Y\ge
 (1-15^d/y-O_d(D_0^{-8}))
 (1-D_0^{-1}-4y^4/x-o(1/y))-O_d(x^2 e^{-29x})
\]
for $W>0$. This proves \eqref{mixmass}. Only the discarded coarse intervals incur the last, additive error.

\begin{proof}[Completion of the proof of Theorem~\ref{fullsep}]
Order the refined ranges as in Lemma~\ref{bandordinary}. At fixed transverse point every earlier $Y,P$ is constant on the next coarse intervals. Indeed on main stages the boundaries of the $u$-cubes lie on the $H'$-grid, so that restricting to a fixed list on each cube and zeroing whole $H'$-intervals preserves constancy on the $h'$-cells. For the first $j$ stages put $Z_j=\sum_{i\le j}Y_i$, $S_j=\sum_{i\le j}P_i$. The horizontal coarse mean of $D_p(\theta Z_j)e^{-\lambda S_j}$ is bounded by the preceding expression at $j-1$, by \eqref{mixavg} and submultiplicativity of $D_p$ on nonnegative arguments. Subtract one before integrating, so the integrands have bounded support. Iteration gives $\int(D_p(\theta Z_j)-1)e^{-\lambda S_j}\le\int(1-e^{-\lambda S_j})\le\lambda\int S_j$. At the last stage, \eqref{poolbudget} then gives
\[
       \int\left(\sum Y\right)^p
       \le 5^d W\lambda e^{\lambda(T+1)}p!\,\theta^{-p}.
\]
This is the argument of \eqref{bandmoment} applied once to the joint list. Use \eqref{mixmass} and H\"older's inequality. As in Lemma~\ref{sharpordinaryrate}, the factor $e$ from the final power cancels the factor $1/e$ from Stirling's formula. Here $\lambda(T+1)/p=O_d(y^{-3})$ and $1/\theta=(2^d/y)(1+O_d(z/y))$. Consequently
\[
  W\le F(t)\left(1+D_0^{-1}+O_d(D_0^{-2}+z/y)\right)|E|.
\]
Reinstate the small parameters at relative cost $O_d(y^{-3})$ and exhaust by finite lists. By \eqref{invdepth}, $D_0^{-1}=c/z+c\log z/z^2+O(z^{-2})$. The lower estimate already proved gives \eqref{gapfull}. Finally use \eqref{boundedprofile}, where $z/y=o(z^{-2})$.
\end{proof}

\section{Equality of the right limits at one}\label{nearclass}

Return to the original families in Appendix~\ref{bands}. In the notation of Appendices~\ref{origjump} and~\ref{strictsection},
\[
 C=\lim_{t\downarrow1}\Phi(t),\qquad
 J_1=\lim_{t\downarrow1}\inf_{r>0}\Phi_{\{r\}}(t),\qquad
 \rho=\lim_{m\to\infty}\inf_{B_j\ge m}B_j|X_j|.
\]
The infimum in $J_1$ is inside the limit. The next statement concerns existence at a prescribed frequency. The starting depths and grids may depend on the prescribed numbers.

\begin{theorem}[Attainable common right limits]\label{equalrange}
In every finite dimension, for any fixed $1/2\le c\le1$, the set of values of $C=J_1$ attained by original realizations with $\rho=c$ is exactly
\begin{equation*}\tag{3.a}\label{jumpvalues}
                              (1,\,2/c-1).
\end{equation*}
This set is empty for $c=1$. Each value $s$ in the indicated interval is attained with $B_j|X_j|\to c$ uniformly on the auxiliary tail and
\[
        \lim_{t\downarrow1}\ 
        \sup_{\varnothing\ne I\subseteq(0,\infty)}
                         |\Phi_I(t)-s|=0 .
\]
In particular the full range, allowing the frequency to vary, is $(1,3)$.
\end{theorem}

The lower endpoint is excluded by the main variants in \eqref{jumpupper}. The upper endpoint is excluded by Theorem~\ref{strictsat} at $A=1$, since $4/P<1/(D-1)$ at the sufficiently large marked depth. Thus only existence remains. The construction will still satisfy Theorem~\ref{fullsep}. Equality of the limits at one is compatible with strict inequality throughout a final interval of heights.

\subsection{Two lengths in each auxiliary entry}

Fix $c<1$ and $1<s<2/c-1$. Choose $0<a\le1$ and $0<b<1$ such that
\begin{equation*}\tag{3.b}\label{abchoice}
                     ab\ge c,\qquad s=(2/a-1)/b .
\end{equation*}
For $s\le1/c$ take $a=1$, $b=1/s$. Otherwise take $a=2-cs$, $b=c/a$, using $c<a<1$. The number $a$ gives the relative length of an interval at one end of the mask. The number $b$ gives the fraction of each small period used inside that interval.

For each sufficiently large integer $B$ take two disjoint finite lists of sides as in Proposition~\ref{jumpchoices}, each covering $[1/B,B]$ by the interiors in \eqref{bandspan}. Use a left interval in the first list and a right interval in the second. Choose dyadic rationals $a_B\ge a$, $b_B\ge b$ within $1/B$ of their limits, with $a_B\le1$ and $b_B<1$. For side $u$ let $I^0$ be the leftmost or rightmost open interval of length $a_Bu$ in $(0,u)$. Choose a common physical period $p_B$, a power of two, so small that $p_B\le u/B$ and it divides both $u$ and $a_Bu$ for every side in the two lists. Inside $I^0$ keep the first $b_Bp_B$ of each period. Call their union $K^0$. For a translated enclosing cube $Q=w+(0,u)^d$, write
\[
 V_Q=w+\big(I^0\times(0,u)^{d-1}\big),\qquad
 K_Q=w+\big(K^0\times(0,u)^{d-1}\big).
\]
Write $A_Q$ for the translated full winning parent, including when the member in use is a crop. All these data refer to their own occurrence, even if enclosing cubes happen to agree. Copies scale the period along with the other lengths.

We record one separation of lengths available in the construction. For every auxiliary occurrence $j$ of parameter $B_j$, period $p_j$ and side $u_j$, and each occurrence $i$ that is main or is auxiliary with $B_i<B_j$, require
\begin{equation*}\tag{3.c}\label{periodgap}
               u_i\le u_j/B_j
               \qquad\text{or}\qquad p_j\le\Delta_i/B_j .
\end{equation*}
Enumerate the fresh auxiliary entries by increasing $B$, keeping each finite group together, and interleave the required fresh main entries between groups. Before each group choose $p_B$ below all previous meshes divided by $B$. Each later fresh main side can be taken below all preceding auxiliary sides divided by their corresponding parameters. At a copying step only finitely many cross comparisons are needed. Make the contracted and enlarged blocks so separated that for any two entries in different blocks, the smaller side is below the larger side divided by the largest parameter in the comparison, and its period, when applicable, is below the larger entry's mesh divided by that parameter. This includes the unscaled block. During the finite group of rounds with parameter $B$, choose the copying factors also against the already prescribed sides and period of the still unbuilt entries of that group. Specifically, contracted older sides must be below every such $u/B$, and expanded older meshes above $Bp_B$. These conditions do not involve any future mesh. The inequalities within a block are invariant under scaling. This procedure retains the grid and main-side gaps of Appendix~\ref{bands}.

\smallskip\noindent\emph{Choosing the winning cells.}
Put
\[
       q=\frac{c}{abB},\qquad q_0=q/\sqrt B .
\]
Use nested zero-one arrays $W^0\le W^1$ with weights $q_0,q$ on the horizontal sites, extended periodically with period $m=u/\Delta$ for the additional grid tests. In the actual parent use $W^1$ on $K^0$ and $W^0$ elsewhere, with zero extension outside $(0,u)$. There is only one winning label. Neither array adds a region to the basis.

Require the one-site and distinct-offset two-site tests of Lemma~\ref{gridnear} in dimension one for each array separately, at its own weight, with tolerance $e\to0$. The nested arrays are two separate tests of one label. The same-site disjointness assumption of that lemma applies only between distinct labels within a single test. Choose $H/p_B\to0$, $L^{-1}\to0$ and align the endpoints of $I^0$ and its periodic strips on the mesh. At main occurrences impose the same tests on the ordinary symbols of weights $\kappa_v=(1-\sum_j e^{-X_j})b_v$ including for every fresh marked occurrence. We impose $H/u\to0$, $L^{-1}\to0$ and $e\to0$ also along the fresh main entries, including the repeated marked depth. We may prescribe uniform small upper bounds on these three numbers from the start. In addition to the original conditions require for the normalized winning mask $X$
\begin{equation*}\tag{3.d}\label{freqtarget}
 \left||X|-q\big(a_B b_B+B^{-1/2}(1-a_B b_B)\big)\right|\le q/B ,
\end{equation*}
and require that every horizontal interval of length $p_B/B^2$ in $(0,u)$ meet the winning set. Require also that the winning length outside $K^0$ be at most $2q_0u$ and the winning length in the last $2p_B/B^2$ of the retained part of each period, summed over all periods, be at most $4qu/B^2$.

These finite requirements are simultaneous. At each site use the three weights $q_0,q-q_0,1-q$ for both wins, only the larger win, and neither. Use their product over sites. The actual one-site weights are at most $1/B$, so all the original upper comparisons have the required margin. The positive minimum weight $q_0$ supplies the difference and no-gap tests at fixed parameters. For the latter it suffices to test all runs of $\lfloor p_B/(2B^2\Delta)\rfloor$ sites. The interval counts above have the stated margins about their weighted means, up to endpoint errors tending to zero with $\Delta$. In the finite averaging argument of Appendix~\ref{bands} and the periodic comparison following Lemma~\ref{gridnear}, first fix the physical lengths, $H,L$ and the tolerances, then decrease $\Delta$. The main tests use the original symbol weights. At each entry the total weight of failed tests tends to zero. By \eqref{freqtarget}, $B|X|\to c$. If $c=1/2$ the extra term $B^{-1/2}(1-a_B b_B)$ exceeds $1/B$ eventually since $ab<1$. Thus even in this case the lower frequency condition is satisfied.

\subsection{The lower bound at every diameter}

Fix $r>0$ and $t>1$. For every sufficiently large $B$ take an exact-diameter crop from each list, of sides $u_1,u_2\to r/\sqrt d$ by \eqref{bandspan}. Place the two long intervals $I^0$ with left ends at zero, and use transverse origin zero. Their periods agree including the phase. Set $u_*=\max(u_1,u_2)$. Let the input occupy the first fraction $b_B$ of every period in $(0,a_Bu_*)$, times $(0,u_*)^{d-1}$. Its measure is $a_B b_B u_*^d$.

Sweep each crop to the right by all amounts in $[0,2p_B/B^2]$. The part outside the input is confined to the background outside the retained strips and their terminal pieces just estimated. Its measure is at most $(2q_0+4q/B^2)u^d$, whereas the crop has measure at least $(1-4/B)u^d/(2B)$. Thus the missing fraction is $O(B^{-1/2})$ uniformly in the sweep, using the full frequency and crop bounds. All these translates are active for large $B$. In each truncated interval, except within $p_B/B^2$ of its left end, a point has a preceding interval of length $p_B/B^2$ within the truncation. This interval contains a win by the no-gap condition, so the sweep covers the point. Cropping removes horizontal length at most $2u_i/B^2$ at the ends in total. Hence the union covers the two enclosing cubes up to $o(u_*^d)$. The volume of the union of the two cubes divided by $u_*^d$ tends to $2-a$. Consequently
\begin{equation*}\tag{3.e}\label{julower}
                    \Phi_{\{r\}}(t)\ge (2-a)/(ab)=s .
\end{equation*}
The choice of $B$ may depend on $r,t$. The resulting bound is the same for every $r,t$.

\subsection{The exceptional auxiliary members}

We prove the upper bound on a finite active list on $E$ at density $1-\delta$, where $0<|E|<\infty$. Use a Borel representative of $E$ for the slice arguments, which leaves every volume test unchanged. A tail means the auxiliary occurrences with $B\ge m_0$ including copies. Constants can depend on $a,b,c,d$. For every active crop or full auxiliary member,
\begin{equation*}\tag{3.f}\label{missparent}
                |A_Q\setminus E|\le(\delta+4/B)|A_Q|
                          \le C_1(\delta+4/B)q u^d .
\end{equation*}

\begin{lemma}[Concentration on the periodic portions]\label{perexcept}
Fix $\gamma>0$. Call a tail member exceptional if $|K_Q\setminus E|>\gamma u^d$. Given any $\varepsilon>0$, for all sufficiently large $m_0$ and all sufficiently small $\delta>0$ the union of the exceptional parents adds at most $\varepsilon|E|$ outside $E$.
\end{lemma}
\begin{proof}
The argument centers in the horizontal direction only. Fix $0<\lambda<1/4$. At each occurrence partition the origins by their horizontal intervals of length $u/2$, their horizontal mesh bins of length $\Delta$, and their transverse bins of side $\lambda u$. All partitions start at zero. Keep one representative in each occupied intersection from the exceptional list. For a representative $i$ round just its horizontal origin down to the $h=\Delta/L$ grid. Inside its rounded union of horizontal strips take the union $D_i$ of all whole dyadic $H$-intervals, up to endpoints. Let $f_i$ be the rounded translate of $W^1$ restricted to $D_i$, times the indicator of the actual transverse cube. With horizontal $H$-averaging $A_H$, put $g_i=f_i-A_H f_i$.

The strip loss in horizontal length from rounding and the coarse boundaries is $O((H+h)u/p_j)$. On the retained product the average $A_H f_i$ lies between $(1-e)q$ and $(1+e)q$. Before rounding, the winning cells in the strips are actual parent cells. Moving them by at most $h$ costs at most $C q u^d/L$ in symmetric difference, by summing over whole mesh cells. Thus \eqref{missparent} gives
\[
 \int_E g_i
 =\int_{E^c}(A_Hf_i-f_i)
 \ge qu^d\big[(1-e)(\gamma-O(H/p_j))-C_2(\delta+4/B+1/L)\big]
 \ge \gamma q u^d/2
\]
on increasing $m_0$ and decreasing $\delta$. This step uses the specified small ratio $H/p_j$.

Within one horizontal interval of length $u/2$ and one transverse bin, separate the two parities of the horizontal mesh bins. At a fixed mesh phase distinct representatives in one such group read incongruent offsets modulo $u/\Delta$, by their separation of at least $\Delta$ after rounding and their span at most $u/2+h$. The periodic two-site test on each common coarse interval and subtraction of the two means give
\[
              \int g_i g_j\le3e q^2 u^d \quad(i\ne j),\qquad
              \int g_i^2\le2q u^d .
\]
Transverse intersections only decrease the upper bound. If $B'$ is the sum of the $q$'s in this group, the union of the supports has volume $O_d(u^d)$. By Cauchy--Schwarz,
\[
             \gamma^2(B')^2\lesssim_d B'+ e(B')^2 .
\]
Hence $B'\lesssim_d\gamma^{-2}$ for sufficiently small $e$ and the squared norm of the group sum is $O_d(B'u^d)$. Groups at one occurrence have support multiplicity $O_d(\lambda^{1-d})$. The sums at distinct occurrences are orthogonal, since on each horizontal slice they are constant on their fine cells and have zero mean on their coarse cells. With $S=\sum_i q_i u_i^d$ over all representatives, another application of Cauchy--Schwarz gives
\begin{equation*}\tag{3.g}\label{stripsum}
                     S\lesssim_d \gamma^{-2}\lambda^{1-d}|E| .
\end{equation*}

In each occupied intersection use now the two extreme actual horizontal origins and their full parents. Their union $F_0$ over all intersections satisfies
$|F_0\setminus E|\le 2C_1(\delta+4/m_0)S$ by \eqref{missparent}. On each mesh cell the two extreme translates cover every intervening horizontal translate. Enlarging their transverse cubes by $\lambda u$ on each face therefore covers the entire exceptional union up to null sets. If $d>1$, at each horizontal point use \eqref{boxnear} in dimension $d-1$ since every enlarged transverse cube has $F_0$-density above $(1+3\lambda)^{-(d-1)}$ there. The excess is $O_d(\lambda^{1/(d-1)})|F_0|$. In dimension one no enlargement is used. Choose $\lambda$ small first and then $m_0$ large and $\delta$ small in \eqref{stripsum} and the bound for $F_0$. This proves the lemma.
\end{proof}

\subsection{A portion of the input and the remaining parents}

Use the nonexceptional tail members only for the moment. Let $U$ be the union of their enclosing cubes. For each such cube call a transverse point good if it lies in its transverse factor and the missing length of its horizontal strips there is at most $\sqrt\gamma\,u$. The bad fraction in that factor is at most $\sqrt\gamma$. Let $U_g$ be the union of the cubes restricted to their respective good transverse points. Then
\begin{equation*}\tag{3.h}\label{Ugood}
                |U|\le (1+o_{\gamma\to0}(1))|U_g|
\end{equation*}
by \eqref{boxnear} on the transverse slices, using deficit $2\sqrt\gamma$ there. In dimension one $U_g=U$. On each horizontal slice let $V$ be the union of the long intervals from the good cubes on that slice, using also $V$ for the assembled set. The interval halo estimate in Appendix~\ref{origjump}, applied at any density below $a$ and then by a limit, gives
\[
                        |U_g|\le(2/a-1)|V|.
\]

On each such slice reduce the long intervals to a minimal subcover of $V$. Its multiplicity is at most two. Among three intervals through a point, the two with extreme left and right endpoints cover the third, and if one interval has both extremes it contains the others. In decreasing order of length assign each interval its portion still uncovered by earlier intervals. This portion is an interval up to endpoints, since every earlier interval meeting it before subtraction can only cut off an end or cover it entirely. Keep from each assigned portion its own periodic strips, and denote the resulting set by $G$. All these choices are measurable by fixed tie rules on a finite list. In any interval of length $l$ the retained length for an uninterrupted periodic pattern differs from $b_B l$ by at most $2p_j$. Since the sum of the selected lengths on the slice is at most twice the length of $V$ there, integration yields
\[
 |G|\ge (b-O_a(1/m_0))|V|,\qquad
 |G\setminus E|\le (2/a)\sqrt\gamma\, |V| .
\]
Put $F_1=E\setminus G$. More explicitly, for $d>1$ let $T_\gamma=C_{\rm int}(1-(2\sqrt\gamma)^{1/(d-1)})^{d-1}$, and take $T_\gamma=1$ for $d=1$. The discrepancy sum is at most $4|V|/(a m_0)$, so for positive denominator
\[
 |U|\le\frac{T_\gamma(2/a-1)}
                  {b-4/(a m_0)-2\sqrt\gamma/a}\,|E\cap G|.
\]
In particular, as $\gamma$ decreases to zero and $m_0$ increases,
\begin{equation*}\tag{3.i}\label{Gcovers}
                    |U|\le(s+o(1))|E\cap G| .
\end{equation*}

We need a second estimate on $G$. Let $i$ be a main occurrence or an auxiliary one with $B_i<m_0$. Remove from consideration any such full parent whose enclosing cube meets a nonexceptional tail cube $Q_j$ with $u_i\le u_j/B_j$. The removed union lies in the union of the concentric $(1+2/m_0)$-dilations of the cubes defining $U$. Its part outside $U$ is $o_{m_0\to\infty}(1)|U|$ by \eqref{boxnear} in dimension $d$ at the strictly smaller density $(1+3/m_0)^{-d}$. For each remaining full parent and each of its horizontal mesh cells $T$ on a slice inside that parent,
\begin{equation*}\tag{3.j}\label{parcell}
                        |G\cap T|\le(b+C_a/m_0)|T|
\end{equation*}
in one-dimensional measure on the slice. Indeed each selected long interval meeting $T$ now has $p_j\le |T|/B_j$ by \eqref{periodgap}. For those contained in $T$, use also $p_j\le |I^0_j|/(a B_j)$ and multiplicity two. At most four others cross the two ends. On the contained intervals the sum of discrepancies is at most $4|T|/(a m_0)$, and on the crossing intervals at most $8|T|/m_0$. Using $b_B\le b+1/m_0$ proves \eqref{parcell} with $C_a=9+4/a$.

\begin{lemma}[The full parents left over]\label{oldparents}
Fix $\eta>0$. By taking the initial main depths (including the marked depth) and auxiliary parameters sufficiently large, and imposing sufficiently small initial grid tolerances, the following holds for each fixed $m_0$ and sufficiently small $\delta$. For the union $W$ of any sublist of full parents of active main members and active auxiliary members with $B<m_0$,
\[
                          |W\setminus E|\le\eta |W|.
\]
These initial choices can be made independently of $m_0$.
\end{lemma}
\begin{proof}
Use $E_0=E\cap W$ as input. Index the full parents as $S_i\times T_i$, with $S_i$ horizontal, $T_i$ the transverse cube and $u_i$ the physical side. In a main parent of depth $D$ the missing fraction is at most $\delta+1/D$. For Lemma~\ref{gridnear} use the ordinary array of weight $\kappa_i\asymp |S_i|/u_i$ as the reserve. In each auxiliary parent use $W^0$ of weight $\kappa_i=q_0$ throughout the horizontal interval. By \eqref{missparent}, for an active crop or full auxiliary region,
\[
 \frac{|(S_i\times T_i)\setminus E_0|}{\kappa_i u_i^d}
   \le C_1\left(\delta\sqrt B+4/\sqrt B\right)
   \le C_1\left(\delta\sqrt{m_0}+4/\sqrt{B_{\min}}\right).
\]
This uses the full parent even if an endpoint piece is arbitrarily short. For both kinds of parents we have the common normalized upper bound
\[
 \alpha_*=C_3\left(\delta(1+\sqrt{m_0})+1/D_{\min}+4/\sqrt{B_{\min}}\right).
\]

Take $r_0$ small in the quantitative part of Lemma~\ref{gridnear} with $k=1$ and normalized box $(0,1)$, so that $1+C r_0\le\sqrt{1+\eta}$. Impose $e\le c_1 r_0^2$, $H/u\le c_2 r_0$ and $1/L\le c_1 r_0$ for sufficiently small absolute constants. These numerical conditions are imposed from the first entry. For $d>1$ choose $0<\theta<1/4$ with
\[
    C_{\rm int}\big(1-(2\theta)^{1/(d-1)}\big)^{d-1}\le\sqrt{1+\eta}.
\]
For $d=1$ use $\theta=1/4$. First take the starting depth and auxiliary parameter so that
\[
 C_3(1/D_{\min}+4/\sqrt{B_{\min}})\le\theta r_0^3/2 .
\]
Only after the cutoff is fixed impose $\delta\le\theta r_0^3/(2C_3(1+\sqrt{m_0}))$. Thus $\alpha_*\le\theta r_0^3$. The initial choices are uniform in $m_0$, while the final deficit may depend on it.

Suppose $d>1$ and put
\[
 T_i^+=\{x'\in T_i:\ |S_i\setminus(E_0)_{x'}|\le r_0^3\kappa_i u_i\},
 \qquad Z=\bigcup_i S_i\times T_i^+ .
\]
Then $|T_i\setminus T_i^+|\le\theta |T_i|$ by integration. A slice of zero input measure retains no factor, since averaging the one-site test over the period gives $|S_i|\ge(1-e)\kappa_i u_i>r_0^3\kappa_i u_i$. On every other relevant slice Lemma~\ref{gridnear} applies, so $|Z|\le(1+C r_0)|E_0|$. To check uniformity, for the fixed cutoff the size ratio $|S_i|/(\kappa_i u_i)$ is bounded by $O(1+\sqrt{m_0})$. The numerical proof of that lemma in dimension one uses only the moved reserve in \eqref{centerpos} and the actual missing length in units of $\kappa_i u_i$ in the two-extreme estimate. Neither constant uses this size ratio.

For each horizontal point of $S_i$ the slice of $Z$ contains $T_i^+$. Thus the corresponding slice of $W$ is covered by the transverse box halo at deficit $2\theta$. Integration of \eqref{boxnear} gives
$|W|\le\sqrt{1+\eta}|Z|\le(1+\eta)|E_0|$. For $d=1$ apply the horizontal estimate directly since $\alpha_*<r_0^3$. Subtracting $|E_0|$ proves the assertion in either case.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{equalrange}]
Choose $\eta<(1-b)/8$ so small that $1+8\eta/(1-b)<s$, and use Lemma~\ref{oldparents} with these initial choices. Apply it to the parents remaining after the removal preceding \eqref{parcell}. On each horizontal slice their mesh cells have a disjoint subcollection whose triples cover the union there, by decreasing-length selection. By \eqref{parcell}, for large $m_0$ at least $(1-b)/2$ of each selected cell lies outside $G$. Therefore
\[
 |W\setminus G|\ge (1-b)|W|/6 .
\]
Taking $\eta\le(1-b)/24$ as well, we get
\[
 |F_1|\ge |W\setminus G|-|W\setminus E|\ge (1-b)|W|/8,\qquad
                    |W\setminus E|\le \frac{8\eta}{1-b}|F_1|.
\]
The ordinary cubes add $o_{\delta\to0}(1)|E|$ outside $E$ by \eqref{boxnear}. Combining the exceptional estimate, the dilation cost and \eqref{Gcovers}, the volume of the original output list is at most
\[
       (s+o(1))|E\cap G|
          +\left(1+\frac{8\eta}{1-b}\right)|F_1|+o(1)|E|.
\]
Here $G\subset U$, so including $E$ costs at most $|F_1|$ beyond $U$. For any prescribed error first take $\gamma$ small, then the auxiliary transverse bin width in Lemma~\ref{perexcept} small, then $m_0$ large, and finally $\delta$ sufficiently small. The basis was fixed before these choices. This proves $C\le s$ by finite exhaustion. By \eqref{julower}, $s\le J_1\le C$, and every nonempty restriction lies between $s$ and $\Phi(t)$. The claimed uniform limit follows.
\end{proof}

\begin{remark}
For example, $c=1/2$, $a=1$, $b=1/2$ give $C=J_1=2$. At the same limiting frequency the two end intervals in Proposition~\ref{jumpchoices} with its interval length $1/2$ give $J_1=3<C$. Thus the limiting frequency alone does not determine equality. Section~\ref{criterionsec} gives a necessary and sufficient condition for an individual array.
\end{remark}

\section{A criterion for an individual array}\label{criterionsec}

Theorem~\ref{equalrange} allows the arrays to vary. Fix now all the data of one realization of Appendix~\ref{bands}, including its copies. We give a necessary and sufficient test using volumes of finite unions. It has no unknown halo constant and involves no measurable input sets. We then give a second form using just the full main parents and their ordinary and rare pieces. The criterion involves arbitrarily large finite lists. A finite prefix cannot in general decide equality.

\smallskip\noindent\emph{Which construction is being tested?}
Appendix~\ref{bands} builds three nested translation-invariant bases. A horizontal mask records the open mesh cells that carry a label. Each winning cell is multiplied by a transverse cube, omitted in dimension one. A single-label auxiliary mask supplies its full parent and all the end cuts in \eqref{bandspan}. A main mask for a given label has ordinary cells and rare cells in several columns. Every basis contains the large subsets in \eqref{bandvariants} preserving the parent's diameter. These subsets cap the mass of all but one rare column. All three bases also contain ordinary cubes, and every allowed shape may be translated. Entire finite stages recur at smaller and larger scales. The bases differ in which full main parents are separately included. Lemma~\ref{bandrecover} explains why their indicator tests agree, even though their differentiation properties can differ. We keep the original single-label construction throughout. In particular, the comparison uses exactly the variants in \eqref{bandvariants}.

The comparison here is within their common indicator theory. Write $C_r=\lim_{t\downarrow1}\Phi_{\{r\}}(t)$. Each auxiliary crop is counted as a single member, including when the truncated mask is disconnected. The unrestricted constant $C$ allows regions of different diameters to act on one set. Equality with $J_1$ asks whether \emph{every} fixed diameter attains this right limit.

\subsection{The sublist criterion}

Take the common subfamily consisting of cubes, auxiliary parents and crops, and all main variants, including at marked occurrences, with every translate. Omit separately adjoined main parents. A parent satisfying \eqref{bandvariants} is still available as a variant. Write $\mathcal A$ for this collection. By \eqref{bandidentity} and Lemma~\ref{bandrecover} the optional full main parents do not change any of the indicator halos. For a finite list $L$ write $U_L$ for its union and put $U_\varnothing=\varnothing$. If $L$ is nonempty and $n\ge3$ is an integer, set
\begin{equation*}\tag{4.a}\label{sublistvalue}
  g_n(L)=\max_{S\subseteq L}
       \frac{|U_S|-n^{-2}\sum_{R\in S}|R|}{|U_L|}.
\end{equation*}
A sublist is a subset of the indices, so the definition allows repetitions. A list at $r$ has all diameters exactly $r$. A general list may mix diameters.

\begin{theorem}[Criterion for a fixed array]\label{arraycriterion}
For the given array $C=J_1$ if and only if the following statement holds for every pair of rational numbers $0<q_0<q_1<1$.
\begin{quote}
If at some diameter $r>0$ and some $n\ge3$ every nonempty finite list at $r$ has a sublist with
\[
       |U_S|\ge q_1 |U_L|+n^{-2}\sum_{R\in S}|R|,
\]
then for some integer $N\ge3$ every nonempty finite general list has a sublist with
\[
       |U_S|\ge q_0 |U_L|+N^{-2}\sum_{R\in S}|R|.
\]
\end{quote}
Equivalently $C>J_1$ precisely when, for some such $q_0,q_1$, a diameter and an integer witness the premise, while for each $N$ there is a finite general list on which \emph{all} sublists fail the second inequality.
\end{theorem}

The two integers can differ. The sublist is allowed to depend on the list. The only quantities in either test are individual volumes and union volumes of boxes or finite unions of boxes.

\begin{lemma}[A reciprocal formula]\label{recipcover}
For any nonempty family $\mathcal D$ of bounded nonempty open sets with finite halos put $g_n(\mathcal D)=\inf_{L\subset\mathcal D}g_n(L)$, where the lists are finite and nonempty. Then
\begin{equation*}\tag{4.b}\label{greedysqueeze}
 \frac{1-1/n}{\Phi_{\mathcal D}((1-2/n)^{-1})}
 \ \le\ g_n(\mathcal D)\ \le\
 \frac{1}{\Phi_{\mathcal D}((1-1/n^2)^{-1})}.
\end{equation*}
In particular $g_n(\mathcal D)$ increases to $1/\Phi_{\mathcal D}(1+)$.
\end{lemma}
\begin{proof}
Start from an empty selection and scan $L$ in any order. Keep a member $R$ exactly when it adds more than $|R|/n$ to the selected union. For the final union $F$ and selected sublist $S$ we have
\[
  \sum_{R\in S}|R|\le n|F|,\qquad
             |R\setminus F|\le |R|/n\quad(R\in L).
\]
The second assertion holds also for skipped members by monotonicity of the union. Every member is therefore strictly active on $F$ at density $1-2/n$. Thus $|U_L|\le\Phi_{\mathcal D}((1-2/n)^{-1})|F|$, and the numerator in \eqref{sublistvalue} for this $S$ is at least $(1-1/n)|F|$.

Conversely, if all members of a finite list are active on $E$ at density $1-1/n^2$, then for every sublist
\[
      |U_S|\le |E|+\sum_{R\in S}|R\setminus E|
                      \le |E|+n^{-2}\sum_{R\in S}|R|.
\]
Hence $g_n(\mathcal D)\le |E|/|U_L|$. The open output is exhausted in measure by finite subunions. Taking the supremal output ratio gives the upper bound. Monotonicity in $n$ and the two bounds prove the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arraycriterion}]
Write $\mathcal A_r$ for the members at diameter $r$. Both $\mathcal A$ and each $\mathcal A_r$ are nonempty, since cubes of all sizes occur. By monotonicity $C_r=\inf_{t>1}\Phi_{\{r\}}(t)$ and
\[
 J_1=\inf_{t>1}\inf_{r>0}\Phi_{\{r\}}(t)
      =\inf_{r>0}C_r .
\]
Here two infima commute. No regularity in $r$ is involved. By Lemma~\ref{recipcover},
\begin{equation*}\tag{4.c}\label{reciparray}
         1/C=\sup_{n\ge3}g_n(\mathcal A),\qquad
         1/J_1=\sup_{r>0}\sup_{n\ge3}g_n(\mathcal A_r).
\end{equation*}
The left value cannot exceed the right one. If they agree, the premise gives $1/C\ge q_1>q_0$, which gives the conclusion at some $N$. If they differ, choose $1/C<q_0<q_1<1/J_1$. Some $r,n$ satisfy the premise and every $N$ fails the conclusion. This proves the equivalence. The strict slack between the rational thresholds avoids any assumption that a supremum is attained.
\end{proof}

\begin{corollary}[One scan of an ordered list]\label{onescan}
In the criterion one may replace $g_n(L)$ by $|F|/|U_L|$ from the scan in Lemma~\ref{recipcover}, with the order specified as part of each list. One may also use the maximum relative volume of a subunion subject to $\sum_{R\in S}|R|\le n|U_L|$.
\end{corollary}
\begin{proof}
The scan is feasible for the latter maximum and gives the same lower estimate without the factor $1-1/n$. On a list active at deficit $\delta$, every feasible subunion has measure at most $|E|+n\delta|U_L|$. For fixed $n$ take finite exhaustion and then $\delta\downarrow0$. The infima over lists for both versions lie between $1/\Phi_{\mathcal D}((1-2/n)^{-1})$ and $1/\Phi_{\mathcal D}(1+)$. Their suprema over $n$ give the same two reciprocals in \eqref{reciparray}, without requiring monotonicity of the scan.
\end{proof}

\subsection{Eliminating all the main variants}

A fixed parent can have infinitely many admissible variants. The following reduction replaces their descriptions by finitely many rows. It also gives a linear program in place of the search over sublists.

Use lists of translated outputs $R_i$ in physical units. Give each item a weight $b_i>0$ and rows $(H_{iS},e_{iS})$ with $H_{iS}\subseteq R_i$. For cubes, auxiliary parents and crops take the member itself for $R_i$, let $b_i=|R_i|$ and use just $(R_i,0)$. For a main label of depth $D$ take its entire parent $R_i$, set $b_i=(1-1/D)|R_i|$, and choose one distinguished column $k_i$ as part of the item. With ordinary part $P_i$, rare pieces $C_{ij}$ and physical caps $a_{ij}=c_j|R_i|$ from \eqref{bandvariants}, use one row per subset $S$ of the other columns,
\begin{equation*}\tag{4.d}\label{cutrows}
 H_{iS}=R_i\setminus\bigcup_{j\in S}C_{ij},
 \qquad e_{iS}=|H_{iS}|-b_i+\sum_{j\in S} a_{ij}.
\end{equation*}
In particular $e_{iS}\ge0$ since $|P_i|>b_i$.

\begin{lemma}[Exact activity of a main output]\label{variantreduction}
Let $0<\alpha<1$. Some variant with column $k_i$ has density greater than $\alpha$ on $E$ if and only if
\begin{equation*}\tag{4.e}\label{cappedcapture}
 |E\cap P_i|+|E\cap C_{ik_i}|
     +\sum_{j\ne k_i}\min\{|E\cap C_{ij}|,a_{ij}\}>\alpha b_i .
\end{equation*}
When this holds, the union of such active variants contains every point of $R_i$. For either kind of item the activity condition is equivalently
\begin{equation*}\tag{4.f}\label{rowactivation}
       |H_{iS}\setminus E|<e_{iS}+(1-\alpha)b_i
                                  \qquad\text{for all its rows}.
\end{equation*}
\end{lemma}
\begin{proof}
Every variant has volume greater than $b_i$, and the left side of \eqref{cappedcapture} bounds its captured mass. Conversely, decrease the positive caps slightly so that the inequality remains strict. By nonatomicity collect a subset of $E\cap R_i$ of mass $m>\alpha b_i$ respecting the smaller caps. Choose $b_i<v<\min\{|P_i|,m/\alpha\}$. If necessary trim the collection to mass $v$. Otherwise fill to mass $v$ from the unused portion of $P_i$. This set captures at least $\min(m,v)>\alpha v$.

Approximate in measure by intersections with finite unions of rational open boxes in normalized coordinates, undoing the physical translation and scaling. The margins in volume, activity and every original cap are positive. Tiny additional boxes at any prescribed observer in $R_i$ and at two points realizing the diameter of $\overline{R_i}$ preserve these margins. The latter two points lie in the closure of the resulting variant. Thus the diameter is exact and the observer is recovered. Finally the left side of \eqref{cappedcapture} is the minimum over $S$ of $|E\cap H_{iS}|+\sum_{j\in S}a_{ij}$. Moving terms gives \eqref{rowactivation}. For the first kind of item this is the ordinary density test.
\end{proof}

For a list $\mathcal L$ of these items put $U=\bigcup_i R_i$. Define the fraction covered, with the row allowances subtracted, by
\begin{equation*}\tag{4.g}\label{covervalue}
 p_n(\mathcal L)=\frac1{|U|}
 \max_{\substack{\lambda_{iS}\ge0\\
       \sum_{i,S} b_i\lambda_{iS}\le n|U|}}
 \left\{\int_U\min\left(1,\sum_{i,S}\lambda_{iS}\ind_{H_{iS}}\right)
                   -\sum_{i,S} e_{iS}\lambda_{iS}\right\}.
\end{equation*}
On each membership atom replace the minimum in the integral by a variable bounded above by one and by the sum of weights on the atom. This gives a finite linear program on the intersection volumes. For example, for a single main item its value is $b_i/|R_i|=1-1/D$. Weight one on the empty-subset row attains this value. The bound from above follows by taking input of volume $b_i$ entirely inside $P_i$ in the dual formula below.

\begin{proposition}[Criterion using the full parents]\label{parentcriterion}
Theorem~\ref{arraycriterion} and \eqref{reciparray} hold with the new lists and $p_n$ in place of $g_n$. In the premise and conclusion a list passes at $q$ when $p_n(\mathcal L)\ge q$ at the indicated budget.
\end{proposition}
\begin{proof}
For $0\le f\le1$ constant on the membership atoms in $U$, define
\[
   \Delta_{\mathcal L}(f)=
       \max_{i,S}\frac{\big(\int_{H_{iS}} f-e_{iS}\big)_+}{b_i}.
\]
The rows include $R_i$ itself, so their atoms partition all of $U$. The function $f$ represents the \emph{missing} fraction on each atom. Then
\begin{equation*}\tag{4.h}\label{rowdual}
 1-p_n(\mathcal L)=
       \max_{0\le f\le1}
        \left(\frac{\int_U f}{|U|}-n\Delta_{\mathcal L}(f)\right).
\end{equation*}
Indeed maximize
$\int_U f-\sum_{i,S}\lambda_{iS}(\int_{H_{iS}} f-e_{iS})$
over the finite cube of atom values and minimize over the compact simplex in \eqref{covervalue}. The orders agree by finite minimax. Indeed both polytopes are convex hulls of finite sets of vertices and the objective is affine in each variable, so the matrix game on those vertices has exactly these mixed payoffs. Maximizing first gives the uncovered volume plus the row charges. Minimizing first puts the whole budget on a row of largest positive excess per unit weight, or uses zero if there is none. Division by $|U|$ gives \eqref{rowdual}. Nonatomicity realizes all these fractions by subsets. For the single-item example take the atom averages of the missing indicator. The excess is zero because every row contains the chosen input.

Write $P_n(I)$ for the infimum over the new lists with diameters in $I\ne\varnothing$. For $0<\delta<1$ and $n\ge3$,
\begin{equation*}\tag{4.i}\label{rowbounds}
 \frac{1}{\Phi_I((1-1/n)^{-1})}\le P_n(I)
          \le\frac{1}{\Phi_I((1-\delta)^{-1})}+n\delta .
\end{equation*}
In fact a positive maximizing value in \eqref{rowdual} forces $\Delta_{\mathcal L}(f)<1/n$ since $\int_U f\le |U|$. Realize the missing fractions by $F\subset U$ and put $E=U\setminus F$. Then $p_n=|E|/|U|+n\Delta_{\mathcal L}(f)$. By \eqref{rowactivation} every output is active on $E$ and the empty-subset row forces $|E\cap R_i|>(1-1/n)b_i>0$. Thus $|U|\le\Phi_I((1-1/n)^{-1})|E|$. A zero maximum is harmless. Conversely, for an input at deficit $\delta$ every active finite list in the common subfamily (sufficient by Lemma~\ref{bandrecover}) can be enlarged to a list of the indicated outputs, by Lemma~\ref{variantreduction} with a valid choice of distinguished column for each variant. For its missing fractions $\Delta_{\mathcal L}(f)<\delta$. Hence $p_n\le |E|/|U|+n\delta$ by \eqref{rowdual}. Finite exhaustion proves the right inequality. Taking $\delta\downarrow0$ first at fixed $n$, then $n\to\infty$, proves the reciprocal formulas and the criterion.
\end{proof}

\subsection{One-dimensional tests and the continuum of diameters}

The next form of the criterion uses squared diameters $h=r^2$. It avoids a search over arbitrary real translations and arbitrary real radii. Retain the distinction between an interval of radii and an individual endpoint.

For $r>0$ let $\mathcal H_r$ consist of all translates of the horizontal factors of cubes and auxiliary regions of diameter $r$. In particular the interval of length $r/\sqrt d$ is available. The following identities refer to the original construction, with dyadic rational physical sides and meshes.

\begin{lemma}[Reduction off the main diameters]\label{horizjump}
Put $\kappa_r=\Phi_{\mathcal H_r}(1+)$. Then $\kappa_r\le C_r$. Equality holds if $r$ is not the diameter of a main parent. In particular it holds whenever $r^2$ is irrational.
\end{lemma}
\begin{proof}
Given a finite active horizontal list on $F$, use $F\times(0,L)^{d-1}$, where $L$ is at least the largest transverse side of that list. Slide each transverse cube through all positions inside $(0,L)^{d-1}$. The average is unchanged and the whole transverse factor is covered. This proves the lower comparison even before taking right limits.

Away from main diameters all members are products. Use a Borel representative of the input, which leaves all averages unchanged. For $d\ge2$ and a finite list active at deficit $\delta$, retain in each product the transverse points where the horizontal deficit is below $\delta^{1/d}$. The omitted transverse fraction is less than $\delta^{(d-1)/d}$. The retained union has volume at most $\Phi_{\mathcal H_r}((1-\delta^{1/d})^{-1})|E|$ by horizontal integration. At any fixed horizontal point of a product its transverse cube has density greater than $1-\delta^{(d-1)/d}$ in the corresponding slice of this union. Thus \eqref{boxnear} in dimension $d-1$ bounds the additional factor by $C_{\rm int}(1-\delta^{1/d})^{d-1}$. Pass to the limit. For $d=1$ the reduction is immediate. A main parent has squared diameter equal to its squared horizontal span plus $(d-1)u^2$, a rational number. All its variants preserve that diameter.
\end{proof}

Here are explicit countable tests. Take integers $N,n\ge3$ and rational $0<q<1$. Use the penalized volume expression \eqref{sublistvalue}, so a strict upper bound for a finite list persists under small continuous motions. An unrestricted certificate at $N,q$ is a general list with rational translations, rational cube sides and rational normalized crop endpoints, using the original rational descriptions for main variants, for which $g_N<q$. For each $n,q$ make a countable collection $\mathcal K_{n,q}$ of closed subsets of the positive $h$-axis by the following two rules.

\begin{enumerate}
\item Include the singleton $\{h\}$ for positive rational $h$ if a finite list at $\sqrt h$ has $g_n<q$. Use rational translations, the prescribed cube side $\sqrt{h/d}$ and the original rational descriptions of main variants. For a crop of physical side $u$ take a rational normalized left endpoint $l$, and right endpoint
\begin{equation*}\tag{4.j}\label{cropmotion}
                l+\sqrt{h/u^2-(d-1)} .
\end{equation*}
Require both endpoints in the winning open set and the difference in the closed allowed span interval. Allow all eligible full auxiliary parents. Use main regions only as variants with a specified distinguished column.
\item Include closed positive intervals with rational endpoints on which one finite list of actual $d$-dimensional products at $\sqrt h$ has $g_n<q$ throughout. Use fixed rational translation vectors, cubes of side $\sqrt{h/d}$ and moving crops \eqref{cropmotion} with rational $l$ and unchanged transverse sides $u$. Use only strictly interior allowed spans, with both endpoints inside their prescribed open cells. Neither a full auxiliary parent nor a main region is used in this rule.
\end{enumerate}

Both rules use finite calculations. For a fixed list a union volume is a finite sum of intersection volumes by inclusion and exclusion. A box intersection uses maxima and minima of endpoints and positive parts of differences. In the interval rule it suffices to certify each strict inequality by rational upper and lower bounds over the interval. One may subdivide it finitely and bound all square roots by rational bracketing. On any compact interval of strict validity these enclosures become arbitrarily accurate as the subdivision and brackets are refined, by continuity of the finitely many operations and positivity of the denominator. Equivalently, include just the intervals furnished with such finite bounds. At a singleton the span test includes equality and is checked by squaring. The diameter of a main variant can be checked on the closure of finitely many rational boxes after intersection with the parent. The strict cap inequalities can be certified by rational bounds on the exponentials. For each strict numerical test include a finite precision and rational enclosures in the certificate. Reject enclosures that do not prove the inequality at that precision. Other precisions are enumerated separately. Valid strict tests admit such enclosures, for example by the convergent exponential series with a geometric bound on the remainder after the term ratios fall below one half. No decision about equality of arbitrary computable reals is required. Each candidate check uses only finitely many entries of the given array.

To verify completeness of the tests, strict inequalities on $g_n$ concern only finitely many sublists. The volumes are continuous in symmetric difference. General lists can therefore be approximated by the rational choices above. If the span is an endpoint of its range, perturb it toward the interior, keeping each endpoint within its open winning cell. At fixed $h$ the left endpoint alone is varied, preserving the exact span. At irrational $h$ no full auxiliary parent or main parent can occur, and neither end of the allowed span range can be attained since the corresponding squared diameters are rational. Thus a strict witness at that $h$, after rational approximation of the free coordinates, persists on a closed interval with rational endpoints containing $h$ in its interior. Conversely each successful check gives an actual list at every squared diameter certified. We have proved, at each fixed order,
\begin{equation*}\tag{4.k}\label{fixedorder}
 h\in\bigcup\mathcal K_{n,q}\quad\Longleftrightarrow\quad
                     g_n(\mathcal A_{\sqrt h})<q .
\end{equation*}
Here and below $g_n$ on a family denotes the infimum over finite nonempty lists. Using the full products in the interval rule avoids any finite-order identification with horizontal scores. Lemma~\ref{horizjump} compares the right limits.

\begin{theorem}[Countable form of the test]\label{countcriterion}
For the fixed array, $C=J_1$ if and only if for every rational $0<q_0<q_1<1$ the following holds. If there is an unrestricted certificate at $N,q_0$ for each integer $N\ge3$, then for each integer $n\ge3$ the sets in $\mathcal K_{n,q_1}$ cover $(0,\infty)$.
\end{theorem}
\begin{proof}
The antecedent gives $1/C\le q_0$ by \eqref{reciparray}. In case of equality of the right limits, every $C_r$ equals $C$, by $J_1\le C_r\le C$. For each $n$ we have $g_n(\mathcal A_r)\le1/C_r\le q_0<q_1$ by Lemma~\ref{recipcover}. Now \eqref{fixedorder} gives the covering.

Conversely, if $C>J_1$, take $1/C<q_0<q_1<1/J_1$. The unrestricted certificates exist for all $N$ by \eqref{reciparray} and strict approximation. Some $r$ has $1/C_r>q_1$. For all sufficiently large $n$, $g_n(\mathcal A_r)>q_1$ by Lemma~\ref{recipcover}. Then \eqref{fixedorder} leaves $r^2$ uncovered.
\end{proof}

For precision, the covering condition has the following entirely discrete formulation. Enumerate the candidate finite certificates in the two rules, writing $K_j=\varnothing$ for a failed finite check and otherwise using the certified closed set. For each integer $m\ge2$ form the tree of finite strings $I_1,\ldots,I_k$ of nonempty closed rational intervals in $[1/m,m]$, nested by inclusion, such that
\[
       |I_j|\le2^{-j},\qquad I_j\cap(K_1\cup\cdots\cup K_j)=\varnothing
                                      \quad(1\le j\le k).
\]
The required condition is that none of these trees has an infinite branch. Indeed a branch has a common point avoiding all the sets. An uncovered point has a relative neighborhood disjoint from each finite closed union, and one can recursively choose nested rational intervals containing it in their interiors relative to $[1/m,m]$, allowing a one-sided neighborhood at the ends. This proves the equivalence. The trees need not be finitely branching. The test does not assume finite subcovers. Corollary~\ref{samplefail} shows why checking a prescribed dense countable sample can fail.

\subsection{Why the criterion must look beyond a finite prefix}

\begin{proposition}[Rearrangements with identical counts]\label{samecounts}
In every finite dimension there is an original realization with $C=J_1=2$ with the following property. After any prescribed finite number of rounds, one can change only the locations of winning cells at an arbitrarily sparse infinite sequence of future auxiliary parameters, together with their copies, and obtain $C>J_1=3$. In fact the rearranged array satisfies $C\ge3+1/(4D)$ at any sufficiently large main depth $D$. The dimensions, sides, grids, copying factors, main arrays and the number of wins at \emph{each} auxiliary entry are the same in both realizations.
\end{proposition}
\begin{proof}
Use Section~\ref{nearclass} with $c=b=1/2$ and $a=1$, taking $a_B=1$ and $b_B=1/2$. The periodic portion consists of exactly half the sites. At every fresh auxiliary entry fix a permutation moving these sites onto the left half for the first diameter cover and the right half for the second. Its complement goes to the other half. Use increasing order on each of the two classes of sites. This fixes a rule for every aligned mesh before the winning cells are chosen. Permute the actual zero-one winning word. By \eqref{freqtarget} its frequency, unchanged under the permutation, satisfies
\[
 \frac12+\frac1{2\sqrt B}-\frac1B\le B|X|
            \le\frac12+\frac1{2\sqrt B}+\frac1B .
\]

In addition to the requirements in Section~\ref{nearclass}, require that the permuted mask satisfy all original auxiliary tests of Appendix~\ref{bands}, meet every interval of length $u/B$, and have winning length at most $2q_0u$ outside its designated half. These tests are simultaneous. Indeed under the original product weights the permuted winning indicators have product weights $1/B$ on their designated half and $1/B^{3/2}$ elsewhere. Each product of $k$ distinct requests has weighted mean at most $B^{-k}$, uniformly over the offsets. Thus \eqref{bandlocal} has the required margin before the factor two. For fixed $B$, each required displacement has at least $c_B m$ candidate pairs, for a positive $c_B$, where $m=u/\Delta$. The weighted mean count is at least $c_B m q_0^2$ and one change affects at most two pairs. Require a win in each block of $\lfloor m/(2B)\rfloor$ consecutive sites. Its weighted mean count is at least $q_0\lfloor m/(2B)\rfloor$. The outside length bound transfers exactly from the original word.

In the window tests $H/u$ is fixed before refining the mesh. The change per site is at most $B^2/M$ with $M=mH/u$. Thus by the finite averaging estimate of Appendix~\ref{bands} the total weight of failures is bounded by a polynomial in $m$ times $e^{-c' m}$ for a fixed entry, $c'>0$. Add the failure weight of the original tests. The sum is less than one eventually, whether or not the two sets of failures overlap. Only the unpermuted word needs the extra periodic tests of Section~\ref{nearclass}. The unpermuted construction has the asserted equality by Theorem~\ref{equalrange}.

Now permute the two complete covers at each of any unbounded sequence of parameters beyond the given prefix. Propagate the permutation to copies of those entries. All grid and side conditions remain in force. The limiting frequency is still $1/2$. For fixed $r>0$ use the two exact-diameter crops from a permuted parameter tending to infinity. Put their designated halves with left ends at zero and transverse origins zero. For $u_*$ the larger side take as input
\[
            (0,u_*/2+2u_*/B)\times(0,u_*)^{d-1}.
\]
Shifts to the right by up to $2u/B$ keep the designated half inside the input. The other wins cost relative mass $O(B^{-1/2})$. For every fixed $t>1$ the translates are therefore active eventually. For normalized cut points $l,h$, the sweep covers the translate of $(u(l+1/B),uh)$ by looking for a win in the preceding length $u/B$. The loss at the two ends totals at most $(1/B+2/B^2)u$. The enclosing intervals before sweeping are $(0,u_1)$ and $(-u_2/2,u_2/2)$, with $u_i/u_*\to1$. Hence the union volume covered is at least $(3/2-o(1))u_*^d$. The input has volume $(1/2+o(1))u_*^d$. Thus $\Phi_{\{r\}}(t)\ge3$ for every $r,t$, and \eqref{jumpupper} gives $J_1=3$.

For the strict gap use \eqref{localgain} with $F=T$ at a sufficiently deep main mesh $\Delta_*$. Fix $0<\varepsilon<1$ and use the two crops at diameter $(2-\varepsilon)\sqrt d\,\Delta_*$. Both sides tend to $(2-\varepsilon)\Delta_*$. Consequently each designated half with the stated shifts fits inside $(0,\Delta_*)$ for large $B$. Slide the transverse factors within $(0,v)^{d-1}$, where $v$ is the main side. They cover that cube without changing the deficit. The sweeps lie inside $T^*$ and give limiting lower ratio $3-3\varepsilon/2$ against $T$. Send $\varepsilon\downarrow0$ in \eqref{localgain} for fixed $t>1$. This gives the asserted lower bound even before the limit in $t$.
\end{proof}

Consequently even the entire sequence of winning counts, supplemented by the full main arrays and all scale data, cannot decide equality. In the model where an array is inspected through its successive finite records, no procedure returning the correct answer after finitely many such inspections on every array is possible. Indeed, run it on the unpermuted array and then change only parameters beyond all the inspected records. This conclusion concerns finite inspection of the records. The criterion of Theorem~\ref{arraycriterion} is exact for each individual infinite array.

\section{A spatial test on winning cells}\label{spatialsec}

There are two meanings of the spatial data. One can record only the single-label auxiliary masks. One can also record the horizontal cells of each main parent, distinguishing its ordinary cells and its rare columns. We give a criterion for any array with the main data fixed or supplied. We then show why the auxiliary data alone cannot suffice when the main data may vary. The test uses cardinalities of sums of finite subsets of $\mathbb Z^d$. It needs neither measurable inputs nor a list of the variants in \eqref{bandvariants}.

\subsection{From the recorded positions to finite patterns}

Keep the dimension, depths, sides, meshes, allowed crop spans and copying schedule as part of the data. Use the occurrences through round $N$, including copies. Put all of them on a common lattice of step $\xi_N$, a power of two dividing every physical mesh and side in this finite list. Take $\xi_N\le2^{-N}$ and so small that, at each auxiliary occurrence,
\begin{equation*}\tag{5.a}\label{digitstep}
  2\xi_N u^{d-1}\le N^{-1}(1-4/B)u^d/(2B).
\end{equation*}
All such choices work. A site $z\in\mathbb Z^d$ represents the open cube $\xi_N(z+(0,1)^d)$. We may disregard its boundary in volume calculations.

Use either $I=(0,\infty)$ or $I=\{r\}$ with $r>0$. Form the following finite collection of patterns $W$. Keep the occurrence, type, parent label and colour data as tags. Geometrically coincident patterns with different tests remain distinct. Test membership of the \emph{original} diameter in $I$ before any rounding.
\begin{enumerate}
\item For a full auxiliary parent use all the sites of its winning horizontal cells times the entire transverse grid. For a crop keep only the whole sites inside it. This removes at most two partial horizontal layers. By \eqref{digitstep} the relative loss is at most $1/N$.
\item For a main label use all the sites of the full parent, marked by ordinary colour $0$ or rare colour $j=1,\ldots,J$. Denote these parts by $W_j$. Use the diameter of the full parent, which every variant preserves.
\end{enumerate}
Only unshifted patterns have been used so far. Below we translate the sets of sites by integer vectors.

Here is an exact finite test for the crop patterns. In physical coordinates let the cut points be $l,h$ in winning cells. For fixed $i=\lceil l/\xi_N\rceil$ and $j=\lfloor h/\xi_N\rfloor$ intersect
\[
 ((i-1)\xi_N,i\xi_N]\quad\text{and}\quad
 [j\xi_N,(j+1)\xi_N)
\]
respectively with the open winning set, obtaining $A_i$ and $B_j'$. Intersect $\{y-x:x\in A_i,\ y\in B_j'\}$ with $u[1-2/B^2,1-1/B^2]$. In the unrestricted case require nonemptiness. For a prescribed $r$ require $r^2\ge(d-1)u^2$ and membership of $\sqrt{r^2-(d-1)u^2}$. The winning sites with horizontal indices $i,\ldots,j-1$ give precisely the pattern. This preserves endpoints even when a cut is on a refined grid line. Each pattern has a finite union of intervals of admissible $r^2$ with rational ends, possibly including singletons.

Fix an integer $m\ge3$, use $N>2m$ and put $\alpha=1-1/m+2/N$. Call $V\subseteq W$ an allowed retention under the following tests.
\begin{enumerate}
\item For auxiliary patterns require $\#V>\alpha\#W$.
\item For main patterns choose rational $0\le c_{j,N}^-\le c_j$ with $c_j-c_{j,N}^-\le1/(JN)$, where $c_j$ is the cap in Appendix~\ref{bands}. Require for some $k$ that
\begin{equation*}\tag{5.b}\label{digitcap}
 \#V_0+\#V_k+\sum_{j\ne k}\min\{\#V_j,c^-_{j,N}\#W\}
                >\alpha(1-1/D)\#W,\qquad V_j=V\cap W_j .
\end{equation*}
\end{enumerate}
A retention need not itself be a legal variant. It records the occupied sites against which we test a full parent. Lower rational approximations suffice by the strict inequalities. All comparisons in these two tests are rational.

For every pair $(W,V)$ choose an arbitrary set $T_{WV}$ of shifts in $\mathbb Z^d\cap[-N/\xi_N,N/\xi_N]^d$, allowing empty sets. For $A,B\subset\mathbb Z^d$ write $A+B=\{a+b:a\in A,\ b\in B\}$. Define
\begin{equation*}\tag{5.c}\label{digitvalue}
 L_{m,N}(I)=
 \max_{(T_{WV})}
 \frac{\#\bigcup_{W,V}(T_{WV}+W)}
      {\#\bigcup_{W,V}(T_{WV}+V)} .
\end{equation*}
Use only positive denominators and assign value one if no such choice exists. The spatial question is how much the original patterns can cover when their retained parts overlap. For a finite illustration of the counting rule take $m=3$, $N=48$, $W=\{0,1,2,4\}$, $V=\{0,1,2\}$ and $T=\{0,1\}$. The retained fraction $3/4$ exceeds $\alpha=17/24$. The sums $T+W$ and $T+V$ have six and four sites, giving ratio $3/2$.

\begin{theorem}[Winning-cell criterion]\label{digitthm}
For every original realization the following limits exist. With $I_*=(0,\infty)$ put
\[
              L(I)=\inf_{m\ge3}\lim_{N\to\infty}L_{m,N}(I).
\]
Then
\begin{equation*}\tag{5.d}\label{digitlimits}
 C=L(I_*),\qquad C_r=L(\{r\}),\qquad J_1=\inf_{r>0}L(\{r\}).
\end{equation*}
Consequently $C=J_1$ if and only if
\[
 \boxed{\displaystyle
  \inf_{m\ge3}\sup_{N>2m} L_{m,N}(I_*)
     =\inf_{r>0}\inf_{m\ge3}\sup_{N>2m} L_{m,N}(\{r\}).}
\]
Equivalently every single diameter must give the unrestricted value. The criterion uses only the recorded spatial data, with the main tests held fixed if just the auxiliary winning cells are being varied.
\end{theorem}

\begin{proof}
Write $\Psi_I(\delta)$ for the indicator constant at density $1-\delta$ keeping just auxiliary members and main variants. An auxiliary member exists at every $r$, so $\Psi_I(\delta)\ge1$. If $U$ is this family's output on $E$, the same members are active on $E\cap U$. Thus $|U|\le\Psi_I(\delta)|E\cap U|$, also when $U$ is empty. The output from ordinary cubes outside $E$ has measure $o_{\delta\to0}(1)|E|$ by \eqref{boxnear} and density for all cubes. Using \eqref{bandidentity} for the optional full parents gives
\[
 \Psi_I(\delta)\le\Phi_I((1-\delta)^{-1})
 \le \Psi_I(\delta)+o_{\delta\to0}(1),
\]
since $|U\cup E|=|U|+|E\setminus U|$. No density property for a single size of cube is needed.

Fix $m$ and set $\delta=1/m$. We prove
\begin{equation*}\tag{5.e}\label{digitatheight}
 \sup_{N>2m}L_{m,N}(I)=\lim_{N\to\infty}L_{m,N}(I)=\Psi_I(\delta).
\end{equation*}
For the upper bound take for $E$ the union of open lattice cubes from the denominator in \eqref{digitvalue}. Each placed auxiliary pattern comes from an actual member on which the density exceeds
\[
                (1-\delta+2/N)(1-1/N)>1-\delta .
\]
For each placed main pattern multiply \eqref{digitcap} by $\xi_N^d$ and increase the caps to their actual values. Lemma~\ref{variantreduction} makes the entire parent available in the output at the correct diameter. Hence all numerator sites are covered up to null sets. Other placements can only increase captured counts. The common factor $\xi_N^d$ cancels. This gives the bound for each $N$.

Conversely take a set $E$ of positive finite measure and a finite nonempty active list at this fixed deficit. Replace each main variant by its full parent and retain a witnessing $k$ from \eqref{cappedcapture}. Intersect $E$ with the bounded union of these outputs. Activity and the strict captured-mass inequalities persist. Write $E'$ for that intersection. For all sufficiently large $N$ the required occurrences have appeared. Round each translation to a multiple of $\xi_N$ in every coordinate, within the permitted shift box. Keep the unshifted cut points and actual diameters unchanged. The resulting inner grid unions converge in symmetric difference to their respective outputs by translation continuity and \eqref{digitstep}. Each main colour converges separately.

Choose finite unions $E_N$ of whole lattice cubes in one fixed bounded box with $|E_N\mathbin{\triangle} E'|\to0$. For instance approximate $E'$ first by finite unions of boxes and use the vanishing mesh to approximate the boxes. For each placed pattern take those of its sites in $E_N$ and undo its shift to form $V$. For any corresponding output or colour sets $A_N,A$ we have
\[
 \big||E_N\cap A_N|-|E'\cap A|\big|
       \le |E_N\mathbin{\triangle}E'|+|A_N\mathbin{\triangle}A|\longrightarrow0.
\]
Repeated identical placements with identical retentions can be merged. The cap approximation costs at most $|R|/N$ on a fixed main parent $R$, and $\alpha\to1-\delta$. There are finitely many strict tests, so all retentions are allowed eventually. The denominator volume is at most $|E_N|$, and the numerator volume tends to the enlarged output volume. This proves the lower bound for the limit inferior by finite exhaustion, then by taking the supremum over $E$.

This proves \eqref{digitatheight}. Now let $m\to\infty$ and use $J_1=\inf_r C_r$ from Section~\ref{criterionsec}. Since $C_r\le C$ for each $r$, the assertions follow.
\end{proof}

\smallskip\noindent\emph{A monotone choice of grids.}
One may arrange that $L_{m,N}(I)$ increases weakly in $N$ for every $m,I$. Choose $\xi_{N+1}$ dividing $\xi_N$, strengthen $N^{-1}$ in \eqref{digitstep} to $N^{-2}$ and take running maxima of the lower cap approximants for each fixed depth and column. Subdivide every old placed retention exactly, keeping its physical shift. For a crop use the same representative cut. The finer inner pattern contains the subdivision of the old one, and the retained fraction drops by at most $1/N^2$ since the old pattern already occupied at least $1-1/N^2$ of the true crop. The threshold drops by $2/(N(N+1))>1/N^2$. For main patterns the normalized left side cannot decrease. The numerator volume cannot fall, the denominator volume stays fixed and the shift box expands. These choices are optional for \eqref{digitatheight}.

For each fixed placement of the $W$'s one can equivalently delete a single set of sites from their union, subject to the two retention tests in every placed pattern. Indeed each placed $V$ can be increased to the intersection of its placed $W$ with the entire denominator union, without changing that union. Thus \eqref{digitvalue} is the reciprocal of one minus the largest simultaneously deletable fraction, with zero fraction in the empty case.

At fixed $m,N$ and $q\ge1$, the set of squared diameters $r^2$ with $L_{m,N}(\{r\})>q$ is a finite union of intervals with rational endpoints, including the appropriate endpoint conventions. This follows by intersecting the finitely many admissible sets for each placement and taking a finite union over successful placements. For $q<1$ this set is the entire positive axis by the value assigned in the empty case and the inclusion of every retention in its pattern. As in Theorem~\ref{countcriterion}, the outer coverage condition must keep \emph{all} diameters. Neither \eqref{digitatheight} nor its proof exchanges a supremum over $N$ with the infimum over $r$.

\subsection{Which spatial data suffice?}

\begin{corollary}[Oriented three-point counts]\label{triplecells}
With the main records fixed, it suffices to know for each auxiliary mask the numbers
\begin{equation*}\tag{5.f}\label{triplespatial}
  T(h,k)=\sum_{z\in\mathbb Z}w(z)w(z+h)w(z+k),
       \qquad 0\le k\le h,
\end{equation*}
where $w$ is its zero-extended horizontal winning word. In fact only the two-point counts $T(h,0)$ and the row with largest $h$ for which $T(h,0)>0$ are needed. For variable main masks one may supply the analogous counts with the middle site $z+k$ marked by colour, separately for each main label. Two-point counts of each auxiliary mask alone, even with the main records fixed, do not suffice.
\end{corollary}
\begin{proof}
Let $l$ and $l+H$ be the first and last winning indices. The largest displacement seen is $H$, and only $z=l$ contributes to the two endpoint factors at that displacement. Thus $T(H,k)=w(l+k)$, also for $H=0$. Replacing the last factor in \eqref{triplespatial} by the indicator of a specified colour gives that colour separately. These data recover each word up to translation. Such translations preserve the available families because crops are specified by their endpoints in the winning set and their difference, and every translate is allowed. For main parents the displacement in normalized coordinates is rational, so the rational box descriptions are also preserved. Apply Theorem~\ref{digitthm}. The failure for two-point data is proved in Corollary~\ref{orientclosed} below.
\end{proof}

\begin{proposition}[Identical auxiliary masks]\label{fixedaux}
In every finite dimension two realizations can have exactly the same auxiliary winning cells at every occurrence, including their physical positions in their grids and all their copies, with $C=J_1=s$ in one and $C>J_1=s$ in the other. Only finitely many fresh main records and their copies need differ.
\end{proposition}
\begin{proof}
Fix a sufficiently large permitted depth $D_0$ and $1<s<D_0/(D_0-1)$. Use Section~\ref{nearclass} with $c=1/2$, $a=1$, $b=1/s$. Start the regular depths at $D_1>D_0$ and choose the marked depth, both large enough for that proof. Reserve $D_1-D_0$ fresh marked slots, if desired after an arbitrary prescribed number of rounds. In the second realization change them to the regular depths $D_0,\ldots,D_1-1$. Both schedules have all regular depths from their respective starting depths onward and infinitely many marked slots.

Plan the two choices together. At a reserved slot take one mesh fine enough for both sets of finite tests, assigning the symbols separately. This is possible since each assignment exists at every sufficiently fine admissible mesh. The main gap \eqref{bandgap} uses only the common mesh ratio $1/m$. Choose all copy factors to meet both finite sets of size and diameter conditions. The physical grids and the remaining records, in particular every auxiliary word and \eqref{periodgap}, may therefore coincide.

The first realization has $C=J_1=s$ by Theorem~\ref{equalrange}. The auxiliary sweeps in \eqref{julower} give $J_1\ge s$ in both. At a diameter with irrational square the two restrictions coincide, so the first unrestricted limit gives $J_1\le s$ for the second realization. But its unrestricted limit is at least $D_0/(D_0-1)>s$ by \eqref{jumpupper}.
\end{proof}

\section{Spatial criteria for two classes of masks}\label{spatialspecial}

\subsection{The location of the dense portions}

We give an explicit class where the criterion uses only the orientation of the winning masks and the diameters at which they occur. It also shows that even omitting a single diameter can give a wrong answer to the equality question.

Fix dyadic rationals $0<a,b<1$ with $ab\ge 1/2$. Put
\[
   s_0=\frac1{ab},\qquad s_1=\frac{2-a}{ab}.
\]
Then $1<s_0<s_1$. Use the construction of Section~\ref{nearclass} with $c=ab$, $a_B=a$, $b_B=b$, $q=1/B$ and $q_0=B^{-3/2}$.
At each sufficiently large $B$ prescribe a finite list of dyadic rational sides whose intervals \eqref{bandspan} cover $[1/B,B]$ by their interiors. At each $B$ we may append any finite list of positive dyadic rational sides. For each listed side build two fresh auxiliary entries, the first before the second. The two have the same side $u$ and period $p_B$, with separate grids and possibly different winning sets. Initially give both the \emph{left} long interval $(0,au)$ with the first fraction $b$ of every period retained. Require in addition that the first and last mesh cells win. At any subset of the second entries we may now reflect the entire winning mask by $x\mapsto u-x$. Carry this choice to all its copies. The first entries remain unchanged.

All these choices are possible. Appendix~\ref{bands} expressly permits repeated physical sizes with new grids. Choose $p_B$ together for the finite group as in \eqref{periodgap}, dividing $au$ and $u$ at all its sides. Before decreasing each mesh fix $H,L$ and the other tolerances as in Section~\ref{nearclass}. We use its nested arrays, alignment, periodic tests, \eqref{freqtarget}, no-gap condition and both bounds on the winning length outside the strips and in their terminal parts. For fixed $B$ the total weight of failures tends to zero. Requiring the two end sites to be in $W^0$ has weight $q_0^2>0$ independently of the sufficiently fine mesh. Hence these requirements are simultaneous. In fact these strictly subunit dyadic rationals have $ab>1/2$ since a product of two such numbers cannot equal $1/2$ in lowest terms. The scale choices for \eqref{periodgap} are made against the entire finite group, including the unbuilt entries at that $B$, and the main entries and their tests are as in Section~\ref{nearclass}. Fix the initial depths and tolerances for the smaller target $s_0$ in the final absorption there.

Reflection preserves all original tests. In \eqref{bandlocal} reversing the index reverses the window and sends the offsets to their negatives. The difference tests are invariant under reflection. For the auxiliary tests of Section~\ref{nearclass}, reflect both nested arrays and the distinguished strips at the same time. Periodic windows are reversed and incongruence of two offsets is preserved. The retained strips are now the last fraction $b$ in each period on the right long interval. The terminal estimate for rightward motion becomes the initial estimate for leftward motion. The periods, meshes, frequencies and the separation \eqref{periodgap} are unchanged. Every copy of a second occurrence has a first occurrence at the same side and period, because the copying rule copies the whole existing list and the first entry was introduced earlier.

For each reflected occurrence $j$, including every copy, set
\begin{equation*}\tag{6.a}\label{orientset}
\begin{gathered}
 D_j=\left[u_j\sqrt{d-1+(1-2/B_j^2)^2},
                 u_j\sqrt{d-1+(1-1/B_j^2)^2}\right]
                      \cup\{u_j\sqrt d\},\\
 \mathcal R=\bigcap_{m\ge1}\bigcup_{\substack{j\ {\rm reflected}\\B_j\ge m}}D_j .
\end{gathered}
\end{equation*}
The endpoint cells ensure that the singleton in $D_j$ is the exact full-parent diameter for both members of the pair. The interval is the exact crop range for both by \eqref{bandspan}.

\begin{theorem}[Paired masks]\label{orientthm}
For every choice of these reflections and $r>0$,
\[
 C_r=\begin{cases}
 s_1,&r\in\mathcal R,\\
 s_0,&r\notin\mathcal R,
 \end{cases}
 \qquad
 C=\begin{cases}
 s_1,&\text{the reflected parameters are unbounded},\\
 s_0,&\text{otherwise}.
 \end{cases}
\]
In particular $C=J_1$ precisely when the reflected parameters are bounded or $\mathcal R=(0,\infty)$.
\end{theorem}

\begin{proof}
We first obtain a uniform upper bound by $s_1$, improving it to $s_0$ for any fixed restriction in which no reflected occurrence of sufficiently large parameter contributes. On a finite active list use the proof of Theorem~\ref{equalrange} with a cutoff $m_0$ above the indicated parameters in the latter case. Lemma~\ref{perexcept} is unchanged, since it uses whole coarse intervals in the strips, their boundary count and the translated periodic tests on each occurrence. Each is preserved by reflection within an occurrence. Orthogonality between different occurrences uses only the disjoint grid ranges. The transverse estimate \eqref{Ugood} is unchanged. In general the long intervals on a good slice give $|U_g|\le(2/a-1)|V|$. If the tail consists of left intervals only, this becomes
\[
                                |U_g|\le |V|/a .
\]
Indeed for an enclosing interval $(y,y+u)$ its first part $(y,y+au)$ is in $V$. A point $x$ beyond that part but inside the enclosing interval sees density at least $a$ in $(y,x)$. The one-sided estimate of Appendix~\ref{origjump} at any level below $a$, followed by a limit, proves the claim on each slice. Interior points of $V$ are covered as well.

The assigned portions of $V$ have the same discrepancy bound $2p_j$ for either phase of the strips. Thus the proof of \eqref{Gcovers} gives the coefficient $s_1$ in general and $s_0$ in the one-sided case. The proof of \eqref{parcell} depends on \eqref{periodgap} and the same discrepancy bound. Lemma~\ref{oldparents} uses the smaller reserve $W^0$ on the full interval in either orientation. In particular the finitely many parameter levels below $m_0$ and all their copies have the same estimate, even for arbitrarily short endpoint pieces. For clarity put $A=1/a$ in the left-only case and $A=2/a-1$ otherwise. The coefficient in front of $|E\cap G|$ is bounded by
\[
   \frac{T_\gamma A}{b-4/(a m_0)-2\sqrt\gamma/a}
\]
with $T_\gamma$ as in Section~\ref{nearclass}. In both cases choose $\eta\le(1-b)/24$ with $1+8\eta/(1-b)<s_0$. This absorbs the other input portion $E\setminus G$ for both targets. The cutoff is a cutoff in $B$, including every copy, and the final density tolerance can depend on it. We may increase $m_0$ after fixing the restriction, then decrease the density deficit as in that proof. This proves the two upper bounds.

At every fixed $r>0$ and $t>1$, take a crop at $r$ from a first entry at each sufficiently large $B$. The rightward sweep of this left-oriented mask from the proof of \eqref{julower} has input volume $ab u^d$ and covers volume at least $(1-o(1))u^d$. Hence $\Phi_{\{r\}}(t)\ge s_0$.

For the other lower bound take a reflected occurrence and its first partner at common side $u$ and common physical period $p$. Either use their full parents or, if $r\in D_j$ is in the crop interval, choose any exact-$r$ crop from each. Write $M=au/p\in\mathbb N$. Put the first enclosing interval at $(0,u)$ and the second at
\[
       (-(1-a)u-(1-b)p,\;au-(1-b)p).
\]
The left long interval begins at zero and the right long interval begins at $-(1-b)p$. The last fraction $b$ of each period of the latter thus agrees with the first fraction of each period of the former. Put
\[
 E=\left(\bigcup_{\nu=0}^{M-1}(\nu p,\nu p+bp)\right)\times(0,u)^{d-1},
                      \qquad |E|=ab u^d.
\]
Sweep the first member rightward and the reflected member leftward by all distances between $0$ and $2p/B^2$. At each translate the missed mass is at most $(2q_0+4q/B^2)u^d$ by the background and terminal estimates, the latter read after reflection. Both members have measure at least $(1-4/B)u^d/(2B)$, so all translates are active for every fixed $t>1$ and sufficiently large $B$. By the no-gap condition, the swept members cover the two enclosing cubes up to $O((u/B^2+p/B^2)u^{d-1})$ in volume. Indeed outside the discarded end lengths of total size at most $2u/B^2$ and one sweep length, a horizontal point has an interval of length $p/B^2$ inside the truncation immediately behind it in the direction of motion. That interval meets a winning cell. The two enclosing intervals overlap for large $B$ and have combined length $(2-a)u+(1-b)p$. As $p/u\le1/B$, the combined enclosing volume is $(2-a+o(1))u^d$. The output ratio is at least $s_1-o(1)$. All relative errors depend on the parameter $B$ and are unchanged on scaled copies.

Unbounded reflected parameters give this lower bound for $C$ by the full-parent test. At any fixed $r\in\mathcal R$ they give the same lower bound for $C_r$ using the two matching exact diameters. Otherwise a cutoff excludes all reflected tail occurrences at $r$, giving the one-sided upper bound. This proves the formulas. Finally $J_1=\inf_r C_r$.
\end{proof}

For a test using just the winning cells, call the orientation right if the rightmost interval of length $au$ contains more winning length than the leftmost one. This agrees with reflection for all sufficiently large $B$. Write $p$ for the physical period at the given occurrence. In the left case the portion between $0$ and $(1-a)u$ is missed by the opposite interval, since $a>1/2$. It contains retained strips of total length at least $b(1-a)u-2p$. Keeping only whole $H$-intervals costs $O(Hu/p)$ further length. On these intervals the one-site lower comparison for $W^1$ gives winning length at least $(1-e)q[b(1-a)u-2p-O(Hu/p)]$. This exceeds $2q_0u$ for large $B$, which bounds all wins outside the designated interval. The reflected case follows by reversal. The estimates are uniform on copies.

\subsection{Prescribing the diameters where the two limits agree}

\begin{corollary}[Exceptional diameters and two-point data]\label{orientclosed}
Let $G$ be any $G_\delta$ subset of $(0,\infty)$, including the empty set. The pairs can be chosen so that
\[
   C=s_1,\qquad C_r=s_1\quad(r\in G),\qquad
                        C_r=s_0\quad(r\notin G).
\]
On exactly the same grids with identical main arrays, another choice gives $C_r=C=s_1$ everywhere. The two choices have identical two-point counts for each individual auxiliary word and identical $|X\cap(X+h)|$ for every real $h$ in every individual mask.
\end{corollary}
\begin{proof}
Here we choose the copying schedule as part of the realization. At round $n$ require all new contracted auxiliary diameters below $2^{-n}$ and all new enlarged auxiliary diameters above $2^n$, full parents and cuts included. Each block is finite with a positive minimum and finite maximum diameter. Decreasing the small factor and increasing the large one by powers of two meets these conditions together with \eqref{bandgap}, the grid separation and \eqref{periodgap}, including comparisons with unfinished sides of that parameter group. End cells win and the bounds are independent of orientation. For each fixed $r>0$ only finitely many copied entries can therefore occur at $r$. In this realization only fresh entries affect $\mathcal R$.

Write $G=\bigcap_{j\ge1}O_j$ with decreasing relatively open $O_j$. In logarithmic coordinates define the continuous function
\[
 d_j(r)=\min\{1,\operatorname{dist}(\log_2 r,\log_2(O_j^c))\},
\]
taking distance to the empty set to be infinite. For each $j\ge1$, $k\ge0$ consider the compact set
\[
 K_{jk}=\{r\in[1/j,j]:2^{-k-1}\le d_j(r)\le 2^{-k}\}.
\]
Assign each nonempty such set a distinct sufficiently large integer parameter $B$ by enumeration. In addition to the original unreflected cover at $B$, choose finitely many pairs whose crop interiors cover $K_{jk}$, with every corresponding full diameter set $D_i$ in \eqref{orientset} contained in
\[
                    \{r:2^{-k-2}<d_j(r)<2^{1-k}\}.
\]
Indeed the logarithmic diameter of $D_i$, including the full-parent point, is $O_d(B^{-2})$ independently of the side. Use the Lipschitz bound in logarithmic coordinates, density of dyadic rational sides and compactness. Reflect just the second entries of these added pairs. We need these strict bounds only at the fresh entries. Also append at every $B$ a pair of side $2^{-B}$ and reflect its second member. This gives unbounded reflected parameters even for empty $G$, without contributing to $\mathcal R$ at any fixed positive diameter.

Each $r\in G$ lies in a shell $K_{jk}$ for every sufficiently large $j$ at some $k$, hence is reached at unbounded parameters. If $r\notin G$, then $d_j(r)=0$ for all sufficiently large $j$. For each of the finitely many remaining $j$, the strict bounds allow only finitely many $k$ at this $r$. The escape of all new copies now gives $\mathcal R=G$. Now reflect also the second entries of the original covers to obtain the everywhere-equal example. Theorem~\ref{orientthm} applies in both cases. Finally reflection replaces a displacement by its negative, which preserves the two-point count and the overlap volume by translation. These are comparisons within a single mask at a time.
\end{proof}

\begin{corollary}[No proper sample suffices]\label{samplefail}
For any proper subset $S$ of $(0,\infty)$ there are two realizations with identical main arrays, individual auxiliary autocorrelations, unrestricted limit $C$ and values $C_r$ for every $r\in S$, giving opposite answers to $C=J_1$.
\end{corollary}
\begin{proof}
Choose any $r_0>0$ outside $S$ and apply Corollary~\ref{orientclosed} with $G=(0,\infty)\setminus\{r_0\}$. The infima are $s_0$ and $s_1$ respectively.
\end{proof}

For example $a=b=3/4$ gives $s_0=16/9$ and $s_1=20/9$. With $r_0=2^{1/4}$ every diameter except $r_0$ has $C_r=C=20/9$ in both examples, yet one has $J_1=C_{r_0}=16/9$. Taking $G=\varnothing$ instead gives $C_r=16/9$ at \emph{every} diameter and $C=20/9$. The closed-set coverage in Theorem~\ref{countcriterion} checks the whole axis and detects such an omission.

\subsection{Identical limiting interval distributions}

A different choice shows why the spatial test should retain small scales. Here one can read equality from the share of wins on a sequence of prescribed strips.

\begin{theorem}[A strip criterion at fixed interval distribution]\label{stripclass}
There is a class of original realizations with common main arrays, grids and winning counts at every entry, satisfying uniformly on the auxiliary tail
\begin{equation*}\tag{6.b}\label{weakprofile}
 \sup_{A\subset(0,1)\ {\rm interval}}
     \left| B|X\cap A|-\tfrac12|A|\right|\longrightarrow0 .
\end{equation*}
At each entry let $K$ consist of the first half of each period in the normalized unit interval, with periods specified below. The class uses two alternatives, periodic concentration and uniform distribution, choosing one for the entire group at each $B$ and retaining it in copies. Within this class
\[
 C=J_1
 \quad\Longleftrightarrow\quad
 |X\cap K|>\tfrac34 |X|\ \text{at unbounded parameters }B .
\]
In this case $C=J_1=2$. Otherwise $J_1=1<C$. Both alternatives occur after any prescribed number of common initial rounds in the class.
\end{theorem}
\begin{proof}
Plan both word choices from the start, refining each mesh enough for both sets of tests. Use the grids and periodic masks of Proposition~\ref{samecounts} before permutation. Write $K=K^0/u$ with period $p_B/u$ as in Section~\ref{nearclass}, $a=1$, $b=c=1/2$, $q=1/B$ and $q_0=B^{-3/2}$. At each fresh occurrence prepare two words with the same number of wins.

For the first word $X_P$ impose in addition, on every interval $A\subset(0,1)$,
\[
 \left||X_P\cap A|-q|K\cap A|-q_0|A\setminus K|\right|\le B^{-2}.
\]
The finite averaging in Appendix~\ref{bands} gives this on all $O(m^2)$ grid intervals with half the tolerance, where $m=u/\Delta$. Rounding the two ends costs at most $4/m$. Since $\big||K\cap A|-|A|/2\big|\le 2p_B/u\le2/B$, this proves \eqref{weakprofile} for $X_P$. The share of its wins on $K$ tends to one by the background bound of Section~\ref{nearclass}.

Let $k=m|X_P|$ be the total number of winning cells in the whole first word and put $p=k/m$. By \eqref{freqtarget}, $1/(2B)\le p\le1/B$ for large $B$. Choose a second word $X_H$ with exactly $k$ wins, the comparison \eqref{bandlocal} at weight $p$, the original difference tests and the periodic one-site and two-site tests of Lemma~\ref{gridnear} for the entire word at weight $p$. Require also
\[
 \sup_A\left||X_H\cap A|-p|A|\right|\le B^{-2},\qquad
 \left||X_H\cap K|-p/2\right|\le B^{-2}.
\]
For the two symbol weights $p,1-p$ the total weight of failures of the inequality and difference tests, before imposing the exact count, is at most a polynomial in $m$ times $e^{-c' m}$, with $c'>0$ uniform over the indicated $p$ for the fixed entry. Indeed $H/u$, tolerances and $B$ are fixed, all positive comparison margins have a common positive lower bound, and each of the additional normalized sums changes by $O(1/m)$ at a site. For the count weights $\binom mj p^j(1-p)^{m-j}$ the ratio of the $(l+1)$st term to the term at $l$ is $(m-l)p/((l+1)(1-p))$, crossing one between $l=k-1$ and $l=k$. Their term at $k$ is therefore at least $1/(m+1)$. We can choose the mesh before selecting the first word, so fine that the failure bound is smaller than this for every possible $p$. Thus $X_H$ exists. It satisfies \eqref{weakprofile} since $Bp\to1/2$, and its share on $K$ tends to $1/2$.

Choose either the first or the second words for the entire group at each $B$, and use the same choice in all copies. More explicitly,
\[
 \frac{|X_P\cap K|}{|X_P|}\ge 1-\frac4{\sqrt B},\qquad
 \left|\frac{|X_H\cap K|}{|X_H|}-\frac12\right|\le\frac2B.
\]
The strip test therefore detects the first choice for all sufficiently large $B$. If this choice occurs only at bounded parameters, the alternative comparison weights of Theorem~\ref{jumpthm} give limiting frequency ratio one, using $p$ on the second words. Hence $J_1=1$, while \eqref{jumpupper} gives $C>1$.

Otherwise the sweeps in \eqref{julower} on the unbounded first groups give $J_1\ge2$. For the upper estimate we first show that the second words with $B\ge m_0$ add arbitrarily little outside the input $E$. On a finite active list let $U$ be the union of their full parents. Each misses at most $(\delta+4/m_0)p u^d$ by the crop bound. Apply Lemma~\ref{gridnear} on the line with $R=(0,1)$, $\kappa=p$, the whole second word as reserve and a small parameter $r_0$. Its size ratio is exactly one. The required grid tolerances hold for large $m_0$, including at all copies.

If $d=1$, impose $\delta+4/m_0\le r_0^3$ to get $|U\setminus E|\le C' r_0 |E|$. If $d>1$, fix $0<\theta<1/4$ and require $\delta+4/m_0\le\theta r_0^3$. In each transverse cube retain the points with horizontal missing length at most $r_0^3pu$ and call the resulting union of products $Z$. The lost transverse fraction per cube is at most $\theta$. Empty input slices retain no member. Applying \eqref{gridclaim} on the other slices gives $|Z\setminus E|\le C'r_0|E|$. At each horizontal point the transverse estimate \eqref{boxnear} at deficit $2\theta$ gives $|U|\le T_\theta' |Z|$ after integration, with $T_\theta'=C_{\rm int}(1-(2\theta)^{1/(d-1)})^{d-1}$. Since $Z\subset U$,
\[
 |U\setminus E|\le |U|-|Z|+|Z\setminus E|
                  \le [T_\theta'(1+C'r_0)-1]|E|.
\]
Choose $r_0,\theta$ small first, then the cutoff large, then the deficit small. This estimate works on any subfamily.

On the remaining list use the upper proof of Theorem~\ref{equalrange}. The tail consists only of first words. For second words below $m_0$ the whole word is a reserve of weight $p$ for Lemma~\ref{oldparents}. Its normalized missing mass is at most $\delta+4/B$ by the full-parent estimate, within the allowance of that lemma. The grid tolerances are imposed from the start and the period gaps \eqref{periodgap} are unchanged. Thus \eqref{Gcovers}, \eqref{parcell} and the final absorption give $C\le2$. This proves the criterion.
\end{proof}

\subsection{Separate choices at different occurrences}

The synchronization can be removed. The following extension also permits a different strip fraction at each entry. Write $D_j$ for the available diameters of occurrence $j$, namely the interval \eqref{bandspan} together with its \emph{actual} full-parent diameter. In this subsection the latter need not be $u_j\sqrt d$.

\begin{theorem}[Varying strip fractions]\label{variablethm}
Fix $1/2\le b_+<1$. One may prepare the two alternatives of Theorem~\ref{stripclass} at each fresh entry with a prescribed dyadic strip fraction $b_j\in[1/2,b_+]$, choosing between them separately and transporting each choice to its copies. At a fixed entry both choices have the same winning count, and both satisfy \eqref{weakprofile}. Call an occurrence detected if
\[
                |X_j\cap K_j|>\tfrac12(1+b_+)|X_j|,
\]
where $K_j$ is the prescribed strip set in the normalized unit interval. For any nonempty restriction $I$ consider the detected $j$ with $D_j\cap I\ne\varnothing$. If their parameters are unbounded put
\[
 \beta_I=\lim_{M\to\infty}
       \inf\{b_j:j\text{ detected},\ B_j\ge M,\ D_j\cap I\ne\varnothing\}.
\]
Then $\Phi_I(1+)=1/\beta_I$. If those parameters are bounded, $\Phi_I(1+)\le (1-\eta)^{-1}<1/b_+$ for a fixed $\eta>0$ in the construction.

If detected parameters are bounded globally then $J_1=1<C$. Otherwise, with $\beta=\beta_{(0,\infty)}$, equality $C=J_1$ holds precisely when
\begin{equation*}\tag{6.c}\label{variablecover}
 (0,\infty)=\bigcap_{l\ge1}
        \ \bigcup_{\substack{j\ {\rm detected},\ B_j\ge l\\ b_j<\beta+1/l}}D_j .
\end{equation*}
\end{theorem}
\begin{proof}
Use $a=1$, $q_j=1/(2b_j B_j)$, $q_{0,j}=q_j/\sqrt{B_j}$. Keep the dyadic period choices with \eqref{periodgap}, aligning the first fraction $b_j$ of each period at the mesh. Require \eqref{freqtarget} with $a_B=1$, $b_B=b_j$, and the outside, terminal and no-gap bounds of Section~\ref{nearclass}. The excess above $1/2$ in the normalized mean is $(1-b_j)/(2b_j\sqrt{B_j})$, uniformly larger than the allowed error for large $B_j$. Thus the same count argument works with $p=|X_P|$ and the added inequality $\big||X_H\cap K_j|-p b_j\big|\le B_j^{-2}$. The interval discrepancy is at most two periods before the frequency and background errors, so $B_j q_j b_j=1/2$ gives \eqref{weakprofile} uniformly. The two shares are at least $1-4/\sqrt{B_j}$ for the first choice and within $2/B_j$ of $b_j$ for the second. Hence detection is exact on the tail.

Choose $\eta<(1-b_+)/24$ so small that $1+8\eta/(1-b_+)<1/b_+$, and impose the corresponding initial choices of Lemma~\ref{oldparents}. They work uniformly since $q_j$ is between $1/(2B_j)$ and $1/B_j$ and the ratio of the larger to the smaller weight is $\sqrt{B_j}$. Below any fixed cutoff a second word uses its own full reserve as before.

If the contributing first words have unbounded parameters, approach $\beta_I$ along them. Choose one admissible diameter from $D_j\cap I$ each time. Use $K_j$ in physical coordinates times the transverse cube as input and the rightward sweep of \eqref{julower} on just this member. The missing fraction is $O(B_j^{-1/2})$ and the swept volume is at least $(1-o(1))u_j^d$, for either the full parent or a crop. This proves the lower bound at each fixed $t>1$.

For the upper bound discard the second-word tail up to arbitrarily small excess as in Theorem~\ref{stripclass}. Fix $\epsilon>0$ small. For a sufficiently large cutoff every contributing first word above it has $b_j\ge\beta_I-\epsilon$. Lemma~\ref{perexcept} uses the two weights only at the same occurrence in the two-site comparisons, and orthogonality between occurrences. Its estimates are unchanged. In the assignment preceding \eqref{Gcovers}, each assigned length $l'$ contributes at least $(\beta_I-\epsilon)l'-2p_j$ in strips, where $p_j$ now denotes the physical period. In \eqref{parcell} the upper estimate uses $b_+l'+2p_j$ instead. Thus the two coefficients in the final absorption are bounded by
\[
 \frac{T_\gamma}{\beta_I-\epsilon-4/m_0-2\sqrt\gamma}
       \quad\text{and}\quad 1+\frac{8\eta}{1-b_+}.
\]
The second is strictly below $1/\beta_I$. Choose small geometric tolerances, then a common large cutoff $m_0$, then the deficit as in Lemma~\ref{oldparents}. Letting the errors and $\epsilon$ decrease gives the upper bound.

If contributing first words are bounded in parameter, take the cutoff above them. Apart from an arbitrarily small excess the output is in $E\cup W$, with $W$ the union in Lemma~\ref{oldparents}. Then $|E\cup W|\le |E|+\eta |W|\le |E|/(1-\eta)$. If the parameters are bounded globally, the alternate weights of Theorem~\ref{jumpthm} give $J_1=1$ as before. In the remaining case, every singleton must have unbounded detected parameters and the same lower limit of strip fractions as the whole array. This is exactly \eqref{variablecover}.
\end{proof}

\section{A spatial recurrence criterion for every array}\label{graphsec}

We now drop all strip, orientation and extra reserve assumptions. The test below uses just the finite records of the original Appendix~\ref{bands} construction, including the main colours. It replaces the choice of retained subpatterns and shift sets in \eqref{digitvalue} by local counts and a finite directed graph. In particular a single indicator of a preferred end or a prescribed strip is no longer needed. The graph can be very large. Its virtue is that the same local rule works for every arrangement of the winners.

\subsection{Counting on a moving window}

Use the patterns of Section~\ref{spatialsec} with the monotone grid choices there. These choices can be fixed by a rule on each finite prefix, using rational lower enclosures of the caps. Keep $m\ge3$, $N>2m$, $\alpha=1-1/m+2/N$ and either the unrestricted catalogue or the catalogue at a specified squared diameter $h$. Set
\[
  \begin{gathered}
  P_N=2^N/\xi_N,\qquad Z_N=(\mathbb Z/P_N\mathbb Z)^{d-1},\\
  R_N=\max\big(\{1\}\cup
        \{\|a-b\|_\infty:a,b\in W,\ W\text{ in the unrestricted catalogue}\}\big).
  \end{gathered}
\]
For $d=1$ the group $Z_N$ has one element. A letter assigns a bit to each site of $Z_N$. For $R=R_N$ use all words of $2R$ letters as vertices. Each word $e$ of $2R+1$ letters gives an edge from its first $2R$ letters to its last $2R$ letters. Number the letters of the edge from $-R$ through $R$.

For each $z\in Z_N$, try each eligible pattern $W$ and observer $a=(a_1,a')\in W$. Read, for $b=(b_1,b')\in W$, the bit
\begin{equation*}\tag{7.a}\label{localread}
                  e(b_1-a_1,z+b'-a').
\end{equation*}
The transverse coordinate is reduced modulo $P_N$. Count all original sites even if some residues agree. For an auxiliary pattern the read succeeds if the number of ones exceeds $\alpha\#W$. For a main pattern let $n_j$ count the ones of colour $j$, put $A_j=c^-_{j,N}\#W$, and require
\begin{equation*}\tag{7.b}\label{localcount}
 n_0+\sum_{j=1}^J\min(n_j,A_j)
          +\max_{1\le j\le J}(n_j-A_j)_+
                        >\alpha(1-1/D)\#W .
\end{equation*}
This is \eqref{digitcap} maximized over the distinguished column. The best column restores the largest clipped excess. Mark $z$ if any read succeeds, counting it only once. Write $A(e)$ for the number of marks and $D(e)$ for the number of ones in the central letter, whether marked or not.

For example, take the one-dimensional pattern $W=\{0,1,2,4\}$ and $\alpha=17/24$ after \eqref{digitvalue}. Repeat the word $110$ periodically. A placement starting at any multiple of three reads three ones out of four and marks all three residues. Thus a walk of length three has three marks and two occupied sites, giving ratio $3/2$. Repeated residues account for two of the three ones in each successful read.

For a rational $q>1$ give this edge weight $A(e)-qD(e)$. A positive cycle means a directed cycle of strictly positive total weight. This is a finite arithmetic test. Equivalently there is no vertex function $p$ satisfying
\begin{equation*}\tag{7.c}\label{cycledual}
         p(\operatorname{head}e)\ge p(\operatorname{tail}e)+A(e)-qD(e)
                         \quad\text{for every edge}.
\end{equation*}
Indeed sum along each cycle. Conversely, when no positive cycle exists, take at each vertex the largest weight of a path ending there, allowing a path of length zero. Removing repeated-vertex loops never decreases weight, so paths of length at most the number of vertices minus one suffice.

\begin{theorem}[Local cycle formula]\label{cycletheorem}
Let $H_{m,N}(I)$ be the maximum of one and the ratios $\sum A(e)/\sum D(e)$ over simple cycles of positive denominator for the indicated catalogue. Then
\begin{equation*}\tag{7.d}\label{cyclelimit}
   \sup_{N>2m} H_{m,N}(I)
    =\lim_{N\to\infty} H_{m,N}(I)=\Psi_I(1/m),
\end{equation*}
where $\Psi_I$ is the constant with ordinary cubes omitted from the common family in the proof of Theorem~\ref{digitthm}. In particular $\Phi_I(1+)=\inf_{m\ge3}\sup_{N>2m}H_{m,N}(I)$. At a singleton outside the main diameters, the right-limit formula remains true using just the one-dimensional graph for the horizontal auxiliary words with their original $d$-dimensional diameter conditions.
\end{theorem}

\begin{proof}
A closed walk specifies a periodic horizontal string of layers. Indeed the overlap of consecutive words identifies their common letters, also across the seam. If its length is $p$ and its edges are $e_i$, repeated use of the overlap gives $e_i(t,z)=e_{i+t\bmod p}(0,z)$ for every $|t|\le R$. This proves consistency even when $p<2R$. Conversely each periodic string gives such a walk. A zero-denominator walk has all central bits zero, hence all its bits zero and no successful read. Decomposition into simple cycles therefore shows that no walk of positive denominator beats the best cycle. In particular $H_{m,N}(I)>q$ is exactly the positive-cycle test.

Consider a walk of period $p$ and extend its bits to the integer lattice with periods $p,P_N,\ldots,P_N$. For every marked site fix a successful read, periodically. In each coordinate take $K$ consecutive periods, forming a rectangular box of sites. Use as input the open cubes of its one-sites. Disregard a boundary layer $R_N$ sites thick on each face. All sites of each witnessing pattern for the remaining marks are in the box. By the upper-bound argument of \eqref{digitatheight}, the corresponding actual output covers each marked cube up to null sets. A crop has its original diameter and a main read covers its full parent by Lemma~\ref{variantreduction}. Only the occupied sites of the read are needed for this argument, even if the true crop extends beyond the box. The denominator counts $K^d\sum D(e)$ sites and the numerator is at least $K^d\sum A(e)-O_{m,N,p}(K^{d-1})$. Indeed the number of discarded sites is at most $2R_N K^{d-1}(P_N^{d-1}+(d-1)pP_N^{d-2})$ by summing over faces, with only the first term for $d=1$. Let $K$ tend to infinity at fixed graph and walk. This proves $H_{m,N}(I)\le\Psi_I(1/m)$.

Conversely use any placement in \eqref{digitvalue} at the same $N$. If the occupied patterns and retentions all fit without identifications inside one box of $P_N$ sites per coordinate, repeat the denominator periodically. Every numerator site is then marked. Additional bits can only increase the left sides of the local tests. This gives at least the placement ratio on a closed walk. For the limit it suffices to use the placements in the lower-bound proof of \eqref{digitatheight}. They come from a fixed finite list, so their translated supports lie in a fixed bounded physical box for all large $N$. After a common lattice translation they fit in one period of physical side $2^N$. That proof gives the lower bound for the limit inferior and hence \eqref{cyclelimit}.

With the monotone choices, the scores themselves are nondecreasing in $N$. Subdivide the periodically extended one-sites, repeating the old transverse pattern twice in each coordinate to fill the new physical period. For every old mark the old retention subdivides inside the same actual shape, and the threshold loss is controlled as after \eqref{digitatheight}. Every subsite of a marked site is therefore marked and the input fraction is unchanged. This gives a closed walk on the finer graph even if the old period was shorter than a pattern.

Finally use the cube-removal argument of Theorem~\ref{digitthm}. Off the main diameters, Lemma~\ref{horizjump} identifies the right limit with the horizontal one. Ordinary intervals can be removed there by the same argument, since an auxiliary member exists at each diameter. Apply the preceding graph proof on the line with the horizontal crop tests. The comparison with the original dimension is at the right limit only.
\end{proof}

\subsection{A test by recurrence of diameter sets}

For rational $q>1$ mark a pair $(m,N)$ when the unrestricted graph has a positive cycle at $q$. For each $m,N$ let $S_{m,N}(q)$ consist of the positive squared diameters where the restricted graph has a positive cycle at $q$. Each $S_{m,N}(q)$ is a finite union of intervals with rational ends and specified endpoint inclusion, allowing singletons. Indeed the finite list of tagged patterns is constant on each part of the partition by all the squared endpoints from Section~\ref{spatialsec}. Test the graph once per open part and separately at its ends. Define
\begin{equation*}\tag{7.e}\label{recurlocus}
   \mathcal R(q)=\bigcap_{m\ge3}\bigcup_{N>2m} S_{m,N}(q).
\end{equation*}
Call $q$ recurrent in the unrestricted graph if for every $m\ge3$ some $(m,N)$ is marked. These tests use no unknown halo constant.

\begin{theorem}[Spatial recurrence for arbitrary arrays]
For\label{spatialrecurrence} every original array of Appendix~\ref{bands} and rational $q>1$, unrestricted recurrence at $q$ is equivalent to $C\ge q$, and
\[
        \mathcal R(q)=\{r^2:r>0,\ C_r\ge q\}.
\]
In particular
\begin{equation*}\tag{7.f}\label{recureq}
 \boxed{\ C=J_1\quad\Longleftrightarrow\quad
 \begin{gathered}
 \text{for every rational }q>1\text{ recurrent in the}\\
 \text{unrestricted graph, }\mathcal R(q)=(0,\infty).
 \end{gathered}\ }
\end{equation*}
Thus $C$ is the supremum of one and the unrestricted recurrent levels, $C_r$ is the supremum of one and the levels with $r^2\in\mathcal R(q)$, and $J_1$ is the supremum of one and the levels with $\mathcal R(q)=(0,\infty)$.
\end{theorem}
\begin{proof}
The strict cycle inequalities also detect equality at the limiting threshold. To see this, omit ordinary cubes as in \eqref{cyclelimit} and take $0<\delta<1/m$. For a finite list active on $E$ at density $1-\delta$, thin $E$ on each atom of the membership partition of the list, including its exterior, by the factor
\[
                     \theta=(1-1/m)/(1-\delta).
\]
Lebesgue measure is nonatomic and $|E|<\infty$, so the new input has measure $\theta|E|$ and exactly $\theta$ times the old input mass in each member. Every strict test still passes at density $1-1/m$. The same actual variants or crops work and no diameter changes. Exhausting the original output by finite lists gives
\[
 (1-1/m)\Psi_I(1/m)\ge (1-\delta)\Psi_I(\delta).
\]
By the cube-removal comparison in Theorem~\ref{digitthm}, the right side tends to $C_I:=\Phi_I(1+)$ as $\delta\downarrow0$. Hence $\Psi_I(1/m)\ge C_I/(1-1/m)>C_I$ for every $m\ge3$.

If $C_I\ge q$, \eqref{cyclelimit} now gives a strictly positive cycle at some $N>2m$ for each $m$. Conversely such cycles imply $\Psi_I(1/m)>q$ for each $m$ and hence $C_I\ge q$. Apply this to the unrestricted catalogue and to each singleton, and use $J_1=\inf_r C_r$. If $J_1<C$, choose $J_1<q<C$ rational to disprove coverage. When $J_1=C$, each singleton has the unrestricted value. Equivalently, one may require coverage at every lower rational $q_0>1$ whenever a larger rational $q_1$ is unrestrictedly recurrent, by rational density.
\end{proof}

Thus in \eqref{variablecover} the observed strip fractions specify which diameter ranges should recur. In the general case \eqref{localread}--\eqref{localcount} determine the ranges by all the local displacements. The number of layers and the finite graph size have no asserted efficient bound in terms of the number of original labels.

\section{Exceptional diameters and the limits of countable tests}\label{treesec}

There is a difference between counting finite configurations and determining whether their diameter sets cover an entire axis. We establish how complicated the latter condition can be, even when all main data are fixed.

\subsection{The level sets of a fixed array}

Let $\mathcal E$ consist of all actual full-parent diameters and both boundary diameters in \eqref{bandspan}, including copies. This is a countable set of numbers with rational squares.

\begin{proposition}[Level sets]\label{levelsets}
For any original realization and any $s>1$,
\[
        \{r:C_r\ge s\}=G_s\cup E_s ,
\]
where $G_s$ is a $G_\delta$ set and $E_s\subseteq\mathcal E$. In particular this holds for the set where $C_r=C$. The strict-gap set $\{r:C_r<C\}$ is either countable or of cardinality $\mathfrak c$.
\end{proposition}
\begin{proof}
For $m\ge3$ and rational $1<q<s$ take the set $O_{m,q}$ of diameters admitting a finite list of auxiliary crops with strictly interior spans, active at deficit $1/m$ on an input of positive finite measure, whose output union exceeds $q$ times the input measure. This set is open. Vary the right cut points continuously with the diameter, keeping each in its open winning cell. Symmetric-difference continuity preserves all the strict inequalities on the fixed list and input. Now put $G_s=\bigcap_{m,q}O_{m,q}$. Every member of $G_s$ has $C_r\ge s$. Conversely outside $\mathcal E$ only these crops remain after omitting cubes. The cube estimate in Theorem~\ref{digitthm} and finite exhaustion prove the reverse inclusion there. Only actual geometric endpoints are needed for $\mathcal E$.

The complement of $G_C$ is a countable union of relatively closed sets. If uncountable, one of its intersections with compact bands contains an uncountable compact subset. In such a compact subset the points having a neighborhood with only countably many points of the subset form a countable set, by the rational interval base. The remainder is a nonempty closed set without isolated points. Nested pairs of disjoint closed intervals of decreasing lengths meeting this remainder in their interiors give continuum many points. Removing $E_C$ leaves the same cardinality.
\end{proof}

\subsection{A tree read from the spatial data}

We use a sequence of finite records, one per round, containing the actual masks, labels, numerical grid data and copying factors. Each record is encoded by an integer. The physical scales are dyadic rationals, the masks are finite and the caps are fixed by the depths. The choice of a lower cap approximation can be made deterministic by enumerating rational enclosures in a fixed order until the required precision is certified and taking the running maxima of their nonnegative lower endpoints. The optional inclusion of marked parents can be recorded by one bit per fresh marked entry. The real-valued tolerances used to prove existence of some arrays play no role in the records. Translations, crop cuts and rational-box variants require no further coordinates. Give each coordinate its discrete topology. Common finite initial records describe basic neighborhoods. A tree on $\mathbb N_0=\{0,1,\ldots\}$ is a prefix-closed set of finite strings. An infinite branch is an infinite string all of whose prefixes are in the tree. A tree without such a branch is called well-founded.

\begin{theorem}[Exact tree criterion]\label{treeupper}
One can assign to each original array a tree whose membership tests for individual nodes use only finite records and for which
\[
                     C=J_1 \quad\Longleftrightarrow\quad
                   \text{the assigned tree is well-founded}.
\]
\end{theorem}
\begin{proof}
A first choice specifies one rational $q>1$, an integer $m_0\ge3$ and a compact squared-diameter band $[1/l,l]$ with integer $l\ge2$. Encode finite choices by integers. Subsequent steps supply simultaneously the following two witnesses.
\begin{enumerate}
\item For each successive $m=3,4,\ldots$ give $N_m>2m$ for which the unrestricted graph has a positive cycle at $q$.
\item Avoid the union of $S_{m_0,N}(q)$ over $N>2m_0$. Start with the entire band. Independently of the records enumerate all candidate pairs of such $N$ and closed rational subintervals of the band, allowing singleton intervals. At step $j$ take the proposed interval for the $j$th pair as obstacle $K_j$ if it is contained in $S_{m_0,N}(q)$, and the empty set otherwise. Give a nonempty closed rational interval inside the band of length at most $2^{-j}$, nested inside its predecessor and disjoint from $K_1,\ldots,K_j$.
\end{enumerate}
Keep the empty root and all finite strings passing their checks. The obstacles cover the required union inside the band, including retained endpoints, by rationality of the finite interval descriptions. A branch gives an uncovered point by compactness. Any uncovered point supplies nested intervals by keeping the point in their relative interiors as in Theorem~\ref{countcriterion}. Thus a branch exists exactly when \eqref{recureq} fails. For a proposed noninitial node one only needs the prefix through the largest of the supplied $N_m$ and the obstacle indices $N$ used so far. Fix the lattice and cap approximation rules once for all arrays. The tree is countably branching. Having nodes of every finite length by itself does not supply a branch.
\end{proof}

\subsection{Encoding any tree by the positions of winners}

\begin{theorem}[Sharpness of the tree criterion]\label{treelower}
In every finite dimension there is a fixed schedule of paired masks, with fixed main arrays and all within-mask two-point counts fixed, on which each rooted tree $T$ on $\mathbb N_0$ can be encoded by reflecting selected second members. Each finite record depends on only finitely many membership bits of $T$. All strict-gap sets are contained in one compact set of Hausdorff dimension zero, independent of $T$. In all cases $C=20/9$ and $C_r=C$ whenever $r^2$ is rational. Nevertheless
\begin{equation*}\tag{8.a}\label{treevalues}
 J_1=\begin{cases}
            20/9,&T\text{ has no infinite branch},\\
            16/9,&T\text{ has an infinite branch}.
      \end{cases}
\end{equation*}
\end{theorem}
\begin{proof}
Use $a=b=3/4$ in Theorem~\ref{orientthm}. Work in the diameter coordinate $z=r/\sqrt d$. A pair at side $u$ supplies the full point $z=u$ and a crop interval strictly to its left inside $[u(1-2/B^2),u)$. Use the escaping copies of Corollary~\ref{orientclosed}, so that only fresh entries affect recurrence at any fixed $r$. The initial covers stay left-oriented.

\smallskip\noindent\emph{Codes with a gap to the left of each finite endpoint.}
Set $Q_j=4^{3^j}$ for $j\ge1$. For bits $b_j\in\{0,1\}$ write
\[
              x(b)=1+\sum_{j\ge1} b_j/Q_j,\qquad
              X=\{x(b):b\in\{0,1\}^{\mathbb N}\}\subset[1,4/3].
\]
The tail after $j$ is less than $1/(3Q_j)$ and at most $2/Q_{j+1}$. The first differing digit determines the order. If the last one of a finite code occurs at $j$, every smaller point of $X$ is at distance at least $2/(3Q_j)$. The all-zero code is the minimum. Each finite code is dyadic rational. Every code with infinitely many ones has irrational square. Indeed if $x^2=A/D$ then its positive difference from the square of its $j$th partial sum is at least $1/(D Q_j^2)$, yet it is at most $6/Q_{j+1}=6/Q_j^3$.

Interpret successive completed blocks $0^{k_1}1,0^{k_2}1,\ldots$ of $b$ as the integers $k_1,k_2,\ldots$. A word is allowed if each completed initial sequence is a node of $T$. A final string of zeros imposes no requirement. Let $X_T$ consist of the points of allowed infinite words. It is closed, since a violation occurs in a finite prefix and the coding is a continuous injection of a compact space. The infinite-one codes in $X_T$ correspond exactly to the branches of $T$.

\smallskip\noindent\emph{Covering the complement.}
At parameter $B$ take the union $Y_B(T)$ of the closed intervals
\[
 \left[1+\sum_{j=1}^B b_j/Q_j,\
        1+\sum_{j=1}^B b_j/Q_j+1/(3Q_B)\right]
\]
over all allowed prefixes of length $B$. Distinct left endpoints differ by at least $1/Q_B$ and $4/(3Q_{B+1})<1/(3Q_B)$, so these intervals are disjoint at each level and nest along prefixes. Their decreasing unions intersect exactly in $X_T$, by uniqueness of the nested prefixes. At level $B$ only nodes with $\sum_i(k_i+1)\le B$ have to be queried. At each $B$ there are finitely many possible unions $Y$. For \emph{each} such $Y$ prepare a finite list of extra pairs whose normalized crop interiors cover
\[
             \{z\in[1/B,B]:\operatorname{dist}(z,Y)\ge B^{-1/2}\},
\]
and whose entire normalized diameter sets avoid $Y$. Indeed put $f_i=\sqrt{(d-1+(1-i/B^2)^2)/d}$ for $i=1,2$. At a target point $z$ take a dyadic rational $u\in(z/f_1,z/f_2)$. Then $z$ lies in the crop interior, $u\le2B$, and the whole normalized diameter set lies within $2u/B^2\le4/B$ of $z$. For $B>16$ we have $4/B<B^{-1/2}$, so compactness gives the finite list. Use separate indices even when two lists require the same physical side. Reflect the second members just in the list for $Y_B(T)$. These fresh reflected ranges miss $X_T$. Every point outside $X_T$ has positive distance from some $Y_{B_0}(T)$ and is covered at all sufficiently large $B$.

\smallskip\noindent\emph{Restoring finite endpoints.}
At each sufficiently large $B$ add pairs at all sides $u=x(b)$ whose ones are confined to indices with $Q_j\le B$, including $u=1$. Reflect all these second members independently of $T$. Each finite endpoint occurs for all sufficiently large $B$. The adjacent crop intervals stay inside the gaps on the left since
\[
                   2u/B^2\le 8/(3B^2)<2/(3B).
\]
For $u=1$ they lie below $X$. They therefore miss every infinite-one code. All lists at each parameter are finite. The grids and copy factors can be fixed for all the lists before deciding which members to reflect. No uniform bound on the number of entries per parameter was stipulated in Appendix~\ref{bands}.

We have unbounded reflected parameters regardless of $T$. The only diameters missing from $\mathcal R$ are precisely
\[
 \{\sqrt d\, x(b):x(b)\in X_T,\ b\text{ has infinitely many ones}\}.
\]
All have irrational squares since $d$ is a positive integer. For every $\alpha>0$ the common compact set $\sqrt d\,X$ has covers of total $\alpha$-cost at most
$2^B(\sqrt d/(3Q_B))^\alpha\to0$ by using all binary prefixes. Theorem~\ref{orientthm} proves \eqref{treevalues}. Each finite record asks only about finitely many completed prefixes, also when it is a copy. Reflection preserves every individual two-point count.
\end{proof}

In fact the strict-gap set is homeomorphic to the space of branches of $T$ in the product topology. The binary encoding is continuous and its inverse on the infinite-one words reads each finite list through the corresponding last delimiter. The map from bits to numbers is a continuous injection from a compact space, hence a homeomorphism onto its image. Thus every closed subset of $\mathbb N_0^{\mathbb N}$ occurs up to homeomorphism as a strict-gap set. Take the tree of its prefixes with the empty root adjoined. Closedness ensures that every branch is in the prescribed set.

Taking the full tree also shows why the countable term in Proposition~\ref{levelsets} cannot generally be deleted. Intersect $\{r:C_r=C\}$ with the compact set $\sqrt d\,X$. The result consists of the finite endpoints, a countable dense subset of that compact set without isolated points. It cannot be relatively $G_\delta$. Indeed if it were an intersection of relatively open dense sets, remove its countably many individual points as further open dense conditions. Successive nested relatively closed neighborhoods of decreasing diameters inside these conditions give a point meeting all of them by compactness, a contradiction.

\subsection{What simpler record tests can and cannot do}

\begin{corollary}[Complexity on the record space]\label{recordcomplexity}
On the original arrays the property $C=J_1$ is coanalytic-complete in the following relative sense. It agrees there with a coanalytic predicate on record sequences, and every coanalytic subset of $\mathbb N_0^{\mathbb N}$ reduces continuously to this property by a map taking values in valid arrays. In particular no Borel predicate of the records decides equality for all arrays, even on the fixed paired family of Theorem~\ref{treelower}.
\end{corollary}
\begin{proof}
Here Borel sets are generated by finite-coordinate conditions under complements and countable unions. An analytic set is a projection of a closed set with an additional witness in $\mathcal N=\mathbb N_0^{\mathbb N}$, and a coanalytic set is its complement. Theorem~\ref{treeupper} makes failure equivalent to existence of a branch. Fixing a candidate branch prefix fixes the finite record indices needed for its checks. The required bound can vary with that prefix. Thus passing and failing a check are both open in the joint product, and passing every check is closed. On arbitrary codes reject malformed finite data locally. Global validity of the array is not imposed as a condition on this closed relation. Only agreement on valid arrays is asserted.

For completeness, every projection of a closed $F\subset\mathcal N\times\mathcal N$ has the form
\[
 \{x:\exists y\ \forall n\ge1,\ (x|_n,y|_n)\in R\},
\]
where $R$ consists of the pairs of equal-length prefixes of points of $F$. In the reverse direction a sequence of extensions converges to $(x,y)$, so closedness suffices. Send $x$ to the rooted tree of strings $s$ such that $(x|_{|s|},s)\in R$, adjoining the empty root. At a nonempty node $s$ membership reads only the first $|s|$ entries of $x$. This gives continuity even when $F$ is empty, in which case the tree has only the root. It has a branch exactly on the projection. Compose with Theorem~\ref{treelower} and take complements to obtain the reduction.

To see the Borel obstruction directly, analytic sets contain the closed and open sets and are closed under countable unions and intersections. For unions encode the selected index as the first witness coordinate, and for intersections interleave the countably many witnesses. In both cases the joint conditions are closed. Open sets are countable unions of basic clopen sets. Hence the sets both analytic and coanalytic form a sigma algebra containing every Borel set. Enumerate the pairs of equal-length strings by an index $i$. The relation
\[
 U(p,x)\quad\Longleftrightarrow\quad
       \exists y\ \forall n\ge1,\quad p(i(x|_n,y|_n))>0
\]
is analytic and its sections include every analytic subset of $\mathcal N$ by the prefix description. The coanalytic diagonal set $\{x:\neg U(x,x)\}$ cannot be analytic, since equality to any section $U(p,\cdot)$ gives a contradiction at $x=p$. It is therefore non-Borel. The continuous reduction just proved rules out a Borel decision rule on the records.
\end{proof}

This distinction explains the coverage condition in \eqref{recureq}. The individual graph checks are finite. Requiring coverage of all diameters, equivalently absence of an infinite branch, is an additional operation. The obstruction concerns a uniform rule on arbitrary records. It does not prevent the explicit tests for more structured choices in Section~\ref{spatialspecial}.

\subsection{A sharp restriction on estimation from records}

\begin{proposition}\label{homestimate}
In each fixed dimension the following hold on the original arrays.
\begin{enumerate}
\item For every $1<s<3$ the predicate $J_1\ge s$ is coanalytic-complete in the same relative sense as Corollary~\ref{recordcomplexity}. Its lower bound already holds with fixed main data and fixed individual auxiliary autocorrelations.
\item The least possible uniform absolute error of a Borel real-valued estimate of $J_1$ from the records is one. The conclusion is unchanged if $C$ and the values of $C_r$ on any prescribed countable set are also supplied.
\end{enumerate}
\end{proposition}
\begin{proof}
For the upper complexity bound, $J_1<s$ means that some rational $1<q<s$ has an uncovered squared diameter in \eqref{recurlocus}. Use just the obstacle part of Theorem~\ref{treeupper}. For the lower bound take dyadic rationals
\[
        \max(1/2,1/s)<a<2/(s+1),\qquad 0<b<1
\]
with $b$ sufficiently close to one that $ab>1/2$ and $1/(ab)<s$. Then $(2-a)/(ab)>s$. The proof of Theorem~\ref{treelower} uses the same diameter sets for these parameters, so its values become $s_1=(2-a)/(ab)$ and $s_0=1/(ab)$. Apply Corollary~\ref{recordcomplexity}'s reduction with these two values.

For the second assertion, $1\le J_1\le3$ by \eqref{jumpupper}, so the constant two works. Fix $0\le\epsilon<1$. Choose $a$ just above $1/2$, $b$ just below one with $ab>1/2$, both dyadic, and $\eta>0$ sufficiently small that
\[
                 s_1-(1-\eta)^{-1}>2\epsilon .
\]
Use the schedule of Theorem~\ref{treelower} but change the inactive pairs. A pair selected for reflection in that proof is included as a left and a right member. For every other pair, including the initial covers, use two homogeneous words on their respective grids. We give the details ensuring that these alternatives coexist.

At each fresh slot first prepare the oriented word and end cells as in Theorem~\ref{orientthm}. Its total winning fraction $p$ satisfies $Bp\to ab$ uniformly, so $1/(2B)\le p\le1/B$ eventually. Prepare also a homogeneous word of this exact count at weight $p$ satisfying the original difference tests and upper comparisons and the whole-word reserve tests of Theorem~\ref{stripclass}. Its existence follows from the same count-weight argument, uniform for this range of $p$. The grid is chosen sufficiently fine for both alternatives. Only oriented words need the exact full-parent point $u\sqrt d$. All words have the same crop interval, and all their diameters are between its lower endpoint and $u\sqrt d$, so the copying factors work uniformly. Each choice still depends on finitely many tree bits. The individual winning counts remain fixed, though here the autocorrelations may vary.

The homogeneous tail contributes arbitrarily small excess over the input by the proof of Theorem~\ref{stripclass}. The two-sided upper estimate of Theorem~\ref{orientthm} applies to the rest, using the full homogeneous reserves below the cutoff. Choose the initial tolerances also for Lemma~\ref{oldparents} with $\eta$ decreased if necessary. Active pairs at the finite endpoints give $C=s_1$ for every tree. In the well-founded case the active pairs recur at every diameter, hence $J_1=s_1$. In this argument an active pair means a pair selected by the tree construction, including its scaled copies. Every copy of its second entry has a first partner, and copies of a first entry made before the second was built still satisfy the same upper estimates. For a branch take its coded diameter. The parameters of active pairs contributing there are bounded, so beyond a cutoff just the homogeneous tail remains. For the other parents Lemma~\ref{oldparents} gives $|W\setminus E|\le\eta|W|$, whence $|E\cup W|\le |E|/(1-\eta)$. The homogeneous and ordinary cube excesses tend to zero in the prescribed order. Consequently $J_1\le(1-\eta)^{-1}$.

A Borel estimate with uniform error at most $\epsilon$ would separate these cases by comparison with the midpoint of the two bounds, contradicting the diagonal argument above. Finally $C$ and each fixed $C_r$ are Borel on valid records by \eqref{cyclelimit}, using countable suprema and infima of finite-coordinate scores. For fixed $r$ the catalogue test is a function of a finite discrete prefix, even if $r^2$ is irrational. Composing the continuous tree encoding with these coordinate functions and their countable limit operations gives a Borel map into the augmented data space. A Borel estimate there would therefore still yield a Borel separation on the original parameter space.
\end{proof}

\clearpage
\appendix
\linespread{0.965}\selectfont
\section{Finite duality and local differentiation error}\label{dual}

The first seven appendices supply the background used in the main text. Appendix~\ref{dual} develops finite duality. Appendices~\ref{translation} and~\ref{optimaltranslower} establish the translation bounds. For the arrays in Appendix~\ref{bands}, the label selection and estimates are in Appendices~\ref{sharptranslation}--\ref{coincidence}. These preliminary arguments are shared with \cite{paperthree}. Appendices~\ref{origjump}--\ref{interpolationIV} give the further estimates on single diameters, high densities and interpolation from that work.

We give the finite mixture and error arguments of \cite{paperone} here for completeness. The cost throughout uses the unrestricted halo. We call it doubling if $\Phi(2t)\le D\Phi(t)$ for all $t>0$ with some finite $D$. Weak type $(1,1)$ means that $|\{Mf>\lambda\}|\le C\|f\|_1/\lambda$ for all $f\in L^1$ and $\lambda>0$ with one constant $C$.

Write $\Phi=\Phi_\B$ and assume $\Phi(t)<\infty$ at each finite argument.
Testing a single region on subsets of relative measure tending down to $1/t$ shows $\Phi(t)\ge t$. Finiteness implies density. Indeed, approximate a bounded measurable set in measure by a finite union of boxes. Off their boundaries and the symmetric difference, an error above $\eps$ requires a maximal average of the difference indicator above $\eps$. The halo bounds this exceptional measure by a constant times the approximation error. Localize to remove boundedness. Uniform simple approximation now gives differentiation of bounded functions. Conversely, a density basis closed under all translations and positive dilations has finite halo at each finite argument. If $\Phi(t)=\infty$ at some $t>1$, finite subunions give indicator tests above $1/t$ at arbitrarily small relative cost in measure. Restrict each input to its active union and contract each list, together with this input, into the unit cube at diameter below $1/j$. If the contracted active union has volume $u_j>0$, take $\lceil 2^d(j+1)/u_j\rceil$ independent translations uniform on $[-1,1]^d$. Each point of the unit cube is covered by each trial with probability $u_j/2^d$, so a choice misses measure at most $2e^{-j-1}$. The total measure of the corresponding translated inputs is bounded by $(2^d(j+1)+1)$ times the original input-to-output ratio. For $j\ge1$ choose these ratios small enough that the sum of these bounds is below $1/2$. Almost every point is covered eventually. The union of the input sets then contradicts density on a set of positive measure in its complement.

For a nonempty finite list $\F=(R_i)$ put
\[
 U=\bigcup_i R_i,\quad d\nu=\ind_U\,dx/|U|,\quad
 g_i=\frac{|U|}{|R_i|}\ind_{R_i},\qquad g_\pi=\sum_i\pi_i g_i ,
\]
where $\pi$ ranges over probability vectors. Thus $\int h g_i\,d\nu=\av_{R_i}h$.
Set $\Phi^*(v)=\sup_{t\ge0}(vt-\Phi(t))$ and, for $a>0$, define
\begin{equation}\label{energy}
 e_\F(a)=\min_\pi\frac1a\int\Phi^*(ag_\pi)\,d\nu,\qquad
 \en(a,\rho)=\sup_{\F:\,\max_i\diam R_i<\rho}e_\F(a),\qquad
 \en(a)=\en(a,\infty).
\end{equation}
The minimum exists by lower semicontinuity. The energies increase weakly with $a$ since $\Phi^*$ is convex with $\Phi^*(0)=0$. We allow infinite values.

\begin{lemma}[Exact finite duality]\label{finite}
Without convexity or continuity of $\Phi$,
\begin{equation}\label{identity}
 e_\F(a)=\sup_{h\ge0\ {\rm simple\ on}\ U}
 \left(\min_i\av_{R_i}h-\frac1a\int\Phi(h)\,d\nu\right).
\end{equation}
In particular, if $0<b<e_\F(a)$, there is such an $h$ with minimum average $b$ and $\int\Phi(h)\,d\nu<ab$.
\end{lemma}
\begin{proof}
For any $\pi$, the minimum average is bounded by $\int hg_\pi\,d\nu$, and $ahg_\pi-\Phi(h)\le\Phi^*(ag_\pi)$. This gives the upper bound on the supremum. On the finite partition by membership in the $R_i$, the integral on the left before minimization is a supremum of affine payoffs in $\pi$, one for each choice of a height on each atom. For $b<e_\F(a)$ the open sets where these payoffs exceed $b$ cover the simplex. Take a finite subcover.

There is a lottery over these choices whose expected payoff exceeds $b$ against each $i$. To see this, let $K$ be the convex hull of their vectors of payoffs against the pure indices. The maximum of the finitely many affine payoffs has minimum strictly above $b$ on the compact simplex. Choose $b'$ strictly between $b$ and this minimum. If $K$ missed the closed orthant $H=\{z:z_i\ge b'\}$, take nearest points $y\in K$, $z\in H$. Then $v=z-y$ is nonzero with $v_i=(b'-y_i)_+$, and $v\cdot(x-y)\le0$ for all $x\in K$ by varying $y$ along segments. Normalizing $v$ to have sum one would give a probability vector against which every payoff is below $b'$, a contradiction. A point in $K\cap H$ gives the lottery.

Split every atom in the lottery proportions and assign the corresponding heights. By nonatomicity this realizes all the expected averages and the expected cost exactly, proving \eqref{identity}. If $m$ is the resulting minimum average and $b>0$, retain a fraction $b/m$ of each height in each atom and put zero elsewhere. The new cost is less than $(b/m)a(m-b)<ab$.
\end{proof}

Call a translation-invariant basis \emph{recurrent} if each finite list can be contracted by a common arbitrarily small positive factor into the basis. Closure under all translations and positive dilations implies recurrence. In the next result the cost uses the global halo at every diameter cutoff.

\begin{theorem}[Local error and the gap at one]\label{gap}
Let $\B$ be translation invariant with finite halo at every finite argument. For $Q_0=(0,1)^d$,
\begin{equation}\label{error}
 L_\B:=\inf_{a,\rho>0}\en(a,\rho)=
 \max_{\substack{f\ge0\ {\rm compactly\ supported}\\ \int\Phi(f)<\infty}}
 \esssup_{x\in Q_0}\big(\oD_\B f(x)-f(x)\big).
\end{equation}
The basis is positive exactly when $L_\B=0$. For a doubling halo, $L_\B$ is zero or infinity. In the latter case one function has infinite upper derivative almost everywhere on $Q_0$.

Under recurrence, positivity is equivalent to $\en(a)<1$ at some $a>0$. In this case $\Phi$ is doubling, $\en(a)\to0$ as $a\downarrow0$, and
\begin{equation}\label{weak}
 |\{M_\B f>\lambda\}|\le C\int_{\R^d}\Phi(|f|/\lambda)\qquad(\lambda>0).
\end{equation}
If the basis is recurrent and negative, then $\en(a)\ge1$ for every $a>0$, and $\en(a)=\infty$ at every argument if $\Phi$ is doubling.
\end{theorem}
\begin{proof}
If $\en(a,\rho)<c<\theta$, pairing with a minimizing mixture on any list of regions of diameter below $\rho$ with averages of $h\ge0$ above $\theta$ gives
\begin{equation}\label{pair}
 a(\theta-c)|U|\le\int_U\Phi(h).
\end{equation}
Open superlevel sets can be exhausted in measure by finite subunions. Apply \eqref{pair} to $h=f\ind_{\{f>M\}}$. For $\theta>L_\B$ choose the indicated $a,\rho,c$. The exceptional measure tends to zero as $M\to\infty$. The bounded truncations differentiate, so the upper error is at most $\theta$ almost everywhere and the lower derivative is at least $f$. This proves the upper bound, even without compact support. For finite $L_\B$ take a countable sequence of $\theta$ decreasing to $L_\B$. When $L_\B=0$ split signed or complex inputs into their nonnegative parts.

For the reverse bound let $0<b_j\uparrow L_\B$ strictly, including the case $L_\B=\infty$. The zero case is immediate. For any $\eps_j>0$ choose $a_j>0$ with $a_jb_j<\eps_j$. Since $\en(a_j,1/(j+1))\ge L_\B>b_j$, some list of diameter bound $1/(j+1)$ has $e_\F(a_j)>b_j$. Lemma~\ref{finite} gives a simple input with minimum average $b_j$ and normalized cost below $\eps_j$. Assign each region to one half-open unit lattice cube meeting it. Their group unions lie in the respective triple cubes and have multiplicity at most $3^d$ almost everywhere. Thus the sum of the costs over group unions is at most $3^d\eps_j|U|$ and their volumes sum to at least $|U|$. Some group has cost per unit volume at most $3^d\eps_j$. Translate its cube to $[0,1)^d$ and restrict the input to its union $V\subset[-1,2]^d$. Write $u=|V|$. Erase values at most $1/j$. The averages lose at most $1/j$, and the nonzero set has measure at most $j3^d\eps_j u$.

Take $\lceil4^d(j+2)/u\rceil$ independent translations uniform on $[-2,2]^d$. Each point in $Q_0$ is hit by a given translate of $V$ with probability $u/4^d$. Some choice therefore misses measure at most $2e^{-j-2}$. The maximum of the translated inputs has cost $O_d((j+2)\eps_j)$ and nonzero set of measure $O_d(j(j+2)\eps_j)$. Choose $\eps_j$ so these costs are summable and the latter measures sum to less than $1/2$. The supremum $f$ of the maxima is supported in $[-3,4]^d$. Since $\Phi\ge{\rm id}$, the terms are summable almost everywhere and their positive supremum is attained there. Hence $\int\Phi(f)<\infty$ even for discontinuous $\Phi$, after a null modification. Almost every point of $Q_0$ is covered eventually, so $\oD_\B f\ge L_\B$ there, while $f=0$ on at least half the cube. This proves \eqref{error} and attainment.

Recurrence preserves every normalized incidence partition at arbitrarily small scales, giving $\en(a,\rho)=\en(a)$. If $\en(a)<c<1$, use \eqref{pair} with $\theta=1$ to obtain \eqref{weak}. With $c<\theta<1$ fixed, testing $t\ind_E$ gives
$\Phi(t/\theta)\le\Phi(t)/[a(\theta-c)]$ for $t>1$. Iterate to a factor at least two. For $1/2<t\le1$ use $\Phi(2t)/\Phi(t)\le2\Phi(2)$, and below this range the quotient is two. This gives doubling at all positive arguments. For any doubling constant $D>2$ we have
$2vt-D\Phi(t)\le v(2t)-\Phi(2t)$. Taking the supremum and using the normalization in \eqref{energy} yields
\[
 \Phi^*(2v/D)\le D^{-1}\Phi^*(v),\qquad
 \en(2a/D,\rho)\le\tfrac12\en(a,\rho).
\]
Iteration from any finite value of $\en(a,\rho)$ gives $L_\B=0$. Hence in the doubling case $L_\B>0$ forces all these energies to be infinite. Under recurrence iteration from a finite unrestricted value gives $\lim_{a\downarrow0}\en(a)=0$ by monotonicity. Conversely $L_\B=0$ under recurrence gives a global value below one.
\end{proof}

\section{Translation tests and the lower bound}\label{translation}

We give the lower estimates from \cite{papertwo}. The estimates for a maximal operator require translation invariance and do not require arbitrarily small sets. They therefore apply even to a subfamily at a single prescribed diameter. Write
\[
        \ell(t)=\frac{1+\log^+ t}{\log(e+\log^+ t)}\quad(t>0),\qquad \ell(0)=1.
\]
For a nonempty family of open regions the ratio $\Phi(t)/t$ is nondecreasing for $t>1$. Indeed, given $1<s<t$, fix a finite list active for $E$ at level $1/s$. Keep exactly the fraction $s/t$ of $E$ on each atom of membership in the listed regions, using nonatomicity. Every region is still strictly active at level $1/t$. Finite exhaustion of the open superlevel set proves the assertion. We can therefore interpolate lower bounds between consecutive test heights.

\subsection{A lower bound from random translations}

\begin{theorem}[The translation alternative]\label{transgap}
Let $\B$ be a translation-invariant Busemann--Feller basis in $\R^d$ with finite halo at every finite argument. Either $M_\B$ has weak type $(1,1)$ or
\[
 \Phi_\B(t)\gtrsim t\,\frac{\log t}{\log\log t}\qquad(t\ge e^e).
\]
The estimate in the second alternative has an absolute implied constant. In particular, if the basis fails to differentiate its native class, this lower bound holds even on every restriction to diameters below a fixed positive number.
\end{theorem}
\begin{proof}
Write $\Phi=\Phi_\B$ and
\[
 c_G(z)=|G\cap(G+z)|,\qquad e(G)=|G|^{-3}\int c_G^2 .
\]
Consider two ways to obtain a list $G_1,\ldots,G_m$ for which
\[
 \max_i\frac1m\sum_{j=1}^m
 \frac{\int c_{G_i}(z)c_{G_j}(z)\,dz}{|G_i|^2 |G_j|}\le\eta
 \tag{T}\label{translist}
\]
at arbitrarily small $\eta>0$. If $\inf e(G)=0$, take a single region. Alternatively suppose that for every $\eps>0$ there are arbitrarily long lists with
\[
 \sup_z|G_i\cap(G_j+z)|\le\eps\min(|G_i|,|G_j|)\qquad(i\ne j).
\]
By Fubini the numerator in \eqref{translist} equals $\int |G_i\cap(G_j+z)|^2\,dz$. Bounding one factor by its supremum gives $\eps+1/m$ in \eqref{translist}, since $e(G_i)\le1$.

\smallskip\noindent\emph{If neither list is available.}
Suppose $e(G)\ge 2c>0$ uniformly, and the lengths of the above lists are bounded by $m_0$ for some fixed $0<\eps<1$. We first verify
\[
 |G+G-G|\lesssim_{\B,c,d}|G|.
\]
Put $S=\{z:c_G(z)>c|G|\}$. From $\int c_G=|G|^2$ and $c_G\le|G|$ we obtain $c|G|\le |S|\le |G|/c$. Since every $G+z$ with $z\in S$ is active for $\ind_G$ at $c$, we have $|G+S|\le\Phi(1/c)|G|$.

Here are the details of the sumset step, using the minimum-growth argument of Petridis \cite[Proposition 2.1]{petridis}. Take the finite index sets $A,B$ of dyadic cubes of side $h$ whose closures are contained in $G,S$, respectively. Both sets being approximated are bounded and open, using translation continuity for $S$. For sufficiently small $h$,
$h^d\#(A+B)\le |G+S|$ and $h^d\#B\ge|S|/2$.
Choose $\varnothing\ne X\subset B$ minimizing $b_0=\#(X+A)/\#X\le 2\Phi(1/c)/c$. Then
\[
 \#(D+X+A)\le b_0\#(D+X)
\]
for every finite $D$. Indeed, insert $u+X$ in order for $u\in D$. If $u+Y$, $Y\subset X$, is its overlap with the preceding union, $u+Y+A$ is already present in the enlarged union. Hence the increase there is at most $\#(X+A)-\#(Y+A)\le b_0(\#X-\#Y)$. Take $D=A$. For each element of $A+A-A$ fix a representation $p-q$ with $p\in A+A$, $q\in A$. The injection $(p-q,x)\mapsto(p+x,q+x)$ gives
$\#(A+A-A)\#X\le\#(A+A+X)\#(A+X)\le b_0^3(\#X)^2$.
The triple sum of the inner approximations to $G$ is covered by $\#(A+A-A)$ cubes of side $3h$. The inner approximations by closed cubes increase to $G$ under dyadic refinement. Since $h^d\#X\le |S|\le |G|/c$, passage to their triple sums gives $|G+G-G|\le 3^d(2\Phi(1/c)/c)^3|G|/c$.

Write $\mathcal H_\alpha(E)=\{M_\B\ind_E>\alpha\}$, and use $\mathcal H^-_\alpha$ for the reflected basis, with the same halo. From a finite active list select by decreasing volume, skipping a region $R$ if it meets a retained $G$ and a translate $K$ of $R$ satisfies $|K\cap G|>\eps|K|$. The retained multiplicity is at most $m_0$. Indeed for a pair meeting at a common point, rejection of the later region would have followed from any translated overlap exceeding $\eps$ times its volume, which is the smaller of the two volumes. Every skipped $R$ charged to $G$ lies in
\[
 G+K-K\subset
 \mathcal H^-_\eps\big(\mathcal H_\eps(G+G-G)\big).
\]
Indeed $K+G-G$ lies in the inner halo by translating $K\cap G$. For $a\in K$ and $g\in G$, the region $a+g-K$ meets that halo on $a+g-(K\cap G)$. Its relative intersection exceeds $\eps$. The union charged to $G$ therefore has measure at most $\Phi(1/\eps)^2|G+G-G|$ by reflection and two applications of the halo estimate, independently of the skipped list. Summing over the retained regions for an input $|f|$ at height $\lambda$ gives the bound $C m_0\|f\|_1/\lambda$. Finite exhaustion proves weak type $(1,1)$.

\smallskip\noindent\emph{The consequence of \eqref{translist}.}
Let $a_k=\Prob\{\operatorname{Poisson}(1)\ge k\}$. For fixed $k\ge2$ choose $\eta\le a_{k-1}^2/16$ and a list satisfying \eqref{translist}. Put all shapes in $[-D,D]^d$. In $[-L-D,L+D]^d$ take independent Poisson processes of translation vectors, with intensity $1/(m|G_i|)$ for type $i$. Equivalently the count of each type is Poisson with mean its intensity times the box volume, and given the count its vectors are independent uniform points. For disjoint measurable center sets the counts of each type are independent Poisson variables with means equal to the intensity times the corresponding volumes. In fact, conditionally on the total count $r$ of that type, the joint generating function on sets of relative volumes $p_l$ is $(1+\sum_l p_l(z_l-1))^r$. Averaging in $r$ gives $\prod_l\exp((\E r)p_l(z_l-1))$. In $Q=[-L,L]^d$ the covering count $N(x)$ has the Poisson law of mean one. Put $E=Q\cap\{N\ge k\}$. Then $\E|E|=a_k|Q|$.

Insert a specified additional copy $u+G_i$, $u\in Q'=[-L+D,L-D]^d$. Recompute $E$ with count $N+\ind_{u+G_i}$. The inserted copy's average of $\ind_E$ has mean $a_{k-1}$. For two points of this copy the remaining counts are sums of their common Poisson count and two independent residual counts, all three independent by splitting the center sets. Conditional on the common count, the threshold events are independent. The residual counts have the same mean because both total counts have mean one. Thus, writing $C$ for the common count and $p(C)$ for the conditional probability of either event, their covariance is $\Var(p(C))\le\E(p(C)-p(0))^2\le\Prob(C>0)$. This probability is bounded by the mean
\[
 m^{-1}\sum_j c_{G_j}(x-y)/|G_j|.
\]
Averaging over two uniform points of the inserted copy gives variance at most $\eta$ by \eqref{translist}. Chebyshev gives activity above $a_{k-1}/2$ with probability at least $3/4$.

The expected sum of volumes of actual active copies with centers in $Q'$ is therefore at least $3|Q'|/4$. Indeed, for each type one may remove a distinguished point in the sum over centers and integrate it back against the intensity, by $r\Prob(Z=r)=(\E Z)\Prob(Z=r-1)$ for a Poisson count $Z$. This applies to the test recomputed with the distinguished point inserted. Let $V$ be the union of these active copies. This is a random finite union inside $Q$, and $|V|\le\Phi(2/a_{k-1})|E|$ whenever $|E|>0$. If $|E|=0$ then $V=\varnothing$. Cauchy--Schwarz on the product of space and probability gives
\[
 \frac34|Q'|\le \E\int_Q\ind_V N
 \le (\E|V|)^{1/2}\left(\int_Q\E N^2\right)^{1/2}.
\]
Since $\E N^2=2$ on $Q$, we obtain
\[
 \Phi(2/a_{k-1})a_k |Q|\ge 9|Q'|^2/(32|Q|).
\]
Let $L\to\infty$. Now $ka_k\le a_{k-1}$ by the Poisson identity, so for $t_k=2/a_{k-1}$ we have $\Phi(t_k)/t_k\ge9k/64$. Also $t_{k+1}=2/a_k\le2e\, k!$. Thinning on finite incidence atoms makes $\Phi(t)/t$ nondecreasing. Since $\log t/\log\log t\lesssim k$ on $[t_k,t_{k+1}]\cap[e^e,\infty)$ this proves the bound. We refine the coefficient below. If any small-diameter restriction had weak type $(1,1)$, every $f\in L^1$ would differentiate. Indeed for $g$ continuous of compact support the limiting error for $f$ is bounded by the restricted maximal function of $f-g$ plus $|f-g|$. At height $\delta>0$ the exceptional measure is $O(\|f-g\|_1/\delta)$ and can be made arbitrarily small. Recall $\Phi\ge{\rm id}$. This proves the last assertion.
\end{proof}

\section{The sharp constant in the translation estimate}\label{optimaltranslower}

An insertion of several translates uses their common intersection as input and measures their entire union as output.
\begin{theorem}[Sharp coefficient]\label{sharpcoefficient}
Let $d\ge1$. If a translation-invariant Busemann--Feller basis in $\R^d$ has finite halo at every finite argument and its maximal operator fails weak type $(1,1)$, then
\begin{equation*}\tag{C.a}\label{optimalbound}
              \liminf_{t\to\infty}\frac{\Phi_\B(t)}{t\ell(t)}\ge 2^d .
\end{equation*}
In particular the lower bound holds for a negative density basis with finite halo.
\end{theorem}
\subsection{From a common intersection to a lower bound}

\begin{lemma}[Insertion of several translates]\label{multicopy}
Suppose there are constants $b\ge1$, $0<c<1$ and an integer $n$ such that for every region $G$ one can choose a family of at most $n$ translates with common intersection of volume at least $c|G|$ and union of volume at least $b|G|$. Under the hypotheses of Theorem~\ref{sharpcoefficient}, the lower limit in \eqref{optimalbound} is at least $b$.
\end{lemma}
\begin{proof}
Use the arbitrarily small bounds $\eta$ in \eqref{translist} supplied by Theorem~\ref{transgap}. For every $G_i$ in the list choose such a union $O_i$ and a Borel subset $H_i$ of the common intersection of measure exactly $c|G_i|$. Translate each configuration as a whole so that one of its constituents is $G_i$. Thus $H_i\subset G_i$. In particular $c_{H_i}\le c_{G_i}$. Put
\[
 b_*=\frac1m\sum_i |O_i|/|G_i|\in[b,n].
\]
Fix $0<\tau,\eps<1$. Repeat the center construction of Theorem~\ref{transgap} with intensities $\tau/(m|G_i|)$, choosing the enclosing margin $D$ large enough for all the $O_i$. At each center of type $i$ place both $H_i$ and $O_i$ with that center. In $Q$ the respective counts $N_H,N_O$ have Poisson means $\tau c,\mu=\tau b_*$. They may be dependent.

For each fixed $k\ge2$ take $\eta$ sufficiently small as specified below before choosing the list and then the enclosing boxes. Let $a_k=\Prob\{\operatorname{Poisson}(\tau c)\ge k\}$, $E=Q\cap\{N_H\ge k\}$, and $t_k=((1-\eps)c a_{k-1})^{-1}$. Insert the whole configuration of type $i$ at $u\in Q'$ and recompute $E$. Then $|E\cap(u+H_i)|/|G_i|$ has mean $c a_{k-1}$ and variance at most
\[
 \frac{\tau}{m}\sum_j
       \frac{\int c_{H_i}c_{H_j}}{|G_i|^2|G_j|}\le\tau\eta .
\]
Indeed the two-point common center calculation uses $H_j$ for the remaining process, and both inserted test points range over $u+H_i$. The normalization uses $|G_i|$ throughout. Take $\tau\eta<\eps^3 c^2 a_{k-1}^2$. With probability at least $1-\eps$ the tested fraction exceeds $1/t_k$, so every constituent translate is active.

For the original process count $O_i$ once for each successful center in $Q'$. By the insertion identity of Theorem~\ref{transgap} the expected sum of these volumes is at least $(1-\eps)\mu|Q'|$. Their multiplicity is bounded by $N_O$ and their finite union lies in the halo of $E$. Its volume is therefore at most $\Phi_\B(t_k)|E|$ in each realization, also when $|E|=0$. Apply Cauchy--Schwarz in space and probability to the indicator of this finite union times $N_O$. Since $\E|E|=a_k|Q|$ and $\E N_O^2=\mu+\mu^2$,
\[
 (1-\eps)^2\mu^2 |Q'|^2\le
    \Phi_\B(t_k)a_k |Q|^2(\mu+\mu^2).
\]
Sending the box size to infinity gives
\[
 \Phi_\B(t_k)a_k\ge(1-\eps)^2\frac{\mu}{1+\mu},\qquad
 \frac{\Phi_\B(t_k)}{t_k}\ge(1-\eps)^3\frac{b}{1+\tau b}\,k .
\]
Here $ka_k\le\tau c a_{k-1}$ and $v/(1+\tau v)$ increases. The list may depend on $k$, but the test heights depend only on $k,\eps,\tau,c$. Since $a_k\sim e^{-\tau c}(\tau c)^k/k!$ at fixed $\tau,c$, Stirling gives $\ell(t_{k+1})\sim k$. Interpolate by thinning and then let $\eps,\tau\downarrow0$.
\end{proof}

Already two translates exclude coefficient one in every dimension. Indeed $c_G$ is continuous, equals $|G|$ at zero and vanishes sufficiently far away. Choose $z$ with $c_G(z)=c|G|$. Then $G$ and $G+z$ have union of measure $(2-c)|G|$. Apply Lemma~\ref{multicopy} and let $c\downarrow0$. For products of one-dimensional sets the coordinatewise construction gives $2^d$ by using all combinations. The next argument gives the same bound without any product assumption.

\subsection{A uniform common intersection for arbitrary shapes}

\begin{lemma}[Expected union of translates]\label{expected18}
Given $d$ and $\zeta>0$, for all sufficiently large $n=n(d,\zeta)$ the following holds. If measurable $A,B\subset\R^d$ satisfy $0<|B|\le|A|<\infty$ and $u_1,\ldots,u_n$ are independent and uniform on $A$, then
\[
                 \E\big|\textstyle\bigcup_{i=1}^n(B+u_i)\big|
                  \ge(2^d-\zeta)|B|.
\]
\end{lemma}
\begin{proof}
We derive the ball comparison of Balister, Bollob\'as, Leader and Tiba \cite[Theorem 1.1]{bblt}. For clarity, set $f=\ind_A*\ind_B/|A|$ and $P_n(s)=1-(1-s)^n$. The expectation equals $\int P_n(f)$. Let $f_0$ be the corresponding convolution for centered balls of the same volumes. For $v>0$ let $D_v=\{f>v\}$ and write $D_v^*$ for its centered rearrangement. The classical Riesz--Sobolev inequality \cite[(1)]{rieszsob} states that for finite-measure measurable sets $A,B,C$ in $\R^d$,
\[
     \int_C \ind_A*\ind_B\le\int_{C^*}\ind_{A^*}*\ind_{B^*},
\]
where the starred sets are centered balls of the respective measures. Here $C=D_v$ is measurable with $|D_v|\le |B|/v$ by Tonelli, since $f\ge0$ and $\int f=|B|$. Thus
\[
 \int(f-v)_+=\int_{D_v}(f-v)\le\int_{D_v^*}(f_0-v)\le\int(f_0-v)_+ .
\]
Also $\int f=\int f_0=|B|$. The direction for the concave function $P_n$ follows from
\[
  \int P_n(f)=n\int f+\int_0^1 P_n''(v)\int(f-v)_+\,dx\,dv
              \ge\int P_n(f_0).
\]

It suffices to treat $0<\zeta<1$. Write $L=2^d$, $h=\zeta/(dL)$, $\gamma=(h/2)^d/(2L)$ and take $n\ge\gamma^{-1}\log(2L/\zeta)$. For $r=|B|/|A|\le1/(2L)$ use $f\le r$ and the decrease of $P_n(s)/s$ to get $\int P_n(f)\ge 2L(1-e^{-n/(2L)})|B|$. Otherwise scale the comparison balls so that the $B$-ball has radius one. The $A$-ball has radius at least one and volume at most $2L$ times that of the unit ball. For $|x|<2-h$ the overlap in the convolution contains the ball of radius $h/2$ about $x/2$. Hence $f_0(x)\ge\gamma$ there, and the expectation divided by $|B|$ is at least
\[
 (2-h)^d(1-e^{-n\gamma})\ge(L-\zeta/2)(1-\zeta/(2L))\ge L-\zeta .
\]
\end{proof}

\begin{lemma}[Common intersection and large union]\label{common18}
For every $d$ and $0<\xi<1$ there are $n\in\N$ and $c>0$ depending only on $d,\xi$ such that every bounded nonempty open $G\subset\R^d$ admits translations $u_i$ with
\begin{equation*}\tag{C.b}\label{gain18}
 \big|\textstyle\bigcap_{i=1}^n(G+u_i)\big|\ge c|G|,\qquad
 \big|\textstyle\bigcup_{i=1}^n(G+u_i)\big|\ge(2^d-\xi)|G| .
\end{equation*}
\end{lemma}
\begin{proof}
Write $L=2^d$ and fix $n\ge2L$ large enough in Lemma~\ref{expected18} with $\zeta=\xi/4$. Normalize $|G|=1$ inside this geometric proof. Scaling the resulting translations back establishes the original statement. Set
\[
 h(v)=|G\cap(G+v)|,\quad S_a=\{v:h(v)>a\},\quad
 \beta=1/(2n),\quad V=|S_\beta|>0 .
\]
The following estimates must be uniform even for arbitrarily small $V$. Let
\[
 N_a(x)=G\cap(x+S_a),\qquad f_a(x)=|N_a(x)|,\qquad
 m_a=V^{-1}\int_G f_a,\qquad 0<a\le\beta.
\]

\smallskip\noindent\emph{A finite choice of thresholds.}
Choose
\[
 0<\rho<\min\left\{\frac{\beta}{4},
       \frac{\xi}{4\{L+n^2(1+16/\beta)\}}\right\},\qquad
 \Delta=\frac{\rho^2}{2n},\qquad m=1+\lceil(n+1)/\Delta\rceil .
\]
Starting at $a_1=\rho/2$, take
\[
 C_j=1+\left\lceil n(n-1)a_j^{-n}\right\rceil,\qquad
 a_{j+1}=\min\left\{a_j/2,\rho^2/(4C_j^2)\right\}
 \quad(1\le j<m),
\]
with $C_m$ defined by the same formula. Put $C=C_m$. The positive fraction we will use is
\[
 c=\min\left\{a_m^n/4,\ \rho^2/(4C^{n+2}),\
           \frac{\xi\rho}{4n}\left(\frac{\beta}{2C}\right)^n\right\}.
\]
Suppose to the contrary that \eqref{gain18} fails for these choices.

\smallskip\noindent\emph{The sizes of the neighborhoods.}
For each $a=a_j$ we have
\begin{equation*}\tag{C.c}\label{sizes18}
 |S_a|\le C_j V,\qquad
 |\{x\in G:f_a(x)>nV\}|\le c C_j^n,\qquad m_a\le n+1 .
\end{equation*}
Call shifts separated if their pairwise differences are outside $S_\beta$. Any $n$ separated shifts give union volume at least $n-\binom n2\beta>L$. If $S_a$ contains $C_j$ separated shifts, sample $n$ times from them independently with replacement. By Jensen's inequality on $G$, the expected common intersection inside $G$ is at least $a^n$. The contribution of repetitions is at most $\binom n2/C_j<a^n/2$, and that of distinct samples is at most $c\le a^n/4$ by the assumed failure. This contradiction gives the first bound by covering $S_a$ with translates of $S_\beta$ about a maximal separated family.

For $f_a(x)>nV$, choose successively $n$ separated shifts from $(x-G)\cap S_a$. Its measure is $f_a(x)$ by symmetry. At each step at most $(n-1)V$ is forbidden, so the measure of ordered choices is at least $V^n$. Each such tuple has common intersection of measure less than $c$. Fubini bounds the exceptional measure by $c|S_a|^n/V^n$. Since $f_a\le C_jV$ everywhere, $m_a\le n+c C_j^{n+1}\le n+1$.

\smallskip\noindent\emph{An almost transitive relation.}
The sequence $m_{a_j}$ is nondecreasing, so some consecutive $a=a_j$, $a'=a_{j+1}$ have $m_{a'}-m_a\le\Delta$. Write $S=S_a$ and join $x,y\in G$ when $x-y\in S$. The measure of ordered triples with two edges from $x$ and a missing edge between $y,z$ is
\[
 T=\int_G\int_{N_a(x)}\int_{N_a(x)}
                   \ind_{\{y-z\notin S\}}\,dz\,dy\,dx
 \le a'|S|^2+\int_G f_a(y)(f_{a'}(y)-f_a(y))\,dy .
\]
For the first term fix $y-x,z-x\in S$. If $h(y-z)\le a'$, the possible $x$ have measure at most $a'$. Otherwise the missing pair lies in the difference of the two neighborhoods of $y$, with at most $f_a(y)$ choices in measure for the center. Outside the exceptional set in \eqref{sizes18} use $f_a\le nV$. On that set both functions are at most $CV$. Hence
\[
 \frac{T}{V^2}\le a'C_j^2+n(m_{a'}-m_a)+cC^{n+2}
              \le \rho^2/4+\rho^2/2+\rho^2/4=\rho^2.
\]

\smallskip\noindent\emph{A partition cutting few edges.}
Choose a set $P\subset G$ of measure $\rho$ where $f_a$ takes its largest values, splitting a level set if necessary. For a threshold $s$ we have $f_a\ge sV$ on $P$ and $f_a\le sV$ on $G'=G\setminus P$, up to null sets. In fact $f_\beta\le V$, $f_\beta\le f_a$, and $\int_G f_\beta=\int_{S_\beta}h\ge\beta V$. Splitting this integral over $P$ and $G^\prime$ gives $\beta\le\rho+(1-\rho)s$, hence $s\ge\beta/2$.

Partition $G'$ into countably many pieces $B_i$ of measure at most $sV$ so that
\begin{equation*}\tag{C.d}\label{cut18}
 \sum_{i\ne j}\int_{B_i}\int_{B_j}\ind_S(y-z)\,dz\,dy\le 8\rho V.
\end{equation*}
To do so put $N(y)=G'\cap(y+S)$. Separate the points with $|N(y)|<\rho V$ into measurable pieces of measure at most $sV$. Ordered edges incident to them cost at most $2\rho V$. Draw independent uniform points from all of $G'$, including the low-degree set. Assign each remaining $y$ to the first sampled point in $N(y)$. For each such $y$ the probability of remaining unassigned after $l$ draws is at most $(1-\rho V/|G^\prime|)^l$. Thus almost surely the unassigned set is null by Fubini, and every sampled point satisfies $f_a\le sV$ by countable subadditivity. Each class lies in the neighborhood of its sampled point by symmetry of $S$, so its measure is at most $sV$. For two remaining points the first sample belonging to the union of their neighborhoods is uniformly distributed in that union. Hence the probability of separation is
\[
 \frac{|N(y)\triangle N(z)|}{|N(y)\cup N(z)|}
 \le\frac{|N(y)\triangle N(z)|}{\rho V}.
\]
The integral of the numerator over ordered edges in $G'$ is at most $2T$, by counting the third point in each of the two set differences. Thus the expected total cut is at most $2\rho V+2T/(\rho V)\le4\rho V$, proving \eqref{cut18} for some realization. One can assign the null remainder to the first piece without affecting any estimate. Measurable pieces can be taken Borel up to null sets since translating a null modification changes no translated volume.

\smallskip\noindent\emph{Sampling the shifts.}
Choose $x$ uniformly in $P$ and then $u_1,\ldots,u_n$ independently and uniformly in $A=(x-G)\cap S$, of measure $f_a(x)\ge sV$. For each such $x$, we have $|A|\ge|B_i|$ for every piece. Lemma~\ref{expected18} bounds from below the expected union of the $n$ translates of each $B_i$. To sum these inequalities put $g_i=\ind_{B_i}*\ind_A/|A|$. For different pieces, translates by the same shift are disjoint. For two distinct shift indices the expected pairwise intersection is $\int g_i g_j$. We have
\[
 \sum_{i\ne j}\int g_i g_j
 =\frac1{|A|^2}\sum_{i\ne j}\int_{B_i}\int_{B_j}c_A(y-z)\,dz\,dy
 \le a+\frac{8\rho V}{|A|}.
\]
Indeed off $S$ use $c_{G'}\le h\le a$ and $\int c_A=|A|^2$. On $S$ apply \eqref{cut18} and $c_A\le|A|$. The first two terms of inclusion-exclusion, or finite truncation followed by a limit, give
\[
 \E\big|\textstyle\bigcup_{k=1}^n(G+u_k)\big|
 \ge (L-\xi/4)(1-\rho)-n^2(a+16\rho/\beta)>L-\xi/2
\]
by the choice of $\rho$ and $a<\rho$.

Finally the probability that the common intersection has volume below $c$ is bounded by
\[
 \frac{c|S|^n}{\rho(sV)^n}\le \frac c\rho(2C/\beta)^n
       \le \xi/(4n).
\]
Indeed for each such tuple in $S^n$ the eligible conditioning points $x\in P$ lie in that intersection. The joint density of $x$ and the tuple is bounded by $1/(\rho(sV)^n)$ on its support. Integrate over $x$ and then over the tuples. The union always has volume at most $n$. On the complementary event it has volume less than $L-\xi$ by assumption. Thus its expectation is at most $L-3\xi/4$, a contradiction.
\end{proof}

Combining Lemmas~\ref{multicopy} and~\ref{common18} and sending $\xi\downarrow0$ proves \eqref{optimalbound}. A negative basis cannot have weak type $(1,1)$, since finite native integral implies $L^1$ integrability and a weak bound would give differentiation by continuous approximation.

\section{Labels, forests and finite grid comparisons}\label{sharptranslation}

We construct a family of finite sets of labels. A cell of a main array either carries a single ordinary label or carries a whole path of labels from one of several columns. The fraction of labels participating in a column decreases geometrically with depth. This allows us to discard labels below an already crowded part of a path at low cost. We will use the construction with the sizes specified in Appendix~\ref{optimaltrans}.

\subsection{Partitions and simultaneous selection}

For a sufficiently large integer $D$ set $J=2^D$. There are $J$ columns. Write
\[
 X_j=J^{32(J+j)},\qquad
 W_j=2^{\lfloor\log_2(X_j/\log X_j)\rfloor}\quad(1\le j\le J),
 \qquad M=W_J .
\]
At level $1\le i\le D$ use $M_i=4^iM$ labels $(i,r)$, $1\le r\le M_i$, each of weight $b_i=1/(D M_i)$. Thus their total weight over all levels is one. Put $B=D M_D$. We will use
\[
 W_{j-1}\le4J^{-32}W_j\ (j\ge2),\qquad
 \log(e+B^2)\le6\log X_1,\qquad
 DJ\log(M_D+1)=o(W_1).
\]
These follow from $X_J<X_1^2$ and $4^D=J^2$.

Only these three bounds, the integrality of the block sizes and the powers of two are used in the selection argument. Hence we may also use the smaller sizes of Appendix~\ref{optimaltrans} throughout that argument.

In column $j$ take as participants at level $i$ the indices
\[
 P_{ij}=\{1\le r\le M_i:r\equiv j\pmod {2^i}\}.
\]
Each label participates in exactly $J/2^i$ columns. Partition $P_{ij}$ into $n_{ij}=2^i M/W_j$ numbered blocks of $W_j$ labels each. This is integral since the $W_j$ are powers of two. In each column form a binary forest by giving block $v$ the children $2v-1,2v$ at the next level. A uniformly chosen leaf visits a uniformly distributed block at every level.

\begin{lemma}[Sparse selections]\label{partition17}
The partitions can be chosen so that for each $i$ and every set $A$ of $s\le M_i/J^8$ indices at that level,
\[
 \sum_{j=1}^J\ \sum_{\substack{V\text{ a block of }P_{ij}\\
                 |V\cap A|\ge W_j/D}} |V\cap A|\le 8s .
\]
Here vertical bars on finite sets denote cardinality.
\end{lemma}
\begin{proof}
For each pair $(i,j)$ independently permute its participants into the numbered slots uniformly. Fix $i$, put $m=M_i$ and take $s>0$. Call a block in the inner sum heavy. There are at most $\lfloor Ds/W_j\rfloor$ such blocks in column $j$. By listing their numbers with dummy entries, the total number of choices of candidate blocks is at most
\[
 \prod_j(m+1)^{\lfloor Ds/W_j\rfloor}
 \le\exp\big(DsJ\log(m+1)/W_1\big)\le e^s .
\]
If there are at least $8s$ incidences, specify $8s$ distinct pairs $(j,r)$ with $r\in A$, in at most $(eJ/8)^{8s}$ ways. For prescribed blocks and pairs, the probability of all these incidences is at most $(DJs/m)^{8s}$. Indeed in column $j$ at most $Ds$ of the $m/2^i$ slots are specified. For $k$ prescribed participants and $v$ specified slots, the probability is $\binom vk/\binom{m/2^i}k\le(v/(m/2^i))^k$, interpreted as zero for $v<k$. We count fixed candidate blocks before testing the incidences, without conditioning on their being heavy. A nonparticipant gives probability zero. Multiply over columns and include the at most $(em/s)^s$ choices of $A$. The failure probability for this $i,s$ is at most
\[
 \big[e^2(eDJ^2/8)^8(s/m)^7\big]^s\le (C J^{-32})^s .
\]
Here $D\le J$ and $(s/m)^7\le J^{-56}$. Summing gives at most $DCJ^{-32}/(1-CJ^{-32})<1$ for large $D$. Fix successful partitions.
\end{proof}

\begin{lemma}[Selection along paths]\label{prune17}
Let $A_i$ be arbitrary sets of indices at the respective levels, of total weight $w=\sum_i b_i|A_i|$. For any one designated column we can keep weight at least $31w/32$ so that every path in the column carries at most $34W_j$ kept labels. If $|A_i|\le M_i/J^8$ for every $i$, a single selection of weight at least $3w/4$ has this property in every column.
\end{lemma}
\begin{proof}
In a tested column $j$ let $q_i=|A_i\cap V_i|/W_j$ on a path visiting blocks $V_i$. Delete the selected labels of a block if $\sum_{h<i}q_h\ge33$. The decision depends only on its strict ancestors. Use the original $A_i$ for all decisions, taking the union of deletions over tested columns. Up to and including the first crossing the sum is at most $34$. This proves the path bound, also if no crossing occurs.

Write $\E_j$ for expectation over a uniform leaf. Then
\[
 (D2^i)^{-1}\E_j q_i=b_i|A_i\cap P_{ij}|
\]
since $\E_j q_i=|A_i\cap P_{ij}|/(n_{ij}W_j)$. The identity also holds on restricting the sum to any subcollection of blocks, with the expectation of $q_i$ times its indicator on the left. The strict ancestors with $q_h<1/D$ contribute less than one in total. On deletion those with $q_h\ge1/D$ therefore contribute at least $32$. The weight deleted by this column is at most
\[
 \frac1D\E_j\sum_i 2^{-i}q_i\ind_{\{\sum_{h<i}q_h\ge33\}}
 \le\frac1{32D}\E_j\sum_h2^{-h}q_h\ind_{\{q_h\ge1/D\}},
\]
using $q_i\le1$ and $\sum_{i>h}2^{-i}\le2^{-h}$. The last expression is one thirty-second of the weight of the selected incidences in heavy blocks. This costs at most $w/32$ for one column and at most $8w/32$ over all columns under the size hypothesis, by Lemma~\ref{partition17}.
\end{proof}

\subsection{Realizing all labels on one grid}

A random symbol is chosen by the following rule.
\begin{itemize}
\item With probability $1-\sum_j e^{-X_j}$ take an ordinary symbol. Choose a level uniformly and then an index uniformly at that level. Output just this label.
\item With probability $e^{-X_j}$ take a symbol of type $j$. Choose a uniform leaf of column $j$ and output all the labels of the blocks on its path.
\end{itemize}
The full symbol records the single label or the pair consisting of column and leaf. A participating label at level $i$ is present conditionally on type $j$ with probability $1/n_{ij}=2^iW_j/M_i$.

Use a grid of $m$ open intervals of length $\delta=1/m$ in $(0,1)$, indexed from zero. Assign independent symbols with this law. Let $G_{ir}$ be the union of cells carrying $(i,r)$ and $E_j$ the union of cells of type $j$. We choose $m$ and the symbols so that each full symbol has frequency between half and twice its probability. In particular,
\[
 |E_j|\asymp e^{-X_j},\qquad |G_{ir}|\asymp b_i,\qquad
 |G_{ir}\cap E_j|\asymp e^{-X_j}\frac{2^i W_j}{M_i}
 \quad(r\in P_{ij}),
\]
with zero intersection for nonparticipants. Indeed $DJ\sum_j W_j e^{-X_j}=o(1)$. The $E_j$ are disjoint, and the $G_{ir}$ together cover every open cell.

We also require a comparison uniform over shifts. For this purpose alone place independent symbols $\xi_v$ of the same law at all sites $-m\le v<2m$, including the original sites. For each list of $k\le 2B$ distinct integers $a_1,\ldots,a_k\in[0,m]$ and every nonnegative function $H$ of $k$ symbols, require
\begin{equation*}\tag{D.a}\label{site17}
 \int_0^2 H\big(\xi_{\lfloor mx\rfloor-a_1},\ldots,
                  \xi_{\lfloor mx\rfloor-a_k}\big)\,dx
 \le4\,\E H(\xi'_1,\ldots,\xi'_k)
\end{equation*}

for independent symbols $\xi'_l$. It suffices to check indicators of individual tuples. Their integrals have mean twice the product probability. Changing one symbol changes an integral by at most $2B/m$. The smallest positive product probability for this fixed $D$ is independent of $m$. The finite averaging bound proved under \emph{Local product comparisons} in Appendix~\ref{bands}, applied at the $3m$ sites, therefore gives failure probability $O_D(e^{-c_D m})$ per test. There are $O_D((m+1)^{2B})$ tests. The frequency requirements on the original cells hold with probability tending to one as well. This proves simultaneous existence for large $m$. The extra symbols may only increase the membership counts used below when compared with zero extension of the actual regions. Only nondecreasing functions of those counts will be used for this domination. The comparison \eqref{site17} itself concerns the padded symbols. All labels at a common shift read the \emph{same} symbol.

\subsection{The local estimate for arbitrary translations}

\begin{lemma}\label{block17}
Let $U$ be the union of any finite list of $u+G_{ir}$, $0\le u<1$, active at $1/t$ for $0\le f\le1$, $t>1$. Then uniformly in the stage,
\[
                         |U|\lesssim t\ell(t)\int_U f .
\]
\end{lemma}
\begin{proof}
Assume the list nonempty. First replace $f$ by $f\ind_U$ and put $I=\int f$. For each copy use one of the two lattice shifts $\lfloor mu\rfloor/m,(\lfloor mu\rfloor+1)/m$ which gives average greater than $1/(2t)$ on this restricted input. Such a shift exists since both lattice copies have the original measure and together cover the original copy up to endpoints. Keep each resulting pair of shift and label just once. If $W_0$ is the sum of the label weights of these pairs, then $|U|\lesssim\min(1,W_0)$. Indeed $U\subset(0,2)$ and each original copy is within $\delta$ of its chosen lattice copy. Enlarging a union of these grid cells by $\delta$ costs at most a factor three.

If $W_0>1$, stop the list at the first prefix of weight at least one. Otherwise keep the list. Its weight $W$ satisfies $\min(1,W_0)\le W\le2$, so $|U|\lesssim W$. The prefix need not cover $U$. The integral $I$ still refers to the full original union, so all comparisons of averages survive passage to this prefix. There are at most $2B$ pairs because $b_i\ge1/B$.

Write $p=\max(2,\lceil\log t\rceil)$ and $F_p=p/\log(e+p)\asymp\ell(t)$. If $p>B^2$, one active original copy gives $I\gtrsim1/(Bt)$ and $B\lesssim F_p$. Assume henceforth $p\le B^2$. On each rounded copy ignore the cells of types with $X_j>2p$. Their total length relative to $b_i$ is at most
\[
 2DJ\sum_{X_j>2p}W_j e^{-X_j}
 \le e^{-p}\,2DJ\sum_j W_j e^{-X_j/2}=o(e^{-p})
\]
uniformly in $p$ as $D\to\infty$. Since $e^{-p}\le1/t$, the remaining integral on each copy is at least $c b_i/t$.

At integer shift $a$ denote the selected indices by $A_i^a$, their total weight by $w_a=\sum_i b_i|A_i^a|$. Thus $\sum_a w_a=W$. Call a shift sparse if $|A_i^a|\le M_i/J^8$ at every level. There are at most $2DJ^8$ other shifts since each has weight greater than $1/(DJ^8)$. Apply Lemma~\ref{prune17} separately at each shift, testing all columns at sparse shifts and only the last column $j_*$ with $X_{j_*}\le2p$ at the other shifts. If there is no such column keep everything and count only ordinary symbols, with $Z_0=0$ below. At least $3W/4$ survives, and we keep $w_a$ and $W$ at their values before deletion.

Let $Z+Z_0$ count these remaining copies at a point, excluding the ignored cells. Put in $Z_0$ only the contributions of types $j<j_*$ at nonsparse shifts. Each such shift uses at most one type at a point, with at most $D W_j$ labels. Consequently
\[
 \|Z_0\|_\infty\le2D^2 J^8 W_{j_*-1}\lesssim F_p ,
\]
since $W_{j_*}\lesssim F_p$ and successive sizes are separated by a factor at least $J^{32}/4$. Take $Z_0=0$ if fewer than two columns remain.

For $Z$ use the independent model of \eqref{site17}. Let $Z_a$ count at shift $a$ according to the same rules in that model. For $\theta=\log(e+p)/1000$ we have $34\theta W_j\le X_j/2$ by the bound on $\log(e+B^2)$. An ordinary symbol contributes at most one with mean contribution at most $w_a$. Every type counted in $Z_a$ contributes at most $34W_j$ by the path bound. Thus at each nonempty shift
\[
 \E(e^{\theta Z_a}-1)
 \le e^\theta w_a+\sum_j e^{-X_j/2}\le C p w_a,
\]
since $J e^{-X_1/2}=o(1/B)$ and $w_a\ge1/B$. Independence across shifts gives
\[
 \E\big(e^{\theta\sum_a Z_a}-1\big)\le C p W e^{CpW}\le W e^{C'p}.
\]
The number of distinct offsets is at most $2B$. Apply \eqref{site17} to the nonnegative $p$th power after comparison with the padded array. The exponential series gives $\int_0^2 Z^p\le4p!\,\theta^{-p}W e^{C^\prime p}$, hence
$\|Z\|_{L^p(0,2)}\le C F_p W^{1/p}$. We have kept the factor $W$ by subtracting the constant term before estimating the exponential.

Finally sum the retained lower bounds and apply H\"older to get
\[
 c' W/t\le\int f(Z+Z_0)
       \le C F_p\big(W^{1/p} I^{1-1/p}+I\big).
\]
If $I\ge W$ the result follows directly. Otherwise the first term dominates the second. Since $(tF_p)^{1/(p-1)}$ is bounded, $|U|\lesssim W\lesssim t F_p I$, as required.
\end{proof}

\subsection{Transverse directions}

At main stage $D$ use all translates of the prototypes
$G_{ir}\times(0,1)^{d-1}$ at a common prescribed size. In normalized coordinates, a finite list active at $1/t$ for $\ind_E$, with union $U$, satisfies
\begin{equation*}\tag{D.b}\label{stage17}
                 |U|\le C_d t\ell(t)|E\cap U| .
\end{equation*}
Indeed group translation vectors in unit lattice cubes and restrict the input first to $E\cap U$. In a block all transverse coordinates lie in a common cube of side two. Integrate over it and divide by $2^{d-1}$, obtaining an input between zero and one on the line. Each projected translate is active at $1/(2^{d-1}t)$, and the output volume in the block is at most $2^{d-1}$ times the projected length. Apply Lemma~\ref{block17}, use $\ell(2^{d-1}t)\lesssim_d\ell(t)$ and sum using bounded overlap of the enclosing cubes of side two. This proves \eqref{stage17} and scaling preserves it.

\section{The main parameters and the rare cells}\label{optimaltrans}

In Appendix~\ref{sharptranslation} we allowed some flexibility in the block sizes. For every main stage in the remainder of the construction take
\[
        W_j=2^{\lfloor\log_2(X_j/(\sqrt D\log X_j))\rfloor}
\]
and require \eqref{site17} through $B^2$ distinct offsets. All sizes $M,M_i,B$ and the partitions are formed using these new $W_j$. The three spacing bounds still hold. The counting argument of Lemma~\ref{partition17} needs only $DJ\log(M_D+1)=o(W_1)$, and Lemma~\ref{prune17} is unchanged. For the strengthened tests replace the bound $2B/m$ on a change by $B^2/m$ and the polynomial degree $2B$ by $B^2$. At fixed $D$ the same finite averaging proof applies. All uses of $W_j,M,M_i,B$ for the original arrays below refer to this choice. The rounding and moment argument of Lemma~\ref{block17} continues to apply because $W_j$ still obeys its upper bound and the three spacing estimates hold.

\begin{lemma}[Cost of the rare cells]\label{rarecost}
Put $G_{ir}^{\mathrm{rare}}=G_{ir}\cap\bigcup_j E_j$ for the rare part of a label in the modified stage. For a nonempty finite list of real shifts $0\le u<1$ of the full shapes on the line, with union $U$, suppose $0\le f\le1$ and
\[
              \int_{u+G_{ir}^{\mathrm{rare}}} f>|G_{ir}|/s,\qquad s>1
\]
for every member. Then, uniformly over large $D$ and all $s$,
\[
                 |U|\lesssim D^{-1/2}s\ell(s)\int_U f .
\]
\end{lemma}
\begin{proof}
Use the restriction, lattice rounding, deduplication and prefix selection of Lemma~\ref{block17}. Round using the integral on the rare cells, covered by the two adjacent translates of those same cells. The full copies still give $|U|\lesssim W$, where $W\le2$ is the prefix weight. Put $p=\max(2,\lceil\log s\rceil)$ and $F_p=p/\log(e+p)$. If $p>B^2$, then $B\lesssim F_p/\sqrt D$ since $\sqrt D\log(e+B^2)/B\to0$, so one original copy suffices.

For $p\le B^2$ the same tail estimate permits deletion of $X_j>2p$. If no type remains, activity is impossible. Otherwise $p\ge X_1/2$, so $F_p/\sqrt D\ge1$ for large $D$. Keep at least $3W/4$ by the same selection. The last remaining column satisfies $W_{j_*}\lesssim F_p/\sqrt D$. The earlier types at nonsparse shifts now contribute at most
\[
           2D^2J^8 W_{j_*-1}\lesssim F_p/\sqrt D ,
\]
with zero if $j_*=1$. At every other counted type the path bound is $34W_j$. Use $\theta=\sqrt D\log(e+p)/1000$. Then $34\theta W_j\le X_j/2$ since $\log(e+B^2)\le6\log X_1$. The ordinary contribution is absent. At every nonempty shift,
\[
   \E(e^{\theta Z_a}-1)\le\sum_j e^{-X_j/2}\le 1/B\le w_a.
\]
Therefore $\E(e^{\theta\sum Z_a}-1)\le We^W$ and \eqref{site17} gives $\|Z\|_p\lesssim (F_p/\sqrt D) W^{1/p}$. Set $I=\int_U f$. The retained translates each contribute at least a constant times $b_i/s$ on their remaining rare cells. Summing and applying H\"older gives
\[
 W/s\lesssim (F_p/\sqrt D)\big(W^{1/p}I^{1-1/p}+I\big).
\]
For $I\ge W$ use $F_p/\sqrt D\ge1$. Otherwise the first term dominates, and $(sF_p/\sqrt D)^{1/(p-1)}$ is bounded above. This proves the bound for the whole output union.
\end{proof}

\section{Subset tests, finite lists and energy transfer}\label{coincidence}

We give the elementary arguments used to pass from estimates on finite grid lists to statements about the resulting bases. Throughout, use
\[
     \ell(t)=\frac{1+\log^+t}{\log(e+\log^+t)}\quad(t>0),\qquad
     \ell(0)=1,\qquad w(t)=t\ell(t).
\]
In particular $w(\alpha t)\le\alpha w(t)$ for $0\le\alpha\le1$ and
$w(bt)\lesssim_b w(t)$ for fixed $b>0$.

\subsection{Recovering a strict test and bounding discarded copies}

Suppose $R$ is a finite union of open boxes, $a>1$, $t>1$ and $z=|E\cap R|/|R|>1/(at)$. Choose
\[
               1/a<c<\min(1,tz).
\]
Nonatomicity gives a measurable subset of $R$ of volume $c|R|$ meeting $E$ in volume $\min(c,z)|R|>c|R|/t$. Approximate it in measure by $R\cap O$ with $O$ a finite union of bounded rational open boxes. The strict volume lower bound $|R|/a$ and the strict average lower bound $1/t$ persist. If $x\in R$ is the observation point, choose also a pair in the compact closure of $R$ realizing the diameter. Adjoin to $O$ rational boxes about these three points, keeping their total volume below the tolerance allowed by both inequalities. The resulting intersection with $R$ contains $x$ and has both endpoints in its closure. This gives exactly the original diameter.

If $U$ is a finite union of open boxes, each with shortest side at least $\delta>0$, its enlargement by $q\delta$ in maximum norm has volume at most $(1+2q)^d|U|$. On each line parallel to a coordinate axis, every nonempty component of the section has length at least $\delta$. Enlarging in that coordinate therefore costs at most $1+2q$ by integration. The boxes retain their side bounds in the other coordinates, so iteration proves the assertion. In particular, a list of sets of coordinate spans less than $q\delta$ each meeting $U$ can be added to $U$ at this cost.

\subsection{A modular estimate from a single family of moments}
Put $F_p=p/\log(e+p)$. Suppose $Z\ge0$ satisfies $\int Z^p\le W(CF_p)^p$ for all integers $p\ge2$. For every $\epsilon>0$ and $h\ge0$,
\begin{equation*}\tag{M}\label{bandmod}
                  \int hZ\le\epsilon W+C_{C,\epsilon}\int w(h).
\end{equation*}
To see this, split space into $h<1$ and $e^{n-1}\le h<e^n$ for integers $n\ge1$, indexing the first set by $n=0$. Put $p_n=2n+2$ and $T_n=T F_{p_n}$. The sum of the contributions to $\int hZ$ from $Z>T_n$ on the respective sets is at most
\[
   \sum_{n\ge0}e^n T_n^{1-p_n}\int Z^{p_n}
    \le W\sum_{n\ge0} e^n T_n(C/T)^{p_n}\le\epsilon W
\]
for sufficiently large $T=T(C,\epsilon)$, by geometric summation. On the remainder $Z\le T_n\lesssim T\ell(h)$. The same $Z$ must work at every order.

\subsection{Energy transfer between three bases}

The following observation uses the unrestricted cost in \eqref{energy} even for lists subject to a diameter cutoff.

\begin{lemma}[Transfer of energy]\label{many19}
Suppose three translation-invariant bases $\B_0\subset\B_+\subset\B_-$ have a common unrestricted halo $\Phi\asymp w$. Assume
\[
 |\{M_{\B_0}h>1\}|\le C\int w(|h|),\qquad
 |\{M_{\B_+,(0,\rho)}h>1\}|\le C_\rho\int w(|h|)
\]
for every finite $\rho>0$. Suppose every finite list from $\B_-$ admits a common positive rescaling into $\B_+$. Assume further that for arbitrarily large $D$ there are lists in $\B_-$ whose maximum diameter tends to zero and nonnegative simple inputs on their unions $U$ with normalized $\Phi$-cost at most $C$ and minimum average at least $c\sqrt D$, where $c>0$ is fixed. Then, for every finite $\rho>0$,
\[
 \begin{gathered}
  \en_{\B_0}(a)\longrightarrow0,\qquad
  \en_{\B_+}(a,\rho)\longrightarrow0\quad(a\downarrow0),\\
  \en_{\B_+}(a)=\en_{\B_-}(a,\rho)=\en_{\B_-}(a)=\infty
                      \qquad (a>0).
 \end{gathered}
\]
In particular, $L_{\B_0}=L_{\B_+}=0$, $L_{\B_-}=\infty$, and $\B_+$ cannot be recurrent.
\end{lemma}
\begin{proof}
Fix $a,\rho>0$. The witnessing lists lie below the cutoff for sufficiently large $D$. By \eqref{identity},
\[
           \en_{\B_-}(a,\rho)\ge c\sqrt D-C/a .
\]
Letting $D\to\infty$ gives $\en_{\B_-}(a,\rho)=\infty$ and thus $L_{\B_-}=\infty$. A common rescaling preserves all normalized incidence atom measures and the ratios $|U|/|R_i|$. Since the cost uses the same $\Phi$, it preserves $e_\F(a)$ in \eqref{energy} exactly. Every finite list in $\B_-$ has such an image in $\B_+$. Thus $\en_{\B_+}(a)=\infty$ for all $a>0$.

For $\B_0$ or $\B_+$ take a list below the cutoff $\rho$, with union $U$, and a nonnegative simple function $h$ supported on $U$. Write $m=\min_i\av_{R_i}h$. If $m\ge\theta>0$, the modular estimate above gives
\[
       |U|\le C_\rho\int_U w(2h/m)
                 \le \frac{C_{\rho,\theta}}{m}\int_U\Phi(h).
\]
Indeed the maximal function of $2h/m$ exceeds one throughout $U$, and $\ell(2z/m)\lesssim_\theta\ell(z)$. For $a\le1/C_{\rho,\theta}$ the payoff in \eqref{identity} is then nonpositive. If $m<\theta$ it is below $\theta$. Lemma~\ref{finite} gives $\en(a,\rho)\le\theta$. For $\B_0$ this is uniform even without a cutoff. This proves the remaining limits, and in particular $L_{\B_+}=0$. Recurrence would preserve unrestricted energy below every cutoff, so $\B_+$ is not recurrent.
\end{proof}

\subsection{Counting by pointwise extrema}

Analytical equivalence means equality of the upper and lower extrema of signed averages for every locally integrable real input, point and strict upper diameter cutoff. Assume translation invariance. For each open rational box $I$, integer $N>0$ and rational $r>0$, choose a countable $L^1$-dense set of indicators among members containing $I$, contained in $(-N,N)^d$ and of diameter below $r$. Such a set exists since $L^1$ on the enclosing cube is separable, as is every subspace. Ignore empty collections. Keep their translation orbits. Given $x\in R$ below a strict cutoff, choose $I\ni x$ inside $R$, an enclosing cube and an intermediate rational cutoff. Approximation within this triple preserves eligibility and yields convergence of averages by absolute continuity. Hence countably many generators suffice, giving at most $\cc^{\aleph_0}=\cc$ classes, where $\cc=2^{\aleph_0}$.

Suppose the family consists of finite unions of open boxes and contains all ordinary cubes. Replace each member by the interior of its closure. This adds only a null set and preserves diameter. The result is again a finite box union by subdivision at all coordinate endpoints, taking both adjacent intervals and their common endpoint at an internal grid coordinate when necessary. For $x\in\operatorname{int}\overline R$ choose $x_n\in R$ tending to $x$. The translates $x-x_n+R$ contain $x$ and their indicators tend in $L^1$ to $\ind_R$ by translation continuity. Since the sets are uniformly bounded and differ from the completed set in measure tending to zero, their averages converge for every locally integrable input. In the other direction each original average is already a completed average at each original observation point. Thus all signed extrema are preserved, even under arbitrary diameter restrictions. Choose any $Y\subset(0,1)^d$. For every $u>0$ adjoin all translates of $u((0,1)^d\setminus\{y\})$ for $y\in Y$. Each punctured cube is a finite union of open boxes, is absent from the completed family and has the same integral and diameter as the corresponding cube. At a fixed size the punctured orbits are distinct by their bounding cubes and relative punctures. Completion commutes with scaling, and the punctures accompany the cubes at every scale. Hence recurrence is preserved when present. Each punctured average used at an admissible point equals the cube average already available there. Finite lists correspond in both directions up to null changes, preserving the energies because the incidence measures and the unrestricted halo are unchanged. There are $2^\cc$ choices, the upper bound for families of open sets. Finally, two classes with the same upper and lower extrema below every finite cutoff have the same unrestricted maximal estimates by increasing exhaustion.

\section{The original arrays and the restricted indicator identities}\label{bands}

For any $I\subset(0,\infty)$ let $M_{\B,I}$ use precisely the members with diameter in $I$, taking the empty supremum of nonnegative averages to be zero. Write $\Phi_{\B,I}$ for its indicator constant. The strict superlevel sets are open, without a measurability requirement on $I$. In particular, $I$ may be an interval with either endpoint included or excluded, or a singleton.

\begin{theorem}[Coincidence for arbitrary diameter restrictions]\label{bandmain}
In every $\R^d$, $d\ge1$, there are translation-invariant Busemann--Feller density bases of finite unions of open axis-parallel boxes
$\B_0\subset\B_+\subset\B_-$ with the following properties.
\begin{enumerate}
\item For every $I\subset(0,\infty)$, every measurable set $E$ and every point $x$,
\begin{equation*}\tag{G.a}\label{bandidentity}
 M_{\B_0,I}\ind_E(x)=M_{\B_+,I}\ind_E(x)=M_{\B_-,I}\ind_E(x).
\end{equation*}
Consequently their halo functions agree at every $t>1$ for that restriction. For \emph{every nonempty} $I$ the common function satisfies
\[
          \Phi_I(t)\sim 2^d t\ell(t)
               \sim 2^d\,\frac{t\log t}{\log\log t}
               \qquad(t\longrightarrow\infty).
\]
Both one-sided cutoffs have the unrestricted value,
\begin{equation*}\tag{G.b}\label{exacteq}
 \Phi_{(0,\rho)}(t)=\Phi_{(0,\infty)}(t)=\Phi_{(\rho,\infty)}(t)
 \qquad (t>1,\ 0<\rho<\infty).
\end{equation*}
The same holds on adding the endpoint to either restriction.
\item The bases $\B_0,\B_+$ differentiate the common native class. For $\B_-$ a nonnegative compactly supported function in the class has infinite upper derivative everywhere on $[0,1]^d$. Both $\B_0$ and $\B_-$ are recurrent.
\item The energy conclusions of Lemma~\ref{many19} hold. There are $\cc$ analytically inequivalent choices in each of the three groups, all sharing the entire collection of indicator operators in \eqref{bandidentity}. Each class has $2^\cc$ representations.
\end{enumerate}
\end{theorem}

There are two separate issues. First, for each main region we need a family of subsets that can reproduce its indicator tests at exactly the same diameter while controlling averages of general functions. Second, the sharp equivalent must still hold inside arbitrarily thin bands. To this end we include additional ordinary masks at many overlapping sizes. The proof below estimates them together with the ordinary parts of the main regions. All size choices precede the choice of $I$, $E$ and $t$.

\subsection{Subsets that preserve the diameter}

Use the modified main stages of Appendix~\ref{optimaltrans}. At depth $D$ write $v=(i,r)$ for a label, $R_v=G_{ir}\times(0,1)^{d-1}$, $r_v=|R_v|\asymp b_i$ and $P_v$ for the ordinary part. Put
\[
 C_{vj}=R_v\cap(E_j\times(0,1)^{d-1}),\quad
 T_j=\exp(J^{16}X_j),\qquad c_j=(10JT_j)^{-1}.
\]
The ordinary and rare parts partition $R_v$. Uniformly for all sufficiently large $D$ we have
\begin{equation*}\tag{G.c}\label{bandcaps}
 |P_v|>(1-1/(4D))r_v,\qquad
 \sum_{l>j}|C_{vl}|<c_jr_v/(8D)\quad(1\le j\le J).
\end{equation*}
Indeed $|C_{vl}|\le 2e^{-X_l}$, $r_v\gtrsim B^{-1}$, $\log B\le 6\log X_1$ and $X_{j+1}=J^{32}X_j$. The total rare measure divided by $r_v$ is at most $O(BJ e^{-X_1})$.

For each $v$ include all sets $S=R_v\cap O$, with $O$ a finite union of bounded rational open boxes, satisfying
\begin{equation*}\tag{G.d}\label{bandvariants}
 \begin{gathered}
   \diam S=\diam R_v,\qquad |S|>(1-1/D)r_v,\\
   \text{for some } k\in\{1,\ldots,J\},\qquad
                |S\cap C_{vj}|<c_jr_v\quad(j\ne k).
 \end{gathered}
\end{equation*}
We call $k$ a distinguished column of $S$. The allowed family is countable. The number of boxes in an individual description is finite but need not be uniformly bounded.

\begin{lemma}[Recovery of every indicator test]\label{bandrecover}
If $x\in R_v$ and $|E\cap R_v|>r_v/t$, $t>1$, some $S$ in \eqref{bandvariants} contains $x$ and has $|E\cap S|>|S|/t$.
\end{lemma}
\begin{proof}
Write $z=|E\cap R_v|/r_v$ and take the first $k$ with $z>c_k/2$, or $J$ if there is no such index. Earlier rare parts meet $E$ in at most $c_jr_v/2$ each. The total discarded mass from later parts is below $zr_v/(4D)$ by \eqref{bandcaps} if $k<J$, and zero otherwise.

Let $b=1-1/(2D)$. From $P_v\cup C_{vk}\cup\bigcup_{j<k}(E\cap C_{vj})$ select a measurable subset of volume $br_v$ maximizing its intersection with $E$. This is possible by nonatomicity and $|P_v|>br_v$. The captured volume is at least
\[
          r_v\min\{b,(1-1/(4D))z\}>br_v/t.
\]
This also covers $z=1$. Approximation in measure by $R_v\cap O$ preserves all strict inequalities, including every volume cap. To enforce the diameter, take two points of $\overline{R_v}$ at its diameter. Adjoin to $O$ rational open boxes containing these points and $x$, with total volume sufficiently small to keep the strict inequalities. The closure of the resulting intersection contains both extremal points and the intersection contains $x$. This proves the claim.
\end{proof}

\subsection{A uniform estimate for the selected rare parts}

\begin{lemma}[A bound uniform in the choice of subsets]\label{bandrare}
For any finite list of translates of the subsets \eqref{bandvariants} at one fixed main occurrence (one grid, depth and size), let $V$ be the union of the corresponding \emph{full} parents. If on each subset the integral of $h\ge0$ over its rare part exceeds one quarter of the parent volume, then
\[
                        |V|\lesssim_d\int_V w(h).
\]
\end{lemma}
\begin{proof}
Fix one parent and one witnessing $k$ per entry. Normalize the size to one. Work first in one unit translation block, translated so the origins lie in $[0,1)^d$. Denote the full union in the block by $V'$ and restrict $h$ to $V'$. In columns $j\ne k$ the contribution from $h\le T_j$ is at most $\sum_j T_jc_jr_v=r_v/10$. Enlarge the surviving parts to their full cells, keeping the condition $h>T_j$ in columns $j\ne k$.

Round the first translation coordinate to one of the two adjacent lattice shifts of mesh $1/m$ and extend the transverse factor to $(0,2)^{d-1}$. Before rounding, more than $(1/4-1/10)r_v=3r_v/20$ remains. The two translates cover those cells up to null sets with the same column labels. At the physical integration point the test $h>T_j$ is unchanged. The restricted function remains fixed while the grid sets move. Thus at least one shift gives integral $>3r_v/40\gtrsim b_i$. Retain one copy for each pair of rounded offset and label, with its own $k$. Stop at the first prefix with weight at least one, or keep all pairs if their weight is smaller. The resulting weight $W$ satisfies $0<W\le2$ for a nonempty list, with at most $2B$ pairs, and $|V'|\lesssim_d W$. Indeed before stopping, all parents giving the same pair lie in a one-mesh enlargement of the same horizontal grid set times the transverse double cube. After stopping at weight one use $|V'|\le2^d$. All retained integral bounds still refer to the input on $V'$.

At an offset $a$ let $A_i^a$ be the retained indices at level $i$ and put $w_a=\sum_i b_i|A_i^a|$. If every $|A_i^a|\le M_i/J^8$, use Lemma~\ref{prune17} simultaneously in all columns. At each other offset partition the labels by their chosen $k$ and apply the one-column assertion of that lemma to each group separately at its $k$. At least $3W/4$ survives. We keep $w_a,W$ at their values before pruning. Each offset of the second kind costs more than $1/(DJ^8)$, so there are at most $2DJ^8$ of them.

Let $Z$ count all rare memberships after this selection at the first kind of offset, and only the distinguished memberships at the second kind. Extend the count across the transverse double cube. At any one offset a symbol of type $j$ contributes at most $34W_j$. For the second kind only the one group $k=j$ can contribute. The additional memberships with $j\ne k$ at the second kind are counted only where $h>T_j$. At one offset a type $j$ carries at most $D W_j$ labels before any pruning, so the additional count $Z_0$ satisfies
\[
 Z_0\le 2D^2J^8\max_{j:\,h>T_j} W_j\lesssim\ell(h)
\]
with empty maximum zero. Here $\ell(T_j)\gtrsim J^{16}X_j/\log X_j$ and $W_j\le X_j/(\sqrt D\log X_j)$. Consequently
\[
                c_d W\le\int h Z+C_d\int_{V'} w(h).
\]

For completeness, use the finite product weights in \eqref{site17} to estimate $Z$. At order $2\le p\le B^2$ set $\theta=\log(e+p)/1000$. Let $Z_a$ be the contribution to $Z$ at offset $a$, with all its labels reading the same symbol. At each nonempty offset the weighted mean of $e^{\theta Z_a}-1$ in that model is at most
$\sum_j e^{-X_j/2}\le B^{-1}\le w_a$, since $34\theta W_j\le 0.204X_j/\sqrt D<X_j/2$. Multiplying the bounds $1+w_a$ and subtracting one gives at most $We^W$. The padded array in \eqref{site17} dominates the zero-extended count. Apply the comparison to the exponential excess at the at most $2B$ distinct offsets and integrate over the transverse double cube. Thus
\[
              \int Z^p\lesssim_d W p!\theta^{-p}.
\]
For $p>B^2$ use $Z\le2B$, $\int Z\lesssim_d W$ by summing the pair volumes, and $2B\lesssim p/\log(e+p)$. These give the hypotheses of \eqref{bandmod} with a uniform constant. Taking $\epsilon<c_d/2$ proves the block estimate. The enclosing double cubes have multiplicity at most $2^d$ almost everywhere, so summing proves the lemma. All selections were made before fixing $p$.
\end{proof}

\subsection{Ordinary parts at overlapping sizes}

We require a simultaneous bound for the ordinary cells across many sizes. We specify the grid property used in the argument, then verify its availability. A stage has a physical side $u$, parents of the form
\[
 R_v=G_v\times(0,u)^{d-1}\subset(0,u)^d,\qquad r_v=|R_v|,
\]
and ordinary parts $P_v$ of the same form, with horizontal factors contained in $G_v$. The horizontal factors are unions of open cells of length $\Delta=u/m$. At most one ordinary label occurs in each cell. We use $r_v$ here in physical units. In this subsection $M$ denotes a number of mesh intervals and is unrelated to $W_J$ in Appendix~\ref{sharptranslation}. There are absolute bounds, uniform over the stages,
\[
          r_v/u^d\gtrsim B^{-1},\qquad q_v\lesssim r_v/u^d ,
\]
where $B\ge2$ is integral and $q_v$ are the finite model weights of the ordinary labels, of sum at most one.

Each stage has dyadic lengths $h_*=\Delta/L<\Delta\le H\le u$, where $L\ge2$ is a power of two and $\Delta,H$ are powers of two with integral exponents. The intervals $[h_*,H]$ are pairwise disjoint across stages. All dyadic intervals use the grid anchored at zero. Cell bounds are understood almost everywhere. No separation of the physical sides $u$ is required. Put $M=H/\Delta$. Extend the ordinary cell indicators $I_v$ by zero outside $0,\ldots,m-1$. Require that for every interval of $M$ consecutive integers and any $1\le k\le B^2$,
\begin{equation*}\tag{G.e}\label{bandlocal}
      \frac1M\sum_{z=z_0}^{z_0+M-1}\prod_{j=1}^k I_{v_j}(z-a_j)
              \le C\prod_{a\ {\rm distinct}}q_{v(a)}.
\end{equation*}
Here the $a_j$ are integers, $v(a)$ is the unique label requested at $a$ when the requests agree, and a conflict at one offset makes both sides zero. Repeating a request does not introduce another factor. This compares a cell average with the product model using one symbol per distinct offset. We allow a fixed $C\ge1$ in the estimate that follows. For the original arrays in Theorem~\ref{bandmain}, the test \eqref{bandlocal} is imposed with $C=2$.

\begin{lemma}[A joint ordinary estimate]\label{bandordinary}
Consider any finite list of translates of these parents of union volume $W$. The following estimates are uniform over the finite list and the stages satisfying the conditions above.
\begin{enumerate}
\item If the ordinary integral of $f\ge0$ exceeds $\eta r_v$ at every member, $\eta>0$, then $W\lesssim_{d,\eta}\int w(f)$, with dependence also on the uniform constants.
\item Suppose $L\ge L_0$ at all stages in the list. If every ordinary part has integral of $\ind_E$ above $r_v/s$, then as $s\to\infty$,
\[
   W\le (A+o(1))s\ell(s)|E|,\qquad
                  A=2^{d-1}(2+1/L_0).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Assign the union disjointly to its first covering members, with volumes $w_i$. Write $Q_i=y_i+(0,u_i)^d$ for the enclosing cube, $\beta_i=w_i/u_i^d$, and $\gamma_i=w_i/r_{v_i}$. For a concentric dilation of $Q_i$ use the notation $cQ_i$.

\smallskip\noindent\emph{Removing a small weight.}
Process the list in decreasing order of side, breaking ties arbitrarily. Discard $i$ if at some point of $3Q_i$ the sum $\sum_{j\ {\rm previously\ kept}}\beta_j\ind_{3Q_j}$ exceeds $T$. Open cubes may be replaced by their closures in this test. For every such $j$ contributing at that point, $Q_i\subset9Q_j$. Hence all discarded assigned pieces lie in
$\{\sum_j\beta_j\ind_{9Q_j}>T\}$, up to boundaries. Their total volume is at most $9^d W/T$. For the remaining indices
\[
            \sum_{i\ {\rm kept}}\beta_i\ind_{3Q_i}\le T+1
\]
by considering the last contributing index at each point and using $\beta_i\le1$. In the following sums use only the kept indices. For the first assertion take $L_0=2$ in the definition of $A$. Set
\[
              Z=\sum_i\gamma_i\ind_{y_i+P_{v_i}}.
\]
We have $\int Z\le W$. The lower bound on the tested integral against $Z$ uses the retained weight at least $(1-9^d/T)W$.

\smallskip\noindent\emph{An upper function on each fine grid.}
Fix a transverse point $x'$ and in a stage use just those indices whose transverse cubes contain $x'$. Write $x_1=\Delta(z+y)$ with $z\in\mathbb Z$ and $0<y<1$. Split the phase $y$ into $L$ equal bins. In each bin replace the horizontal indicator of member $i$ by
\[
             \sum_{a} I_{v_i}(z-a),
\]
where $a$ ranges over the at most two values of $\lceil y_{i,1}/\Delta-y\rceil$ in the interior of that bin. Indeed $\lfloor z+y-y_{i,1}/\Delta\rfloor=z-\lceil y_{i,1}/\Delta-y\rceil$, so the sum dominates off grid faces. Multiply by $\gamma_i$ and sum in this stage to obtain $Y$. It is constant horizontally on cells of length $h_*$. On each dyadic horizontal interval of length $H$ put
\[
       P=\sum_i\beta_i ,
\]
including only the indices in this stage allowed by $x'$ whose enclosing horizontal intervals meet the $H$-interval, using closures. Use just these indices in defining $Y$ there. In particular the functions $P$ are supported in the corresponding enlarged cubes, and over any subcollection of stages
\begin{equation*}\tag{G.f}\label{bandbudget}
           \sum P\le T+1,\qquad \int\sum P\le 3^d W .
\end{equation*}
These assertions follow term by term since $H\le u$.

\smallskip\noindent\emph{Exponential estimate on one coarse interval.}
For an integer $p\ge2$ write $D_p(z)=\sum_{k=0}^p z^k/k!$. If $p\le B^2$ at this stage, $\theta>0$, then on every such interval
\begin{equation*}\tag{G.g}\label{bandcomp}
       \av_H D_p(\theta Y)\le \exp(\lambda P),
                 \qquad \lambda=C_1 e^{A\theta}.
\end{equation*}
Here $\av_H$ averages in $x_1$ only. For a fixed bin, $z$ runs over $M$ consecutive cells. Expand the nonconstant terms and apply \eqref{bandlocal} to every monomial. In the product model, at a given offset $a$ only one ordinary label can contribute. All translations contributing to that label and offset have horizontal origins in an interval of length at most $(1+1/L)\Delta$ and transverse origins in $x'-(0,u)^{d-1}$. Their original disjoint assigned pieces lie in the swept union of the full parent. Each horizontal grid cell sweeps length at most $(2+1/L)\Delta$ and the transverse enclosure has volume $(2u)^{d-1}$. Dividing by $r_v$ bounds the contribution at the offset by $A$.

The model draws the ordinary labels with weights $q_v$ and assigns the leftover weight to the empty outcome, independently at distinct offsets. The sum of the model means is at most $2\sum_i\gamma_i q_{v_i}\lesssim P$, by $\gamma_i q_{v_i}\lesssim w_i/u_i^d=\beta_i$. The factor two here is outside the bound $A$ on an individual offset. If $X_a$ is the contribution at offset $a$, the chord bound gives
\[
 \E e^{\theta X_a}\le1+\frac{e^{A\theta}-1}{A}\E X_a .
\]
Multiplying over offsets bounds the model exponential mean by $\exp(C_2 e^{A\theta}P)$. The comparison factor in \eqref{bandlocal} multiplies only the nonconstant terms. Using $1+C(e^z-1)\le e^{Cz}$ for $C\ge1$, $z\ge0$, and averaging the bins proves \eqref{bandcomp}.

\smallskip\noindent\emph{Combining the grids.}
For now use the stages with $B^2\ge p$, ordered from the coarsest interval $[h_*,H]$ to the finest. Denote their functions by $Y_n,P_n$. All previous functions are constant horizontally on the next $H$-interval by dyadic nesting and the ordering of the disjoint intervals. For
\[
              \mathcal H_n=D_p\left(\theta\sum_{j\le n}Y_j\right)
                         \exp\left(-\lambda\sum_{j\le n}P_j\right)
\]
we have $\av_H \mathcal H_n\le \mathcal H_{n-1}$ on each such interval by \eqref{bandcomp} and $D_p(a+b)\le D_p(a)D_p(b)$ for $a,b\ge0$. Integrate $\mathcal H_n-1$, which has bounded support, starting with $\mathcal H_0=1$. Writing $Y_*=\sum Y_n$, $P_*=\sum P_n$, this gives
\[
 \int (D_p(\theta Y_*)-1)e^{-\lambda P_*}
       \le\int(1-e^{-\lambda P_*})\le3^d\lambda W .
\]
Hence, by \eqref{bandbudget},
\begin{equation*}\tag{G.h}\label{bandmoment}
               \int Y_*^p\le 3^d W\lambda e^{\lambda(T+1)}p!\,\theta^{-p}.
\end{equation*}
For the remaining stages $B^2<p$ their actual sum in $Z$ is pointwise at most $C\sqrt p\,(T+1)$, since $\gamma_i\lesssim B\beta_i$. It has integral at most $W$, giving $L^p$ norm at most $(C\sqrt p\,(T+1))^{1-1/p}W^{1/p}$.

For the first assertion fix $T=2\cdot9^d$. With $\theta=\log(e+p)/(2A)$, \eqref{bandmoment} and the last bound give $\|Z\|_p\lesssim_d F_p W^{1/p}$ at every order for the same retained list. Since $\int fZ\ge\eta W/2$, apply \eqref{bandmod} with $\epsilon=\eta/4$.

For the second assertion choose $p=\lceil\log s\rceil$, $T=\log p$ and $\theta=(\log p-3\log\log p)/A$ for all sufficiently large $p$. Then $\lambda(T+1)=o(p)$, and $\sqrt p\,(T+1)=o(p/\log p)$. By Stirling's formula,
\[
        (1-o(1))W/s\le\int_E Z
        \le(1+o(1))\frac{A p}{e\log p}W^{1/p}|E|^{1-1/p}.
\]
For $W>0$ this yields
\[
 W\le (1+o(1))s\frac{A p}{e\log p}
                \left(s\frac{A p}{e\log p}\right)^{1/(p-1)}|E|.
\]
The last power tends to $e$ since $\log s=p+O(1)$. As $p/\log p\sim\ell(s)$ this gives the stated constant.
\end{proof}

\subsection{Realizing the grids and every diameter}

We describe two kinds of stages to which Lemma~\ref{bandordinary} applies. We will always choose $u$ to be a positive dyadic rational and may prescribe any sufficiently small dyadic $H$ before selecting the mesh. The phase subdivision $L$ may be any sufficiently large power of two. Choose $\Delta$ a sufficiently small power of two, so that $m=u/\Delta$ and $M=H/\Delta$ are integers.

\smallskip\noindent\emph{Local product comparisons.}
At a main stage use the symbols of Appendix~\ref{sharptranslation} with the modified parameters of Appendix~\ref{optimaltrans}. Require the full-symbol frequency bounds and \eqref{site17} with the padded sites through $B^2$ distinct offsets. In \eqref{bandlocal} use only the ordinary symbols with $q_{(i,r)}=(1-\sum_j e^{-X_j})b_i$. At an auxiliary stage use just one ordinary label of weight $1/B$ and the empty symbol of weight $1-1/B$, with $B$ a large integer. In both cases impose \eqref{bandlocal} with zero extension through order $B^2$ and constant two. For an auxiliary word this concerns only requests for the winning symbol. These deterministic conditions can be imposed simultaneously. The product weights used to prove existence place no further constraint on a realized word. Here are details of the finite averaging argument.

Give the $m$ cells the product weights of the corresponding symbols. After subtracting $z_0$, only offsets between $-m$ and $M$ can contribute to a nonzero product. For a given list the weighted mean of its normalized sum is at most the product on the right of \eqref{bandlocal} before the factor $C$, by zero extension. A change of one symbol alters at most $B^2$ terms and hence the average by at most $B^2/M$. For fixed parameters the positive model products have a positive minimum independent of $m$. Therefore the total weight of failures with $C=2$ tends to zero, even after summing over the polynomially many lists. Indeed if a function of $m$ symbols changes by at most $b$ at each coordinate, successive averaging over the last coordinates expresses its deviation from its mean as a sum of $m$ increments of mean zero at each preceding prefix and absolute value at most $b$. The chord bound gives a mean exponential of each increment at parameter $\theta$ of at most $\cosh(\theta b)\le e^{\theta^2b^2/2}$ at every prefix. Iteration and optimization bound the weight of either specified deviation of size $a>0$ by $\exp(-a^2/(2mb^2))$. Here $M/m=H/u$ is fixed while $m$ increases. Zero products vanish identically. The frequency and global grid tests for the main stages have vanishing total failure weight by the same argument, including the extra sites used for \eqref{site17}.

\smallskip\noindent\emph{An interval of exact diameters from one auxiliary stage.}
Write $X\subset(0,1)$ for the union of winning open cells in normalized coordinates and take the full parent $u(X\times(0,1)^{d-1})$. Put $\sigma=B^{-2}$. In addition to $1/(2B)\le |X|\le2/B$, require
\[
 [1-2\sigma,1-\sigma]\subset X-X,\qquad
 [-1/4,1/4]\subset
 (X\cap(1/4,3/4))-(X\cap(1/4,3/4)).
\]
For the first inclusion require a pair of winning cells at every integer displacement from $1$ to $\lfloor(1-\sigma/2)m\rfloor$. For the second use cells wholly in the middle half and positive displacements up to $\lfloor m/3\rfloor$. For each displacement there are $\gtrsim_\sigma m$ candidate pairs. The mean count is their number divided by $B^2$, and one symbol changes at most two terms. The preceding bound allows all these requirements simultaneously for large $m$. Differences of open cells at displacement $l$ fill $((l-1)/m,(l+1)/m)$, and zero is supplied by one nonempty cell.

Include the full parent and every subregion
\[
          u\big((X\cap(a,b))\times(0,1)^{d-1}\big),
   \qquad a,b\in X,\quad b-a\in[1-2\sigma,1-\sigma].
\]
Each has at least $(1-4/B)$ times the parent volume since at most $2\sigma$ of horizontal length is removed. The endpoints belong to the closure of the truncated factor because $X$ is open. Thus these regions realize the entire interval of diameters
\begin{equation*}\tag{G.i}\label{bandspan}
    \left[u\sqrt{d-1+(1-2\sigma)^2},\
                         u\sqrt{d-1+(1-\sigma)^2}\right].
\end{equation*}
They contain the middle portion of the mask. Each such region $S$ satisfies
$|S-S|\gtrsim_d u^d$ and $|S|\le 2u^d/B$, including in dimension one.

For each integer $B$ sufficiently large choose a finite list of positive dyadic rational sides $u$ for which the interiors in \eqref{bandspan} cover $[1/B,B]$. Repeated sides and extra entries are allowed, with no uniform bound on the number of entries per $B$. Such a finite choice exists by density of the dyadic rationals and compactness. Every prescribed diameter therefore occurs at unbounded values of $B$.

\subsection{Choice of occurrences and proof of Theorem~\ref{bandmain}}

Choose one main stage at each sufficiently large depth $D$, all the auxiliary stages just specified and infinitely many marked main stages of one fixed sufficiently large depth $D_*$. The marked stages will distinguish analytical classes. They have their own grids. Enumerate these entries, one fresh entry per round, with phase subdivisions $L$ tending to infinity. The constants in the estimates for the main stages are independent of $D_*$.

Maintain disjoint grid intervals $[h_*,H]$ and impose an additional gap only between main occurrences, including marked ones. If a main occurrence of side $u$ has normalized shortest full-parent box side $\delta$ and $v<u$ is any other main side, require
\begin{equation*}\tag{G.j}\label{bandgap}
                         v<u\delta/(32\sqrt d).
\end{equation*}
Main sides are distinct. Use the individual horizontal cells for the description of the full parents, so that $\delta=1/m$. No lower bound on the box sides in the subsets \eqref{bandvariants} is needed.

At round $n$ take the fresh main side, if applicable, reciprocal to a power of two, below $2^{-n}/(8\sqrt d)$ and sufficiently small for \eqref{bandgap} against every earlier main side. A fresh auxiliary side is already prescribed. A fresh entry of either kind uses a new grid, even if the same depth or physical size has appeared earlier. In either case take $H\le u$ below all earlier fine grid lengths and then choose the stage as above. Keep the resulting list and append two copies of it at common factors $\tau_n<2^{-n}$ and $\Lambda_n>2^n$, both powers of two. Scale all physical lengths in a copy by its factor, including $h_*,\Delta,H$. Take the first copy so small and the second so large that their grid intervals are wholly below and above the previous range, respectively, and \eqref{bandgap} holds across copies. Require all main sides in the first copy below $2^{-n}/(8\sqrt d)$ and all main members of the second copy to have diameter above $2^n$. These are finite requirements. In particular every main occurrence of side greater than one, called large, has diameter above one for each parent and its variants. Only finitely many large main occurrences can enter a given bounded upper cutoff. Each occurrence is regarded as a separate stage of Lemma~\ref{bandordinary}. In particular every copy has its own grid interval and the local comparison is unchanged by simultaneous scaling. Each finite list of occurrences belongs to the accumulated list by some finite round. All subsequent rounds copy that entire list at once. Thus there are arbitrarily contracted and enlarged copies with common factors for every such finite list. The three membership rules below apply to copies according to their new sizes and inherited markings.

\smallskip\noindent\emph{Families and pointwise equality.}
Use all translations at each occurrence. All three bases include all ordinary cubes at all sizes, all auxiliary parents and their indicated subregions, and all main variants \eqref{bandvariants}, including those at marked occurrences. At unmarked main occurrences include the full parents in $\B_-$, include them in $\B_+$ only at large occurrences, and do not separately adjoin them to $\B_0$. This rule concerns the addition of full parents. Every admissible variant remains included even if it coincides with a parent, as can happen at level $i=D$ where a label participates in only one column. For an arbitrary subset of the marked indices include the corresponding full parents in all three bases at every copy of those indices. These rules preserve recurrence of $\B_0$ and $\B_-$. Large copies of every finite list in $\B_-$ occur in $\B_+$.

Lemma~\ref{bandrecover} applies at each occurrence, with the translation and scale undone, and gives exactly the same observing point and diameter on restoring them. Testing all thresholds in $(0,1)$ proves \eqref{bandidentity} for every choice of marked indices, including comparisons between different choices. Since $\B_-$ has both small and large copies of every finite list, scaling finite active lists together with their inputs proves \eqref{exacteq} for $\B_-$ by open exhaustion. The pointwise equality just proved gives the same identities for the other two bases.

\smallskip\noindent\emph{Uniform upper coefficient.}
It suffices to bound the unrestricted halo. We record the cube comparison used here and below. Suppose every member of a family is contained in an axis-parallel cube of volume at most $A$ times that of the member. A finite list active for $|f|$ at $\lambda$ gives enclosing cubes with averages above $\lambda/A$. Select disjoint cubes in decreasing order of side, skipping every cube meeting one already selected. Each skipped cube lies in the concentric triple of a selected one, so the output has measure at most $3^d A\|f\|_1/\lambda$ by summation and finite exhaustion.

First omit main depths below $D_0>D_*$ and auxiliary parameters $B<B_0$ for fixed large $D_0,B_0$. Their joint contribution, including all repetitions, is $O_{D_0,B_0,d}(t)$ by cube comparison, since their volume fractions are uniformly bounded below. The same holds for ordinary cubes. The finitely many remaining initial entries with $L<L_0$ and all their copies are handled in the same way. These omissions concern the original indices of occurrences.

Put $\alpha=\max(D_0^{-1},4/B_0)$. Each remaining active region has a full parent of volume at most $(1-\alpha)^{-1}$ times its volume. Fix $0<\eta<1/2$. Either the ordinary part of that parent has integral of $\ind_E$ above $(1-\eta)(1-\alpha)|R|/t$, with $R$ now denoting the physical parent, or the rare part has integral above $\eta(1-\alpha)|R|/t$. For the first class use Lemma~\ref{bandordinary} with $s=t/((1-\eta)(1-\alpha))$. This controls the entire union of its parents.

For the second class use full main parents only. In a finite list process them by decreasing side and retain those disjoint from strictly larger retained parents. At a given occurrence Lemma~\ref{rarecost} and the transverse block argument of \eqref{stage17} give a bound
\[
           C_{d,\eta}D_0^{-1/2}t\ell(t)|E\cap V|
\]
for the retained parent union $V$ there, since $\alpha\le1/2$. The unions are disjoint across occurrences. Charge each skipped parent to a larger retained parent it meets. All skipped parents charged to a given occurrence of side $u$ lie within distance $u/m$ in maximum norm of its retained union by \eqref{bandgap}. That union is made of boxes of shortest side at least $u/m$. The coordinate argument of Appendix~\ref{coincidence} therefore bounds the enlarged volume by $3^d$ times the retained volume at that occurrence. This comparison uses only full parents. Consequently
\[
 \limsup_{t\to\infty}\frac{\Phi_{(0,\infty)}(t)}{t\ell(t)}
 \le\frac{2^{d-1}(2+1/L_0)}{(1-\eta)(1-\alpha)}
                          +C_{d,\eta}D_0^{-1/2}.
\]
Let $D_0,B_0,L_0\to\infty$ and then $\eta\downarrow0$. This proves the sharp upper bound. It gives finiteness at every height by monotonicity, and hence density, since the bases contain all cubes.

\smallskip\noindent\emph{Lower coefficient at a single diameter.}
Fix $r>0$. By \eqref{bandspan} the family at diameter $r$ contains shapes $S$ with $|S-S|/|S|$ arbitrarily large. For any one such $S$ test on a cube centered at zero of volume $(1+\epsilon)|S|/t$. For every $y\in S$, the translate $S-y$ contains this cube for all sufficiently large $t$. In particular each point of $S-S$ belongs to the output eventually, with a starting height that may depend on the point. Thus the lower limit of the output measure is at least $|S-S|$ by Fatou's lemma. This proves
\[
        \liminf_{t\to\infty}\Phi_{\{r\}}(t)/t
             \ge |S-S|/((1+\epsilon)|S|).
\]
The fixed-diameter family therefore fails weak type $(1,1)$. To apply Theorem~\ref{sharpcoefficient}, adjoin all ordinary cubes to it. The resulting translation-invariant basis has finite halo, still fails weak type $(1,1)$ and has halo bounded by $\Phi_{\{r\}}(t)+O_d(t)$. Subtracting this linear term gives normalized lower limit at least $2^d$ at diameter $r$ alone. Inclusion now gives the asserted equivalent for every nonempty $I$. In fact the convergence is uniform in $I$. To see this, fix the tolerance in Lemma~\ref{common18} and the two small parameters of Lemma~\ref{multicopy}. In that proof $c,n,b$ can be chosen independently of $r$. The lists in \eqref{translist} may depend on $r$ and $k$, but the heights $t_k$ and the lower estimates at those heights do not. Thinning between successive heights and subtracting the common cube bound $O_d(t)$ therefore give the same lower limit for $\inf_{r>0}\Phi_{\{r\}}(t)/(t\ell(t))$ after sending the tolerances to zero. The unrestricted upper bound is already uniform.

\smallskip\noindent\emph{Differentiation.}
The common native cost is comparable to $w$ globally. For $\B_0$ and $f\ge0$ we claim
\[
                |\{M_{\B_0}f>1\}|\lesssim_{d,D_*}\int w(f).
\]
Cubes and full marked parents have a linear bound. On auxiliary regions and main variants the parent volume fraction retained exceeds $1/2$. For an active region either the parent's ordinary integral exceeds one quarter of the parent volume or the rare integral on the actual subset does. In the former case Lemma~\ref{bandordinary} applies with $\eta=1/4$. In the latter use the same disjoint selection on full main parents, retaining an active variant for each retained parent. Apply Lemma~\ref{bandrare} at each occurrence and sum over the disjoint parent unions. This proves the claim. When no full marked parents are separately adjoined the constant is independent of $D_*$. The same estimate holds for $\B_+$ at each finite upper cutoff with a cutoff-dependent constant by the finiteness of contributing large main occurrences.

The averages of bounded truncations converge almost everywhere for a density basis by uniform approximation by simple functions. For a native $f$, apply the modular bound at any fixed threshold $\theta>0$ to the remainder $|f|\ind_{\{|f|>M\}}/\theta$. Its $w$-integral tends to zero since $w(s/\theta)\le C_\theta w(s)$. Let $M\to\infty$ and then $\theta\downarrow0$ through a countable sequence. This proves differentiation for $\B_0$ and also for $\B_+$, whose additional large main parents all have diameter greater than one.

For $\B_-$ use the following input on the fresh unmarked stage of depth $D$,
\[
      g_D=\sum_{j=1}^{J}\frac{e^{X_j}}{\sqrt D\,J W_j}
                         \ind_{E_j\times(0,1)^{d-1}} .
\]
Its $w$-integral is bounded uniformly and its average on every full label is at least $c\sqrt D$ for a fixed $c>0$. Each height $H_j=e^{X_j}/(\sqrt D\,J W_j)$ has $\ell(H_j)\lesssim\sqrt D W_j$ and the corresponding type occupies at most $2e^{-X_j}$. Indeed $X_j/\log X_j\le2\sqrt D W_j$ and the cost of each summand is $O(1/J)$. For a participating label at level $i$ the contribution from column $j$ to its average is at least a constant times
\[
       H_j e^{-X_j}\frac{2^i W_j}{M_i b_i}
                          =\frac{D2^i}{\sqrt D\,J}.
\]
There are $J/2^i$ participating columns for this label. The labels cover the unit cube off grid faces. Tile the unit cube at the fresh reciprocal-integer size, repeating $g_D$ rescaled in each tile and extending by zero. The resulting $G_D$ has the same cost and the same lower averages on the rescaled full parents.

Choose increasing depths $D(q)$ with witnessing diameters below $1/q$ and $\alpha_q=2q/(c\sqrt{D(q)})\le2^{-q}$. The union of the omitted faces of all these tilings and grids in $[0,1]^d$ is a countable union of null sets. At every $q$ cover this same null set by an open $O_q\subset(-1,2)^d$ with $w(q)|O_q|<2^{-q}$. Then
\[
 f=\sup_{q\ge1}\max\{\alpha_q G_{D(q)},q\ind_{O_q}\}
\]
has finite $w$-integral by $w(\alpha s)\le\alpha w(s)$ for $0\le\alpha\le1$ and summation, since $w$ is continuous and increasing. Redefine any infinite values on a null set, which changes none of the averages at any observation point. Off the faces the indicated full parents give averages at least $2q$ and on the faces arbitrarily small cubes in $O_q$ give averages at least $q$. Thus this same compactly supported native function differentiates almost everywhere for the first two bases and has infinite upper derivative throughout $[0,1]^d$ for the third. There is no conflict with \eqref{bandidentity}. The recovering subset in Lemma~\ref{bandrecover} may depend on the particular indicator, threshold and point. It need not recover all level sets of $f$ simultaneously.

\smallskip\noindent\emph{Energy and multiplicity of classes.}

Lemma~\ref{many19} applies directly. The tiled simple inputs on the parent unions have normalized $\Phi$-cost $O(1)$ and minimum average at least $c\sqrt D$. The large copies transfer the lists, and the required modular estimates were just proved. Thus the recurrent positive bases have vanishing energy at zero even without a cutoff, whereas the nonrecurrent positive bases have infinite unrestricted energy at every positive argument. A negative basis cannot be analytically equivalent to a positive one here because their native classes agree and the extrema at all cutoffs determine the limiting averages of real functions. The two positive groups cannot intersect as analytical classes either. Indeed equality of their unrestricted maximal estimates would give the same global modular bound, forcing the small-argument energy limit to coincide by the payoff argument of that lemma.

To see that the marked choices are distinguishable, take $D_*$ large enough for the following test. For a differing marked index use its fresh side $v$, cutoff $2\sqrt d\,v$ and the main input $g_{D_*}$ just constructed, scaled to $(0,v)^d$ and zero elsewhere. Call it $g$. We have $\int w(g)\le C v^d$, and the full labels yield averages at least $c\sqrt{D_*}$ almost everywhere in the cube. For the common family with no full main parents separately adjoined, the preceding uniform estimate applied to $2g/(c\sqrt{D_*})$ shows that the points with maximal average above $c\sqrt{D_*}/2$ have measure at most $C'v^d/\sqrt{D_*}$. The constants are independent of the marked depth.

The central halves of the ordinary horizontal cells times the transverse cube have measure at least $v^d/3$ for large $D_*$, since the total rare frequency is at most $2\sum_j e^{-X_j}$. Choose a point there outside this exceptional set. Larger main occurrences exceed the cutoff by \eqref{bandgap}. Smaller ones have diameter below $v/(32m)$, since the full parents may be described by the individual mesh cells of length $1/m$ in normalized coordinates. They cannot connect this point to the rare support of $g$. Thus the choice omitting those full labels has smaller upper extremum at the point. This works within each of the three groups and gives $\cc$ distinct classes in each. The countable approximation and relative puncture arguments of Appendix~\ref{coincidence} apply unchanged. In particular, diameter is preserved exactly under completion, and translations approximating added observation points preserve that same diameter. To keep recurrence, adjoin the chosen relative punctures at all scales of ordinary cubes. This finishes the proof of Theorem~\ref{bandmain}.\hfill$\square$

\begin{corollary}[Prescribing the coefficient on every nonempty restriction]\label{bandK}
Theorem~\ref{bandmain} holds with any prescribed $K\ge2^d$ in the equivalent for $\Phi_I$.
\end{corollary}
\begin{proof}
For $K=2^d$ keep the original bases. For $b=K/2^d>1$ adjoin to every member $R$ all finite unions of open boxes $S\subset R$ with $\diam S=\diam R$ and $|S|>|R|/b$. Denote the enlarged family by $\widetilde\B$. For each $I$,
\[
 M_{\widetilde\B,I}\ind_E=\min\{1,bM_{\B,I}\ind_E\},
 \qquad \Phi_{\widetilde\B,I}(t)=\Phi_{\B,I}(bt)\quad(t>1).
\]
The upper bound follows by volume comparison. If a parent is active at $1/(bt)$, the subset argument in Appendix~\ref{coincidence} gives strict activity at $1/t$. Append arbitrarily small neighborhoods of the observing point and a diametric pair in the closure, intersecting with the parent as in Lemma~\ref{bandrecover}. This proves the identities.

The new native cost is still comparable to $w$. All general averages of absolute values are bounded by $b$ times the corresponding parent averages. Thus the modular bounds persist, as does divergence by inclusion. Contraction and enlargement of parent lists carry their subsets along. The energy proof is unchanged. Choose the marked depth large enough depending on $b$ and apply the exceptional-set estimate at threshold $c\sqrt{D_*}/(2b)$ for the original common family. The same test distinguishes the choices because every new subset lies inside its parent and has the same diameter. In particular, smaller main parents still cannot connect the chosen point to the rare support, and larger parents remain outside the cutoff. Completion and puncturing may be performed after this enlargement. Common choices of punctures preserve the inclusions, and the corresponding lists before and after completion have identical normalized incidence measures.
\end{proof}

\section{A finite-height obstruction for the original masks}\label{origjump}

Use the bases of Theorem~\ref{bandmain} with \eqref{bandvariants}. Keep exactly the single-label auxiliary regions of \eqref{bandspan}, including their full parents. Equality between the restricted and unrestricted constants is \emph{false in general} for these bases. The obstruction occurs as $t\downarrow1$. It persists for the natural choice of grids with asymptotically the prescribed frequency.

For an original auxiliary entry $j$ write $B_j$ for its integer parameter and $X_j\subset(0,1)$ for its normalized horizontal mask. In this section the $X_j$ are sets. Put
\[
 \rho=\lim_{m\to\infty}\inf_{B_j\ge m} B_j|X_j|,\qquad
 J_A=\lim_{t\downarrow1}\inf_{r>0}\Phi_{[r,Ar]}(t)\quad(1\le A<\infty).
\]
Copies have unchanged parameters. These limits exist by monotonicity. In particular $J_1$ concerns singletons. The infimum over diameters is taken \emph{before} the limit in height. Write $\Phi$ for the unrestricted common halo.

\begin{theorem}[The original single-label construction]\label{jumpthm}
For every realization in Appendix~\ref{bands}, in every $d\ge1$, one has $1/2\le\rho\le1$ and
\begin{equation*}\tag{H.a}\label{jumpupper}
       1\le J_A\le 2/\rho-1\le3,\qquad
       \Phi(t)\ge\frac{D}{D-1}\,t\quad(t>1)
\end{equation*}
for each main depth $D$. Consequently, if there is a main depth satisfying
\begin{equation*}\tag{H.b}\label{jumpcriterion}
                        \rho>\frac{2(D-1)}{2D-1},
\end{equation*}
then for every $A\ge1$ finite there exist $r>0$ and $\delta>0$ with
\[
   \Phi_I(t)<\Phi(t)
   \quad\big(\varnothing\ne I\subseteq[r,Ar],\quad 1<t<1+\delta\big).
\]
The lower endpoint $r$ may be chosen arbitrarily small or arbitrarily large. In particular this holds when $B_j|X_j|\to1$ uniformly as $B_j\to\infty$, in which case $J_A=1$. Such grids exist within the original construction.
\end{theorem}

The proof first bounds the near-one halo for all auxiliary occurrences above a parameter cutoff together. No lower local product estimate is assumed. We then use the main gaps to remove finitely many auxiliary entries and all their copies from a band.

\subsection{What the upper grid tests force}
We allow comparison weights $q_j\asymp 1/B_j$ in \eqref{bandlocal} for the single winning label. In the theorem take $q_j=1/B_j$. The upper bound $J_A\le 2/\rho-1$ also holds for any such weights passing that test with a common constant through order $B_j^2$, with $\rho$ replaced throughout its proof by the positive number $\lim_{m\to\infty}\inf_{B_j\ge m}|X_j|/q_j$. This alternative ratio is at most one by the next lemma. The original lower bound $1/2$ on $\rho$ uses $q_j=1/B_j$. Suppress $j$ in a single occurrence and use the notation $m_0=u/\Delta$, $M=H/\Delta$, $h=\Delta/L$ and $I(z)$ for the winning indicator extended by zero.

\begin{lemma}[Local density from distinct offsets]\label{localsharp}
Fix a power of two $g\ge1$. For sufficiently large $B$, $M/g$ is integral. On every window of $M/g$ consecutive indices,
\[
                     \av_z I(z)\le(1+o(1))q
                     \quad(B\to\infty),
\]
uniformly over the occurrences. The same bound holds for the full frequency $|X|$.
\end{lemma}
\begin{proof}
There is a winning cell. The order-one test gives $M\ge1/(Cq)$. Since $m_0\ge M\to\infty$, the difference condition on $X-X$ cannot be satisfied by just one winning cell. By aligning these at one index in the tested window we get $M\ge1/(Cq^2)$. Since there are at least $m_0/(2B)\ge M/(2B)$ winning cells, we may now align four of them for large $B$. Thus $M\gtrsim B^4$, and there are at least $B^2$ wins. Aligning $B^2$ distinct wins gives $M\ge q^{-B^2}/C$. Indeed for winning indices $w_i$ and a single site $z_*$ in the window use the distinct shifts $a_i=z_*-w_i$. The product at $z_*$ equals one, even with zero extension. In particular $g$ divides the dyadic integer $M$ eventually.

A subwindow of length $M/g$ satisfies the upper test with factor $gC$. At $n$ distinct integer offsets $a_i$ and each integer $1\le p\le B^2$ we have
\begin{equation*}\tag{H.c}\label{distinctmoment}
       \av_z\left(\sum_{i=1}^n I(z-a_i)\right)^p
                         \le gC(nq+p)^p .
\end{equation*}
Indeed a word in the expansion has comparison weight $q$ per distinct index. Extending a word of length $k$ multiplies the sum of its weights by at most $nq+k$, since there are at most $k$ repeated choices. The comparison constant occurs only once.

Take $n=B^5$ consecutive shifts starting at zero and $p=B$. The mean of the normalized sum differs from the mean of $I$ by at most $2gn/M=o(q)$ by shifting the window. By \eqref{distinctmoment} and the power mean inequality it is at most
$(gC)^{1/B}(q+B/n)=(1+o(1))q$. This proves the local assertion. For the full frequency the same smoothing works on the $m_0$ consecutive sites, since covering these by $\lceil m_0/M\rceil$ windows gives the comparison with factor at most $2C$. This proves the lemma.
\end{proof}

\subsection{A one-dimensional estimate uniform in the physical sides}
For $0<a<1$ set $C_{\rm int}(a)=2/a-1$. The uncentered interval halo at density $a$ has measure at most $C_{\rm int}(a)|E|$ on an input set $E$ of finite measure. Indeed each one-sided halo has measure at most $|E|/a$. For the right-sided estimate put $F(x)=\int_0^x(\ind_E-a)$. The open set where $F(x)<\sup_{y\ge x}F(y)$ consists of intervals on which the running supremum is constant, with equal endpoint values of $F$. They are bounded since $F$ tends to the opposite infinities at the two ends of the line. Integrate on each component and reflect for the left-sided estimate. The two one-sided halos both contain almost all of $E$, and an active interval splits at any interior point into two intervals, at least one of which is active.

\begin{lemma}[Auxiliary masks near density one]\label{tailjump}
Let $\mathcal T_m$ consist of the horizontal factors of all auxiliary members with $B_j\ge m$, including all translates, together with all intervals. For each fixed $0<\gamma<\rho/4$, all sufficiently large $m$ and sufficiently small $\delta>0$,
\begin{equation*}\tag{H.d}\label{tailineq}
 \big|\{M_{\mathcal T_m}\ind_E>1-\delta\}\big|
 \le\left[C_{\rm int}(\rho-\gamma)+C_\gamma(\delta+1/m)\right]|E| .
\end{equation*}
One may take $C_\gamma\le C_*\gamma^{-5}$ for $\rho\ge1/2$, with $C_*$ depending only on the uniform comparison constants, and $0<\delta\le\gamma/100$ after increasing the starting cutoff. For smaller positive lower limits the constant may also depend on $\rho$. The starting cutoff may also depend on the enumeration and on the convergence of the tail infima.
\end{lemma}
\begin{proof}
Take a finite active list. On each full horizontal parent $y+uX$ the missing mass is at most $(\delta+4/B)u|X|$, by the crop bound in Appendix~\ref{bands}. Any active member whose enclosing interval $y+(0,u)$ has $E$-density greater than $\rho-\gamma$ is covered by the interval halo just estimated. This also disposes of ordinary intervals for $\delta$ small. Call the remaining entries exceptional.

At each occurrence group the exceptional origins by the integer $\lfloor y/\Delta\rfloor$. Keep one representative per occupied bin. Fix one parity of bins throughout the following estimates, simultaneously at every occurrence. We prove, for either parity,
\begin{equation*}\tag{H.e}\label{sumweights}
              \sum_{\rm representatives} q_j u_j\lesssim \gamma^{-5}|E|.
\end{equation*}
In each bin the two extreme exceptional origins at that occurrence in the finite list suffice to cover, up to endpoints, all full translates in the bin. Indeed every cell has length $\Delta$ and the origins span less than $\Delta$. Since $|X|\lesssim q$, \eqref{sumweights} gives the required bound on the exceptional union outside $E$. Almost all of $E$ itself belongs to the interval halo.

\smallskip\noindent\emph{Rounding and local multiplicity.}
For each representative $i$ at occurrence $j$, round its origin down to a multiple of $h_j$, and denote the rounded full indicator by $f_i$. We use the original enclosing interval $I_i$ in the density test. Rounding costs at most $2u|X|/L$ in $L^1$. The minimum subdivision $L$ over $B\ge m$ tends to infinity by the enumeration and the copying rule. Increase $m$ until $|X|/q\ge\rho-\gamma/64$, $|X|/q\le2$ and $4/B+2/L\le\gamma/64$ throughout the tail. For $\delta\le\gamma/100$ we obtain
\begin{equation*}\tag{H.f}\label{roundtest}
 \int_E f_i\ge(\rho-\gamma/8)q u,\qquad
                 |E\cap I_i|\le(\rho-\gamma)u .
\end{equation*}
Here and in the next paragraph all representatives considered together at an occurrence have the same parity. Their rounded origins are separated by at least $\Delta$, since $\Delta/h=L$ is integral.

Suppose $n$ of these origins before rounding lie in an interval of length $\gamma u/32$. Their rounded parents have a common enclosing interval $J$ of length at most $2u$ with $|E\cap J|\le(\rho-3\gamma/4)u$, by comparison with any one $I_i$ and $h/u=o(1)$. On a dyadic interval of length $H$, write the integration point as $\Delta(z+y)$ with phase $0<y<1$. At fixed phase the rounded origins give distinct integer offsets by separation. Apply \eqref{distinctmoment} with $g=1$ and average the phases. Covering $J$ by such intervals of total length at most $4u$, we get
\[
 \int \left(\sum_{i=1}^n f_i\right)^p\le 4Cu(nq+p)^p .
\]
Consequently by H\"older and \eqref{roundtest},
\[
 (\rho-\gamma/8)nq
       \le(\rho-3\gamma/4)^{1-1/p}(4C)^{1/p}(nq+p).
\]
Write $a=\rho-3\gamma/4$. The right coefficient is $a\exp(\log(4C/a)/p)$. For $\rho\ge1/2$ we have $a\ge3/8$. Taking $p=\lceil K/\gamma\rceil$ for a sufficiently large fixed $K$ makes the coefficient at most $\rho-\gamma/2$. Increase $m$ so $p\le B^2$. Subtraction yields $nq\lesssim p/\gamma\lesssim\gamma^{-2}$. For smaller fixed $\rho>0$ one may let $K$ depend on $\rho$.

\smallskip\noindent\emph{Orthogonality across occurrences.}
Fix a power of two $g>64/\gamma$. Let $A_j$ average on the dyadic grid of length $H_j/g$. This grid lies between $h_j$ and $H_j$ for large $m$ by Lemma~\ref{localsharp}. At each phase the local density lemma gives $A_j f_i\le(1+o(1))q$. Its support lies in $I_i$ enlarged at each end by $H/g+h$. It follows that
\[
  \int_E A_j f_i\le(\rho-\gamma/2)q u,\qquad
               \int_E(f_i-A_j f_i)\ge(\gamma/4)q u .
\]
Set $F_j=\sum_{i\ {\rm at}\ j} f_i$. To estimate the square use the original $H_j$-grid, with averaging denoted by $A_j^0$. On each such interval include just the $n$ rounded enclosing intervals meeting it. Their original origins range over an interval of length at most $3u$. Subdivision into intervals of length $\gamma u/32$ gives $nq\lesssim\gamma^{-3}$. Expanding the square, the order-one and order-two tests at fixed phase now give
\[
       A_j^0 F_j^2\le C\big(nq+(nq)^2\big)\lesssim\gamma^{-3}nq .
\]
Every representative is counted over length at most $u+2H\le3u$. Hence $\|F_j-A_j F_j\|_2^2\le\|F_j\|_2^2\lesssim\gamma^{-3}\sum_{i\ {\rm at}\ j}q_j u_j$.

The centered functions are pairwise orthogonal. Each is constant on its fine cells, has mean zero on the refined coarse cells, and the original grid intervals are disjoint and dyadic. With $S$ denoting the sum in \eqref{sumweights}, Cauchy--Schwarz gives
\[
  (\gamma/4)S\le\int_E\sum_j(F_j-A_j F_j)
                         \lesssim\gamma^{-3/2}|E|^{1/2}S^{1/2}.
\]
This proves \eqref{sumweights}. The two extreme translates in each bin together have measure at most $2(\delta+4/B)u|X|$ outside $E$. Summing the two parities and using open exhaustion proves \eqref{tailineq}.
\end{proof}

\subsection{Proof of Theorem~\ref{jumpthm}}

Lemma~\ref{localsharp} and the lower frequency condition give $1/2\le\rho\le1$ for $q_j=1/B_j$. In dimension one Lemma~\ref{tailjump} already controls all auxiliary members with $B\ge m$ and all cubes. In higher dimensions take a finite list active at density $1-\delta$. In any active product, all but a fraction strictly less than $\sqrt\delta$ of the transverse points have horizontal density greater than $1-\sqrt\delta$. Use the union of the horizontal factors at these good transverse points, which is measurable for the finite list. By Fubini its volume is at most the bound in \eqref{tailineq} with $\sqrt\delta$ in place of $\delta$. The original union is covered up to null sets by taking an interval halo in each remaining coordinate at density $1-\delta^{1/(2(d-1))}$. Indeed at each step the fraction of bad sections is bounded by the preceding deficit divided by $\delta^{1/(2(d-1))}$. Writing $\beta=\delta^{1/(2(d-1))}$, the deficit after $k$ steps is strictly less than $\sqrt\delta/\beta^k$. At $k=d-2$ it is below $\beta$, so the final interval is covered. Iterate the one-dimensional interval estimate. The additional factor
\[
                   C_{\rm int}(1-\delta^{1/(2(d-1))})^{d-1}
\]
tends to one. This estimate holds on every finite active list, uniformly in the sizes.

\smallskip\noindent\emph{Gaps for all copies of an initial list.}
Fix $m$ and take a finite round containing all fresh auxiliary entries with $B<m$ and at least one main occurrence. There are only finitely many such fresh entries. Choose one main side in this round as a reference. There exist constants $0<c\le1$ and $C_0\ge\sqrt d$ such that the diameters of all the indicated auxiliary regions and their copies lie in
\[
                  \bigcup_{u\ {\rm main\ side}}[cu,C_0u].
\]
Indeed the ratios to the reference side at that round have a positive minimum bound and a finite maximum bound. Every subsequent copy carries along a copy of the reference occurrence. More precisely, pair each indicated occurrence in the finite round with the reference. Whenever an occurrence is copied, pair its image with the image of its partner. The ratio bounds are unchanged. No later fresh entry has $B<m$.

Take a main occurrence of side $v$ and normalized mesh $\Delta_v^{\,0}$, its shortest normalized box side in \eqref{bandgap}. Every smaller main side is less than $v\Delta_v^{\,0}/(32\sqrt d)$. At every larger main side $u$ the minimum main diameter is at least $u\Delta_u^{\,0}>32\sqrt d\,v$ by that same gap. Consequently none of the auxiliary entries with $B<m$, or their copies, meets the gap
\begin{equation*}\tag{H.g}\label{sizefree}
       \left(\frac{C_0 v\Delta_v^{\,0}}{32\sqrt d},\,cv\right).
\end{equation*}
Among main occurrences only the one at $v$ can contribute inside this gap, since smaller main diameters are at most $v\Delta_v^{\,0}/32$. In $d\ge2$ all its diameters are at least $v$ by the transverse factor. On the line all its diameters are at least $c_1v/B_v$ by the frequency lower bound $|G_{ir}|\gtrsim1/B_v$ at that main occurrence, since all variants preserve diameter. The number $B_v$ here is the \emph{main} parameter. Its mesh satisfies $B_v\Delta_v^{\,0}\to0$ along fresh depths. Indeed some symbol of type $1$ occurs, whereas the combined frequency of this type is at most $2e^{-X_1^{\rm main}}$ in the notation of Appendix~\ref{optimaltrans}, and $\log B_v\le6\log X_1^{\rm main}$. Thus in every dimension the subinterval of \eqref{sizefree} below $\min(c,c_1/B_v)v$ has arbitrarily large endpoint ratio. We can place $[r,Ar]$ inside it and use common contracted or enlarged copies of the chosen main occurrence to place such gaps arbitrarily low or high. The argument for \eqref{sizefree} uses the same $c,C_0$ throughout.

Only the auxiliary tail and ordinary cubes remain in this band. For fixed $\gamma$ first take the upper limit as $t\downarrow1$, then let $m\to\infty$ and $\gamma\downarrow0$ in the preceding estimates. This proves $J_A\le2/\rho-1$. Every diameter has a cube and hence its halo is at least one. The same proof of $J_A\le 2/\rho-1$ works for the alternative comparison weights specified before Lemma~\ref{localsharp}.

\smallskip\noindent\emph{The unrestricted lower bound.}
At a depth $D$ fix a main parent $R$ and take $1-1/D<b<1-1/(4D)$. Inside its ordinary part take a finite union of rational open boxes of volume arbitrarily close to $b|R|$ in normalized units, using \eqref{bandcaps}. Denote it by $V$. Choose a measurable $E\subset V$ of volume just above $|V|/t$. For each point of $R$ append tiny rational neighborhoods of that point and of a diametric pair of the closure, intersecting with $R$. These additions preserve every rare cap in \eqref{bandvariants}, the strict volume lower bound and activity at $1/t$. Their closures give the exact diameter. All of $R$ is therefore covered. Letting the excess input, the approximation error and then $b-(1-1/D)$ tend to zero proves the second assertion of \eqref{jumpupper}.

Under \eqref{jumpcriterion}, $2/\rho-1<D/(D-1)$. Fix $\gamma$ small, then $m$ large and $\delta$ small enough for the band estimate to lie strictly below $D/(D-1)$. One fixed band then works throughout a right neighborhood of one by monotonicity and inclusion. Finally, $|X_j|=(1+o(1))/B_j$ can be imposed uniformly by the same finite averaging as in Appendix~\ref{bands}, for example with relative error $1/B_j$ at each fresh entry. The copies preserve this condition. This completes the proof.\hfill$\square$

\subsection{Sharpness and dependence on the choice of grids}

\begin{proposition}[Exact range at fixed limiting frequency]\label{jumpchoices}
Fix $1/2\le c\le1$. Among realizations of Appendix~\ref{bands} with $B_j|X_j|\to c$, the range of $J_A$ for every fixed finite $A\ge1$ is exactly
\[
                           [1,\,2/c-1].
\]
More precisely, for each $b\in[c,1]$ one realization gives simultaneously
\[
      J_A=2/b-1\quad(1\le A<\infty),\qquad
      \Phi_{\{r\}}(t)\ge 2t/b-1\quad(r>0,\ t>1).
\]
\end{proposition}
\begin{proof}
Theorem~\ref{jumpthm} confines the range to the stated interval. To attain each value, use two finite covers of $[1/B,B]$ by the interiors in \eqref{bandspan} at each $B$, with disjoint lists of sides. They can be chosen successively since deleting finitely many dyadic rational sides leaves a dense set. In the first cover concentrate the winning cells in the left interval of length $b$, in the second in the right interval of length $b$.

Set $a_B=\min\{1,c/b+1/B\}$ and $q_j=a_B/B$ at parameter $B$. On cells with centers in the indicated interval $K$ give the winning symbol weight $q_j$, elsewhere $q_j/B$. At fixed $B$ use the product of these weights and the complementary losing weights. This is only a means of selecting a deterministic array passing the original tests. The tuple averages for winning indicators are bounded by products of $q_j$, so we may impose \eqref{bandlocal} with this weight, implying the original test since $q_j\le1/B$. All difference tests still have a fixed positive lower weight per pair at fixed $B$. Require also that every interval of length $1/B$ in $(0,1)$ meet $X$ and that
\begin{equation*}\tag{H.h}\label{intervaldistribution}
 \sup_{J\subseteq(0,1)\ {\rm interval}}
 \left|\,\frac{|X\cap J|}{q_j}-|J\cap K|-B^{-1}|J\setminus K|\,\right|
                                      \le B^{-2}.
\end{equation*}
Indeed for intervals with grid endpoints there are only $O(m_0^2)$ tests, and a single change affects a normalized count by at most $2B/m_0$. Use tolerance $B^{-2}/2$ in the averaging argument and account for grid endpoints and the boundary of $K$ by $O(B/m_0)$. The no-gap condition follows by imposing a win in every block of $\lfloor m_0/(2B)\rfloor$ consecutive cells using the positive lower weight. All requirements are simultaneous for large $m_0$. We have
\[
    B|X|=a_B\big(b+(1-b)/B+O(B^{-2})\big)\longrightarrow c .
\]
At $c=1/2$, if $b=c$ the term $(1-b)/B$ keeps this above $1/2$. If $b>c$ the extra $1/B$ in $a_B$ does so for all sufficiently large $B$. Thus the original frequency bounds hold. Since $|X|/q_j\to b$, the alternative-weight bound in Theorem~\ref{jumpthm} gives $J_A\le 2/b-1$.

Fix $r>0$, $t>1$ and work in units $r/\sqrt d$. At every large $B$ choose a crop of exact diameter $\sqrt d$ in each cover. Both physical sides in these units tend to one, and the crop removes only $O(B^{-2})$ in length at the ends. Take $b/t<l<b$ and
\[
                        E=(0,l)\times(0,1)^{d-1}.
\]
Place the left crop with its parent cube starting at zero. Place the right crop with its parent cube ending at $l$ in the horizontal direction and with transverse origin zero. Allow both horizontal origins to increase by any amount from zero to $2u/B$, with the respective sides $u$. Uniformly in these shifts the averages on $E$ tend to $l/b$ by \eqref{intervaldistribution}. Indeed the intersection of the translated interval of concentration with $(0,l)$ tends in length to $l$, the normalized mass removed by cropping is $O(1/B)$ and the transverse fraction tends to one. All these translates are therefore active for large $B$.

The no-gap condition implies that these sweeps cover, up to volume tending to zero, the two boxes with horizontal intervals $(0,1)$ and $(l-1,l)$ and transverse factor $(0,1)^{d-1}$. Their union has volume $2-l$. It follows that $\Phi_{\{r\}}(t)\ge(2-l)/l$. Let $l\downarrow b/t$ to get the claimed lower bound. It holds for every $r$ at the same $t$. By inclusion this gives $J_A\ge 2/b-1$, completing the proof.
\end{proof}

\begin{corollary}[A local gain and strict separation]\label{insertgap}
In any original realization let $v$ be a main side at sufficiently large depth $D$, with horizontal mesh $\Delta_*$. Put
\[
 T=(0,\Delta_*)\times(0,v)^{d-1},\qquad
 T^*=(-5\Delta_*,6\Delta_*)\times(0,v)^{d-1}.
\]
Write $U_t(F)$ for the unrestricted indicator superlevel set at height $1/t$. For every $t>1$,
\begin{equation*}\tag{H.i}\label{localgain}
 \Phi(t)\ge\frac1{4D}+
     \sup_{\substack{F\subseteq T\ \mathrm{measurable}\\
               |F|>(1-1/(4D))|T|}}\frac{|U_t(F)\cap T^*|}{|F|}.
\end{equation*}
Each of the explicit choices in the proof of Proposition~\ref{jumpchoices}, including $b=1/2$, has a strict gap on some band $[r,Ar]$ for all $t$ sufficiently close to one, for every prescribed finite $A\ge1$.
\end{corollary}
\begin{proof}
Choose a label at level $D$ of weight $1/B_*$, where $B_*$ is the main parameter. Write $m_*=v/\Delta_*$, $R$ for its full parent and $n$ for its number of ordinary cells. Thus $n\asymp m_*/B_*$. The rare part has relative measure $o(1/D)$ by the estimate after \eqref{bandcaps}.

For each integer displacement from 1 through 20 there are at most $4m_*/B_*^2$ pairs of ordinary cells of this label at that displacement, by \eqref{site17} applied to two requests for the ordinary symbol. Delete both ends of every such pair. This removes an $O(1/B_*)=o(1/D)$ fraction. Among the remaining cells set aside $\lceil n/(4D)\rceil$ more. This is possible for large $D$ since $n/D\to\infty$ by the mesh estimate following \eqref{sizefree}.

Translate a copy of $F$ into each of the other remaining ordinary cells, using the horizontal translation identifying $T$ with that cell. Let $E$ be their union and $k$ their number. Then
\[
             |E|=k|F|>(1-1/D)|R|,
\]
since $k/n=1-1/(4D)-o(1/D)$ and $n|T|/|R|=1-o(1/D)$. The entire parent belongs to the halo of $E$. Indeed approximate $E$ in measure inside the ordinary part by intersections with rational open boxes in normalized units, using finite unions. The volume inequality and activity are strict for sufficiently accurate approximation. Adjoin tiny neighborhoods of each observer and the diametric pair as before.

By translation invariance and monotonicity the output also contains all $k$ translates of $U_t(F)\cap T^*$. Their containing boxes are disjoint and miss all cells set aside, by the spacing above. The latter cells already belong to the output. Dividing the sum of their volumes and the translated output volumes by $k|F|$ gives \eqref{localgain}, since $\lceil n/(4D)\rceil|T|/(k|F|)\ge1/(4D)$.

For the explicit choices take $F=T$. Fix $1<t<2$ and $b/t<l<b$. Use both covers of Proposition~\ref{jumpchoices} with the physical target diameter $\sqrt d\,\Delta_*/l$. The horizontal test is the rescaling of $(0,l)$ to $(0,\Delta_*)$. In the transverse coordinates take all translates of the auxiliary cube contained in $(0,v)^{d-1}$. Their union fills it, and the transverse average has no loss. The auxiliary sides tend to $\Delta_*/l<4\Delta_*$, so the two sweeps are contained in $T^*$ for all sufficiently large auxiliary parameters. The output ratio there is at least $2/l-1$ in the limit. Sending $l\downarrow b/t$ in \eqref{localgain} gives
\[
                       \Phi(t)\ge 2t/b-1+1/(4D).
\]
The unrestricted limit at one is therefore strictly greater than $2/b-1=J_A$. Fix a sufficiently small height excess and choose a band near the infimum there. Monotonicity on that band and the uniform lower bound prove the assertion.
\end{proof}

\section{How close can a singleton come to the upper bound?}\label{strictsection}
Write $C=\lim_{t\downarrow1}\Phi(t)$ for the unrestricted right limit in the original construction.

An almost extremal union of enclosing intervals for the bound $2/\rho-1$ must have a large set of almost full overlaps. We use all of these overlaps in translated copies of one main parent. This argument does not prescribe the distribution of the auxiliary cells.

\begin{theorem}[A quantitative obstruction to saturation]\label{strictsat}
In Appendix~\ref{bands} let $D=D_*$ be the sufficiently large fixed marked depth and $B_*$ its main parameter. Put $P=\lfloor B_*^{1/6}\rfloor$ and $H_0=2/\rho-1$. For each $1\le A\le P$, if $C=J_A$, then
\begin{equation*}\tag{I.a}\label{strictgap}
       1+\frac1{D-1}\le J_A=C\le H_0-\frac1{D-1}+\frac4P .
\end{equation*}
In particular if $C=J_1$, the same bounds hold for $J_A=C$ for every finite $A\ge1$. If $J_1>H_0-1/(D-1)+4/P$, each $1\le A\le P$ admits a band $[r,Ar]$ with a strict gap throughout some right neighborhood of one, uniformly for its nonempty subsets. If $J_1=H_0$, this holds for every finite $A\ge1$.
\end{theorem}
\begin{proof}
Fix $1\le A\le P$ and put
\[
 R=P^3,\qquad b=P^{-1},\qquad \mu=D^{-1}-2b,\qquad
                 \nu=\mu/(1-\mu).
\]
By the parameter choices in Appendix~\ref{optimaltrans}, $P$ grows faster than every power of $D$, so $\mu>0$. We prove the more general estimate
\begin{equation*}\tag{I.b}\label{mastergap}
 (1+\nu/b)(1-2A/R)J_A
 \le \max\left\{1+\nu,\ H_0-\nu\left(1-\frac{2}{P\rho}\right)\right\}
          +(\nu/b)C .
\end{equation*}

\smallskip\noindent\emph{A band adapted to a marked mesh.}
For any sufficiently large auxiliary cutoff $m$ there is a fresh marked occurrence of side $v$ and horizontal mesh $\Delta_*$ such that $[r,Ar]$, with $r=P\sqrt d\,\Delta_*$, admits only cubes and auxiliary entries with $B\ge m$. Indeed $u/H$ is bounded by a finite $C_m$ on the auxiliary entries with $B<m$ and all their copies. Write $[\Delta_*/L_*,H_*]$ for the marked grid range. By \eqref{bandlocal} with one occurring level-$D$ ordinary symbol of weight at most $1/B_*$, $H_*/\Delta_*\gtrsim B_*$. An old auxiliary entry below this range has diameter at most $\sqrt d\,C_m\Delta_*/L_*$, less than $r$ at a sufficiently late marked round since $L_*\to\infty$. Above the range the old entry has $u\ge H>H_*$. Its diameter is at least $\sqrt d\,u/2$ since the horizontal span is at least $u/2$, even for a crop. Hence it exceeds $P^2\sqrt d\,\Delta_*$ since $H_*/\Delta_*\gtrsim B_*$ and $P^2\le B_*^{1/3}$.

Smaller main sides give diameters at most $\Delta_*/32$ by \eqref{bandgap}. As in the mesh estimate following \eqref{sizefree}, $m_*=v/\Delta_*\ge e^{X_1^{\rm main}}/2$ and $\log B_*\le6\log X_1^{\rm main}$. Every parent at this marked occurrence has horizontal span at least $c_1 v/B_*$ for a fixed $0<c_1\le1$, by its volume fraction. Thus its diameter is at least $\sqrt d\,c_1v/B_*$ by the transverse product structure. For large $D$ this exceeds $Ar$, and all its variants preserve the diameter. Larger main sides are excluded by \eqref{bandgap}. These bounds are uniform over fresh marked occurrences.

\smallskip\noindent\emph{Reduction to a bounded interval.}
Take $\gamma\downarrow0$ in Lemma~\ref{tailjump}. Choose $m\to\infty$ and $\delta\downarrow0$ meeting its requirements at deficit $\sqrt\delta$ and satisfying $\gamma^{-5}(\sqrt\delta+1/m)\to0$. At each step use the band above. Its halo at $(1-\delta)^{-1}$ is at least $J_A$ by monotonicity and the definition of $J_A$. By open exhaustion take a finite active list there with ratio at least $J_A-o(1)$. The limits in this reduction are taken at fixed $D,A$. In dimensions $d\ge2$ use the good horizontal sections at density $1-\sqrt\delta$ as in the proof of Theorem~\ref{jumpthm}. The transverse loss tends to zero, so by integration some horizontal slice of positive finite input measure has ratio at least $J_A-o(1)$ for the factors active on that slice. In dimension one use the same relaxed density directly.

Call the slice input $E$. Delete the exceptional factors of Lemma~\ref{tailjump} and include $E$ itself in the output. The proof of \eqref{sumweights} bounds the deleted union outside $E$ by $O(\gamma^{-5}(\sqrt\delta+1/m))|E|$. The remaining factors $G_i$ have enclosing intervals $I_i$ of $E$-density at least $\rho-\gamma$. Use $r/\sqrt d=P\Delta_*$ as unit of length. Each $I_i$ has length in $[1,2A]$ by the cube and auxiliary span conditions for diameters in $[r,Ar]$.

Partition the line into windows of length $R$ and keep only factors whose entire enclosing interval lies in one window. Averaging the partition origin over $[0,R)$ loses at most a fraction $2A/R$ of the output, by assigning each covered point outside $E$ to one covering factor before averaging. A window without input cannot contain an active factor. Summing over windows counts the whole input and the retained exterior output, so one window of positive input measure has ratio at least the averaged lower bound up to an arbitrarily small loss. In that window write $F$ for the input, $a=|F|>0$, and
\[
        w=\frac{\left|F\cup\bigcup_i G_i\right|}{a}
                    \ge (1-2A/R)J_A-o(1) ,
\]
with the union now restricted to its retained factors. Each is still active on $F$. Translate the window to $(0,R)$.

\smallskip\noindent\emph{Overlaps with high density.}
Set $U=\bigcup_i I_i$. Reduce this interval cover to a minimal subcover of the same union. It has multiplicity at most two, since among three intervals meeting at a point the two outer extremes cover the third, or one contains another. Keep the original factors defining $w$. Let $O$ be the doubly covered set of the subcover and $\ell=a^{-1}\sum_{i\in\mathcal S}|I_i|$, where $\mathcal S$ indexes the minimal subcover. With $h=|O\setminus F|/a$, summing input and missing measures separately gives
\[
 (\rho-\gamma)\ell\le\frac{|F\cap U|+|F\cap O|}{a}
               \le\min\{2,1+|O|/a-h\},\qquad
 w\le1+(1-\rho+\gamma)\ell-h.
\]
Indeed $aw\le a+|U\setminus F|$ and the sum of the missing measures of the selected intervals is $|U\setminus F|+|O\setminus F|$. This counts missing points in double overlaps just once in the bound for $aw$. Tile each overlap from the left by disjoint intervals of length $1/P$, dropping the terminal remainder. There are at most $a\ell$ overlaps since only consecutive intervals in left-endpoint order overlap and each selected enclosing interval has length at least one. Call a tile dense if its missing fraction is less than $\mu$, and denote the sum of all dense lengths divided by $a$ by $g$. The remaining complete tiles each miss at least a fraction $\mu$, so
\[
 h\ge\mu\left(\frac{|O|}{a}-\frac{\ell}P-g\right)
       \ge\mu\left((\rho-\gamma)\ell-1+h-\frac{\ell}P-g\right).
\]
Moving $\mu h$ to the left gives $h\ge\nu((\rho-\gamma)\ell-1-\ell/P-g)$. Maximizing the resulting affine bound for $w$ at the endpoints $0,2/(\rho-\gamma)$ yields
\begin{equation*}\tag{I.c}\label{overcost}
       w\le\max\{1+\nu,H_0-\nu(1-2/(P\rho))\}+\nu g+o(1).
\end{equation*}

\smallskip\noindent\emph{Using the tiles simultaneously.}
Restore physical lengths by multiplying by $s=P\Delta_*$. Take one level-$D$ parent with $n$ ordinary sites as in Corollary~\ref{insertgap}. Delete both ends of every pair of these sites with displacement between $1$ and $2PR$ mesh units. Since $n\asymp m_*/B_*$, \eqref{site17} bounds the deleted fraction by $O(PR/B_*)=O(P^{-2})=o(b)$, and $1/n=o(b)$. Reserve a further $\lceil bn\rceil$ surviving sites. At each of the other $k$ surviving sites place a copy of
\[
                    s F\times(0,v)^{d-1}
\]
with horizontal origin at the site's left endpoint. The windows are disjoint. At height $t'=(1-\sqrt\delta)^{-1}$ the output contains, at each such site, the corresponding copy of $s(F\cup\bigcup_iG_i)\times(0,v)^{d-1}$ up to null sets. Indeed cubes recover the input almost everywhere and the original active factors recover the rest by sliding their transverse cubes inside $(0,v)^{d-1}$. Their sides are at most $2As<v$. The normalization here only expresses actual physical lengths in a different unit.

For each dense tile of left endpoint $z$, translate the main parent horizontally by $sz$. Its ordinary cells at the $k$ occupied sites now coincide with the corresponding tiles times the transverse cube, since $s/P=\Delta_*$. Their intersection with the input has measure greater than $(1-1/D)$ times the parent volume. Indeed $k/n=1-b-o(b)$, the relative rare volume is $O(B_*2^D e^{-X_1^{\rm main}})=o(b)$ by the proof of \eqref{bandcaps}, and
\[
              (1-b)(1-\mu)=1-1/D+b+b\mu .
\]
Here the asymptotics in $D$ justify the one initial choice of sufficiently large marked depth, uniformly in its fresh occurrences. Approximate just the occupied intersections inside the ordinary cells in measure by finite unions of rational boxes within that ordinary part in normalized coordinates. The strict mass and activity margins permit the small additions at the observer and a diametric pair as in Corollary~\ref{insertgap}. Thus variants cover the entire translated parent. Each reserved site therefore contributes all the dense tiles without any input there. They miss the occupied windows and are disjoint up to null sets. Dividing by the input measure $ksa v^{d-1}$ gives
\[
         \Phi(t')\ge w+\frac{\lceil bn\rceil}{k}g\ge w+bg .
\]
Use $g\le(\Phi(t')-w)/b$ in \eqref{overcost} and take the limit to obtain \eqref{mastergap}.

Suppose $C=J_A$ and put $\theta=1/(D-1)$. By \eqref{jumpupper}, $1+\theta\le C\le3$. Subtracting $(\nu/b)C$ in \eqref{mastergap} bounds $C$ by its maximum term plus at most $6(1+\nu/b)A/R\le6b(b+\nu)$. For sufficiently large $D$,
\[
  2b\le\theta-\nu=\frac{2b}{(1-1/D)(1-\mu)}\le3b,\qquad
  6b(b+\nu)\le b/2,\qquad 2\nu/(P\rho)\le4\nu b\le b/2 .
\]
The first endpoint plus the error is below $1+\theta$. The other endpoint gives \eqref{strictgap}.

For every finite $A\ge1$, $J_1\le J_A\le\min(C,H_0)$. Thus $C=J_1$ implies $J_A=C$ for all such $A$. If $J_1>H_0-\theta+4/P$, then $C>J_A$ for every $1\le A\le P$ by \eqref{strictgap}. For $J_1=H_0$ we have $C>H_0=J_A$ for all finite $A$. Whenever $C>J_A$, choose a height $t_*>1$ and a band of ratio $A$ with halo below $C$ there. Monotonicity and inclusion give a strict gap on every nonempty subrestriction throughout $1<t\le t_*$.
\end{proof}

\section{A uniform bound for grids at high density}\label{highdensityIV}
Use dimension $k\ge1$ and let $R\subset(0,1)^k$ be a fixed nonempty finite union of open boxes, possibly the unit cube. As in Appendix~\ref{origjump}, the union of all axis-parallel boxes of $E$-density above $1-a$ has measure at most
\begin{equation*}\tag{J.a}\label{boxnear}
                        C_{\rm int}(1-a^{1/k})^k |E|.
\end{equation*}
Here $0<a<1$. For clarity, put $b=a^{1/k}$ and start from a Borel representative of $E$. In coordinate order replace the current set on every coordinate line by its interval halo at density $1-b$. These sets are measurable since strict interval tests can be taken over rational endpoints. If the initial deficit on a box is below $a$, then after $j$ steps it is below $a/b^j$ there. In fact a line segment with deficit below $b$ becomes full, and the proportion of the other segments is bounded by the previous deficit divided by $b$. To see why the last step fills every such box, start the argument inside the box with $E$ intersected with it and at each step keep only the segments filled completely by that step, dropping all bad segments. The kept portion is a product of the first $j$ intervals with a set in the remaining coordinates and satisfies the same deficit bound. Thus the last step covers the box. Integration of the one-dimensional estimate at each step proves \eqref{boxnear}. In particular, translates and dilates of any fixed finite union of boxes add $o(|E|)$ outside $E$ as $a\downarrow0$, uniformly in $E$. Each constituent box has deficit at most $a$ times the ratio of total volume to smallest box volume.

\begin{lemma}[A uniform estimate at high density]\label{gridnear}
Use a common origin for the dyadic grids. At each occurrence take a physical cube of side $u$, a mesh $\Delta=u/m$ with $m$ a positive integer, a coarse length $H\le u$ and $h=\Delta/L$, where $\Delta,H,h$ are dyadic powers, $M=H/\Delta$ and $L$ are positive integers, and $[h,H]$ are pairwise disjoint. Group the occurrences by their fresh entries. Each copy inherits $H/u$, $L$ and $e$ from its fresh entry. Along the fresh sequence assume $H/u,1/L,e\to0$ for positive tolerances $e$.

For each label $v$ at one occurrence let $S_v\subset uR$ agree up to null sets with a union of mesh cells, and suppose there is a periodic zero-one array $W_v$ of period $m$ in each coordinate and a number $\kappa_v>0$ such that
\[
     uR\cap\{W_v=1\}\subset S_v\ \text{up to null sets},\qquad
     |S_v|\le A\kappa_v u^k,\qquad
     \sum_v\kappa_v\le A .
\]
Here $W_v$ is also read as a step function on the mesh. For every box of $M^k$ consecutive indices require
\begin{align*}
 |\av_z W_v(z)-\kappa_v|&\le e\kappa_v,\\
 \av_z W_v(z-a)W_w(z-b)&\le(1+e)\kappa_v\kappa_w
                 \quad(a\not\equiv b\bmod m).
\end{align*}
At a common site $W_v W_w=0$ for distinct labels. Assume $A$ is uniform and $uR$ is mesh aligned.

Given $\varepsilon>0$, one can omit a finite initial segment of fresh entries and all their copies, and choose $\alpha>0$, so that for $0<|E|<\infty$ and every finite list from the remaining occurrences,
\begin{equation*}\tag{J.b}\label{gridclaim}
 |(y_i+S_{v_i})\setminus E|\le\alpha\kappa_{v_i} u_i^k
 \quad\text{for all }i
 \quad\Longrightarrow\quad
 \left|\left(\bigcup_i(y_i+S_{v_i})\right)\setminus E\right|\le\varepsilon |E|.
\end{equation*}
More precisely, for all sufficiently small $r>0$ one can take $\varepsilon=C_{R,k}r$ and $\alpha=r^{k^2+2}$ on any tail satisfying
\[
        e\le c_k r^{2k},\qquad H/u\le c_{R,k}r^k,\qquad
                    L^{-1}\le c_k r^k .
\]
The constants $c_k,c_{R,k}>0$ are sufficiently small. The estimate requires no positive uniform lower bound on the $\kappa_v$. In the quantitative assertion only the displayed numerical smallness conditions on the occurrences in use are needed. The constant $C_{R,k}$ is independent of $A$.
\end{lemma}
\begin{proof}
Assume $0<|E|<\infty$. Set $\gamma=r^k<|R|$ and use the indicated tail. Members with $|(y_i+u_iR)\setminus E|<\gamma u_i^k$ together add at most $O_{R,k}(\gamma^{1/k})|E|$ outside $E$. Indeed each constituent box of the corresponding parent has deficit at most $\gamma$ divided by the smallest normalized box volume in a fixed description of $R$, so \eqref{boxnear} applies. For the others we use the following centered functions, writing $\kappa_i=\kappa_{v_i}$.

Round each origin down in each coordinate to $\widehat y_i\in h\mathbb Z^k$. Within one occurrence let $A_H$ average over the dyadic $H$-cubes and let $D_i$ be the union of all whole $H$-cubes contained, up to null sets, in $\widehat y_i+uR$. Put
\[
 f_i=\ind_{D_i} W_{v_i}(\,\cdot-\widehat y_i),\qquad
 g_i=f_i-A_H f_i .
\]
Averaging first at fixed phase in a mesh cell gives
$(1-e)\kappa_i\le A_H f_i\le(1+e)\kappa_i$ on $D_i$. The periodic array has one-set of measure at most $(1+e)\kappa_i u^k$ in its period cube by averaging the window tests over translations. The reserve restricted to $uR$ is a union of whole mesh cells up to null sets. Moving it by the rounding distance costs at most $C_k\kappa_i u^k/L$ in symmetric difference, by summing over these cells. The hypothesis on the missing measure thus gives $\int_{E^c} f_i\le(\alpha+C_k/L)\kappa_i u^k$. We also have
$|D_i\setminus E|\ge(\gamma-C_{R,k}H/u)u^k$ by the box boundaries and $h\le H$. Since
\[
        (1-e)(\gamma-C_{R,k}H/u)-\alpha-C_k/L\ge\gamma/2
\]
for the chosen constants and small $r$, the identity $\int g_i=0$ yields
\begin{equation*}\tag{J.c}\label{centerpos}
    \int_E g_i=\int_{E^c}(A_H f_i-f_i)
                  \ge (\gamma/2)\kappa_i u^k .
\end{equation*}

Partition origins at this occurrence into half-open lattice cubes of side $u/2$ and also into half-open bins of side $\Delta$ on the lattice anchored at zero. For each occupied pair of bin and label choose one representative, separately within each origin cube. Work in one such cube and one of the $2^k$ parities of bin indices. Distinct bins then give rounded origins separated in some coordinate by at least $\Delta$. At fixed phase their offsets are distinct modulo $m$, since coordinate differences are at most $u/2+h$ and $m\ge u/H$ is large. Indeed the offset differences in absolute value are at most $m/2+h/\Delta+1<m$ and at least one is nonzero. In a common bin distinct representatives have different labels, so that coincidences of offsets give product zero. The second test on each common coarse cube and subtraction of the two means give
\[
 \int g_i g_j\le3e\kappa_i\kappa_j u^k \quad(i\ne j),
              \qquad \int g_i^2\le2\kappa_i u^k.
\]
Indeed $D_i$ and $D_j$ are unions of whole coarse cubes. On each common cube the mean of $g_i g_j$ is the mean of $f_i f_j$ minus the product of the means. At every phase either the two offsets differ modulo $m$, or the labels are incompatible at the common site. The upper coefficient after averaging is $(1+e)-(1-e)^2\le3e$. With $B=\sum_i\kappa_i$ in this group, the supports have union measure at most $3^ku^k$. Cauchy--Schwarz and \eqref{centerpos} give
\[
              (\gamma^2/4) B^2\le 3^k(2B+3e B^2).
\]
Choose $c_k$ so that $3^{k+1}e\le\gamma^2/8$. It follows that $B\lesssim_k\gamma^{-2}$ and hence $eB\lesssim_k 1$. The squared norm of the group sum is therefore at most $(2B+3e B^2)u^k\lesssim_k Bu^k$, uniformly in $\gamma$.

Support enlargements of the origin cubes have bounded multiplicity within an occurrence, and there are finitely many parities. Sums at different occurrences are orthogonal since each is constant on its fine grid and has mean zero on its coarse grid, with disjoint dyadic ranges and a common grid origin. Consequently, over all chosen representatives, with $S=\sum_i\kappa_i u_i^k$,
\[
       (\gamma/2)S\le\int_E\sum_i g_i
                 \lesssim_k |E|^{1/2} S^{1/2},
             \qquad S\lesssim_k\gamma^{-2}|E|.
\]

\smallskip\noindent\emph{Covering in the last coordinate.}
Return to the actual origins. In dimension one take both extreme origins for each occupied bin and label within its origin cube. Since their separation is less than $\Delta$, the two translates of each mesh cell cover every intermediate translate up to null sets. Thus the exceptional members add at most $2\alpha S\lesssim r|E|$ outside $E$ when $k=1$.

For $k\ge2$ put $\lambda=r^{k-1}$. Subdivide each bin within its origin cube in just the first $k-1$ coordinates into at most $(2/\lambda)^{k-1}$ pieces of widths at most $\lambda\Delta$ in those coordinates. For each label present in each piece take the two actual members with extreme last coordinates of their origins. Their union over all choices, denoted by $F$, satisfies
\[
 |F\setminus E|\lesssim_k \alpha\lambda^{-(k-1)} S
     \lesssim_k \alpha\lambda^{-(k-1)}\gamma^{-2}|E|
     =r|E| .
\]
For each mesh cell of the label, the last-coordinate intervals of these two translates cover the last-coordinate interval of any intermediate translate. In the first $k-1$ coordinates each extreme origin differs from that intermediate origin by at most $\lambda\Delta$ per coordinate. Hence enlarging each selected mesh cell by $\lambda\Delta$ on each of its first $k-1$ pairs of faces covers the entire exceptional union up to null sets.

On almost every slice at fixed last coordinate, each nonempty enlarged box has $F$-density at least $(1+2\lambda)^{-(k-1)}$. Apply \eqref{boxnear} in dimension $k-1$ with $a=1-(1+3\lambda)^{-(k-1)}$ and integrate. The enlarged union contains $F$ up to null sets, so its excess outside $F$ is $O_k(\lambda^{1/(k-1)})|F|=O_k(r)|E|$ since $|F|\le(1+O_k(r))|E|$. Together with the parent estimate this proves \eqref{gridclaim}.
\end{proof}

\paragraph{Availability of the two tests.}
At a fixed entry take site weights with identical marginals $\kappa_v$ for the disjoint reserved symbols $W_v$, using the product of the site weights. This can be done simultaneously for finitely many separate systems of labels, with arbitrary dependence between systems at the same site. The means in the tests are $\kappa_v$ and $\kappa_v\kappa_w$, since incongruent offsets use distinct sites. A change at one site costs at most $2/M^k$ in an average, since $M\le m$. Thus the finite averaging argument in Appendix~\ref{bands} gives a total weight of failures at most a polynomial in $m$ times $2\exp(-c M^{2k}/m^k)$, with $c>0$ depending on the fixed entry and tolerance. Periodic indexing leaves only polynomially many tests. We choose $H/u$ before making $m$ large. This permits the additional tests alongside the original zero-extension tests on the actual symbols. The constructions in Sections~\ref{nearclass} and~\ref{spatialspecial} use the deterministic arrays obtained in this way.

\section{Interpolation on finite lists}\label{interpolationIV}
\begin{proposition}[Interpolation of reciprocal halos]\label{recipinterp}
Let $\mathcal A$ be a nonempty family of bounded nonempty open subsets of $\R^d$ with finite halo at every $t>1$. Put
\[
                 P(\alpha)=1/\Phi_{\mathcal A}(1/\alpha)
                              \qquad(0<\alpha<1).
\]
For $0<\beta<\alpha<1$,
\begin{equation*}\tag{K.a}\label{recipslope}
 \frac{\alpha-\beta}{\alpha}P(\alpha)
 \le P(\alpha)-P(\beta)
 \le \frac{\alpha-\beta}{1-\beta}\big(1-P(\beta)\big).
\end{equation*}
Both $P$ and $\Phi_{\mathcal A}$ are locally Lipschitz on their respective open intervals, uniformly over all nonempty subfamilies of $\mathcal A$.
\end{proposition}
\begin{proof}
At density $\alpha$, $P(\alpha)$ is the infimum of $|E|/|U|$ over nonempty finite lists of active members with union $U$ and measurable $E\subset U$. Indeed the open output can be exhausted by finite subunions, and restriction to each subunion preserves the listed averages. Testing subsets of a single member of relative measure tending to $\alpha$ from above gives $P(\alpha)\le\alpha$.

On a list active at $\alpha$, retain a fraction $\beta/\alpha$ of $E$ on each atom of the finite partition of $U$ by membership in the listed sets. This is possible by nonatomicity. Each new average strictly exceeds $\beta$, giving $P(\beta)\le(\beta/\alpha)P(\alpha)$. Conversely start from a list active at $\beta$. On each atom add to $E$ the fraction $q=(\alpha-\beta)/(1-\beta)$ of its complement in that atom. Each original average $a>\beta$ becomes $a+q(1-a)>\alpha$. Taking infima gives $P(\alpha)\le P(\beta)+q(1-P(\beta))$, proving \eqref{recipslope}. Its upper bound gives a common Lipschitz constant on compact density intervals. For any nonempty subfamily with halo $\Psi$ and $1<a\le s<t\le b$, it also gives
\[
 0\le\Psi(t)-\Psi(s)
 \le \frac{t-s}{s(t-1)}\Psi(s)(\Psi(t)-1)
 \le \frac{\Phi_{\mathcal A}(b)^2}{a(a-1)}(t-s).
\]
\end{proof}

\section*{Acknowledgments}
The author conceived the research programme. AI tools assisted with mathematical deductions and manuscript preparation.


\begin{thebibliography}{8}
\bibitem{bblt} P. Balister, B. Bollob\'as, I. Leader and M. Tiba, \href{https://arxiv.org/abs/2309.00103}{\emph{Random Translates in Minkowski Sums}}, arXiv:2309.00103, 2023.
\bibitem{rieszsob} M. Christ, \href{https://arxiv.org/abs/1706.02007}{\emph{A sharpened Riesz--Sobolev inequality}}, arXiv:1706.02007, 2017.
\bibitem{guzman} M. de Guzm\'an, \emph{Differentiation of Integrals in $\mathbb R^n$}, Lecture Notes in Mathematics, vol. 481, Springer, Berlin, 1975.
\bibitem{hagelstein} P. Hagelstein, \href{https://doi.org/10.1515/ans-2023-0157}{Current perspectives on the Halo Conjecture}, \emph{Adv. Nonlinear Stud.} \textbf{25} (2025), 489--501.
\bibitem{petridis} G. Petridis, \href{https://arxiv.org/abs/1101.3507}{\emph{New proofs of Pl\"unnecke-type estimates for product sets in groups}}, arXiv:1101.3507.
\bibitem{paperone} F. Sun, \emph{Beyond the Halo Conjecture: Duality, Cardinality and the Logarithmic Boundary}, companion manuscript, 2026.
\bibitem{papertwo} F. Sun, \emph{Beyond the Halo Conjecture: The Sharp Endpoint under Translations}, companion manuscript, 2026.
\bibitem{paperthree} F. Sun, \emph{Beyond the Halo Conjecture: Continuous Common Halos at Every Diameter}, companion manuscript, 2026.
\end{thebibliography}
\end{document}